\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{xcolor}
\definecolor{links}{RGB}{24,61,106}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\PSamp}{\mathsf{PSamp}}
\newcommand{\HeurBPP}{\mathsf{HeurBPP}}
\newcommand{\HeurPpoly}{\mathsf{HeurP}/\mathrm{poly}}
\newcommand{\TFNP}{\mathsf{TFNP}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\negl}{\mathrm{negl}}
\newcommand{\Sol}{\operatorname{Sol}}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\bits}{\{0,1\}}
\newcommand{\succI}{\operatorname{succ}}
\newcommand{\AvgIso}{\mathrm{AvgIso}}
\newcommand{\SAvgIso}{\mathrm{SolvedAvgIso}}

\newcommand{\one}{\mathbf 1}
\hypersetup{pdftitle={Average-Case Witness Isolation II},pdfauthor={Sebastian Ben Daniel}}
\title{\textbf{Average-Case Witness Isolation II:\\Search, Oracles, and General Pruners}}
\author{Sebastian Ben Daniel\\Ben-Gurion University of the Negev}
\date{December 2026}
\makeatletter
\newcommand{\Iref}[1]{I.\@nameuse{PartI@#1}}
\newcommand{\Inum}[1]{\@nameuse{PartI@#1}}
\@namedef{PartI@cor:affineinj}{6.5}
\@namedef{PartI@cor:highA}{7.3}
\@namedef{PartI@cor:superbits}{6.3}
\@namedef{PartI@prop:A-easy}{3.1}
\@namedef{PartI@prop:B-easy}{3.2}
\@namedef{PartI@prop:hash}{9.3}
\@namedef{PartI@prop:regular}{7.1}
\@namedef{PartI@rem:worlds}{6.6}
\@namedef{PartI@thm:ce}{9.6}
\@namedef{PartI@thm:dtransfer}{6.2}
\@namedef{PartI@thm:high}{7.2}
\@namedef{PartI@thm:io}{5.6}
\@namedef{PartI@thm:main}{4.1}
\@namedef{PartI@thm:menu}{10.4}
\@namedef{PartI@thm:subexp}{7.4}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
A pruning procedure for witness isolation receives a circuit $H$ with at least one satisfying assignment and returns a circuit whose satisfying assignments are a subset of those of $H$; it succeeds when exactly one assignment survives. The first part of this work related isolation \emph{on average} over samplable ensembles of circuits to one-way functions, and showed that restricted isolators that beat Valiant--Vazirani by a polynomial factor on average make $\mathsf{NP}$ easy on average. This second part studies unrestricted pruners: does isolation with probability $p$ on every samplable ensemble of satisfiable circuits imply that $\mathsf{NP}$ is easy on average?

Through Pass and Venkitasubramaniam's theorem on promise-true search problems and direct-product amplification for verifiable puzzles, we show that this question is equivalent to whether isolation at level $p$ gives search for unique witnesses at level $p$; at level $1/N$, which Valiant--Vazirani provides, unique search is already equivalent to the conclusion. We isolate the remaining obstacle: a gadget whose added solutions are visible in the circuit can be read away by a general isolator. We also show that isolation at level $c_0/\log N$ gives nonuniform search for total relations with unique witnesses, while an oracle with perfect isolation, no one-way functions and uniformly hard unique search shows that the uniform form of the conjecture has no relativizing proof. A second oracle, with isolation at any threshold $p(N)\to0$ and search hard for circuits at all large lengths, extends this to the nonuniform form. Both separations survive when the solver is a quantum algorithm with access to a degree-two extension of the oracle, in the nonuniform case even with quantum advice. For constant success above $(\sqrt5-1)/2$ by pruners that never empty their input, we obtain nonuniform search for all promise-true problems.

Further results concern pruners that are unrestricted except in how they may fail. Success $1-N^{-\alpha}$ on all promise-true ensembles gives nonuniform search unless some dense $\Pi_2$ property has no pseudodeterministic construction, and when samplers and pruners take advice it is equivalent to average-case easiness of $\mathsf{NP}$ for circuits. Nonuniform search also follows from constant success above $0.805$ if $\mathsf{coNP}\subseteq\mathsf{AM}$, from any inverse-polynomial rate of flagged successes, and, with advice, from inverse-polynomial success with polynomially many survivors on every tape. A third oracle has perfect isolation and uniformly easy search for every promise-true problem while $\mathsf{NP}$ stays hard on average: beyond search, the decision form of the conjecture needs acceptance densities to be estimated, which is a question about tally languages. Finally, an oracle with a one-way permutation and isolation at $1/(\log N\log^*N)$ shows that the scale $1/\log N$, at which the first part obtains hard affine ensembles from injective one-way functions, is sharp for relativizing arguments.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}
Valiant and Vazirani~\cite{VV} showed how to thin the satisfying assignments of a circuit to exactly one, with probability $\Omega(1/n)$ on $n$ variables, without finding any of them. Whether this probability can be improved has a worst-case answer. Dell, Kabanets, van Melkebeek and Watanabe~\cite{DKMW} showed that success $2/3+1/\poly$ implies $\NP\subseteq\mathsf P/\poly$ and that black-box isolation cannot beat $O(1/n)$. Recent work pushed the threshold for unlikely consequences down to inverse-polylogarithmic success~\cite{constant,explicit,BDstoc}, inverse-linear success under obfuscation~\cite{BDobf}, and polynomially better success~\cite{BDflag}.

All of these results are worst-case: the isolator must succeed on \emph{every} input. The first part of this work~\cite{PartI} asked what isolation is worth when it only has to succeed \emph{on average} over a samplable distribution of inputs. On ensembles whose sampler also outputs a witness, the answer is governed by one-way functions. On general ensembles, the conjecture is that it is governed by the average-case complexity of $\NP$, and~\cite{PartI} proves this for restricted classes of isolators. This second part is about unrestricted pruners on general ensembles. We reduce the conjecture to a statement about unique witnesses, prove its conclusion for circuits under restrictions on the source or on the way a pruner may fail, and construct oracles that limit how the general statement can be proved.

\subsection{Setting}
A \emph{circuit ensemble} $D=(D_n)$ is sampled in probabilistic polynomial time and outputs circuits $H$ on $n$ inputs with $\Sol(H)\ne\emptyset$. It is \emph{solved} if the sampler also outputs some $w\in\Sol(H)$, which the isolator does not see. An isolator $I$ maps $H$ to a circuit $I(H;\rho)$ with $\Sol(I(H;\rho))\subseteq\Sol(H)$, and
\[
\succI_I(D,n)=\Pr_{H\sim D_n,\ \rho}\bigl[\,|\Sol(I(H;\rho))|=1\,\bigr].
\]
$\AvgIso(p)$ states that every samplable ensemble has a polynomial-time isolator with $\succI_I(D,n)\ge p(n)$ at all large $n$; $\SAvgIso(p)$ is the same over solved ensembles. Two facts frame the question. Search implies isolation: once a witness $w$ is known, $H\wedge[x=w]$ succeeds. And Valiant--Vazirani succeeds with probability $\Omega(1/n)$ on \emph{every} input. So the interesting thresholds lie between $1/n$ and $1/\mathrm{polylog}(n)$, and every non-trivial statement goes from isolation to something stronger.

The research program behind this paper proposes three conjectures:
\begin{conjecture}[A]\label{conj:A}
For every fixed $a>0$: one-way functions exist iff $\SAvgIso(1/(\log n)^a)$ fails.
\end{conjecture}
\begin{conjecture}[B]\label{conj:B}
For every fixed $a>0$: $\AvgIso(1/(\log n)^a)$ holds iff $(\NP,\PSamp)\subseteq\HeurBPP$.
\end{conjecture}
\begin{conjecture}[C]\label{conj:C}
Average-case symmetry of information for $\mathrm{pKt}$ gives $\SAvgIso(\Omega(1))$ on affine ensembles.
\end{conjecture}

Conjectures~A and~C, and Conjecture~B for restricted classes of isolators, are the subject of~\cite{PartI}. We cite its results with the prefix~I: for example, Theorem~\Iref{thm:main} is Theorem~\Inum{thm:main} of~\cite{PartI}.

\subsection{Results}
Table~\ref{tab:B} lists the results. In the table $q$ is an arbitrary polynomial and $N$ is the number of variables.

\begin{table}[!tbp]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.12\textwidth}@{}}
\toprule
Isolators that succeed on every samplable ensemble & Success level & Conclusion & Where\\
\midrule
(converse) $(\NP,\PSamp)\subseteq\HeurBPP$ & $1-1/q$ & $\AvgIso$ holds at this level & Prop.~\Iref{prop:B-easy}\\
Count-estimating & $N^{-1+\varepsilon}$ & $(\NP,\PSamp)\subseteq\HeurPpoly$ & Thm.~\Iref{thm:ce}\\
Filters from a polynomial menu (solved ensembles suffice) & $N^{-1+\varepsilon}$ & $(\NP,\PSamp)\subseteq\HeurBPP$ & Thm.~\Iref{thm:menu}\\
General, together with $\mathrm{UniqueSearch}(p)$ & $p$ & promise-true search is easy, so no $\NP$ problem is hard almost everywhere & Thm.~\ref{thm:unique}\\
General & $c_0/\log N$ & circuits solve total search with unique witnesses & Thm.~\ref{thm:tfup}\\
General, sources with at most $b$ witnesses & $c_0/\sqrt{\log N}$ & circuits find a witness with probability $1/\poly$ & Thm.~\ref{thm:ambig}\\
General, never emptying the input & $p>(\sqrt5-1)/2$ & circuits solve promise-true search & Thm.~\ref{thm:nonempty}\\
General, if $\mathsf{coNP}\subseteq\mathsf{AM}$ & $p+\frac38p^3>1$ & circuits solve promise-true search & Cor.~\ref{cor:am}\\
General, at most one survivor, if $\mathsf{coNP}\subseteq\mathsf{AM}$ & $(\log N)^{-a}$ & circuits solve promise-true search & Thm.~\ref{thm:onesurvivor}\\
General, with a sound success flag & flag raised with probability $1/\poly$ & circuits solve promise-true search & Thm.~\ref{thm:flag}\\
General, polynomially many survivors & nonempty with probability $1/\poly$ & search with advice, or under a tally hypothesis & Thm.~\ref{thm:survivors}\\
General & $1-N^{-\alpha}$ & circuits solve promise-true search, or a dense $\Pi_2$ property has no pseudodeterministic construction & Thm.~\ref{thm:highsucc}\\
General, with advice for samplers and pruners & $1-N^{-\alpha}$ & equivalent to $(\NP,\PSamp)\subseteq\HeurPpoly$ & Thm.~\ref{thm:adviceequiv}\\
\midrule
Oracle $O$ & $1$ & no OWF, but unique total search is hard for uniform algorithms, also for quantum ones with algebraic queries & Thms.~\ref{thm:oracle}, \ref{thm:alg}\\
Oracle $A$ & any $p(N)\to0$ & no OWF, but $\TFNP$ and $\NP$ are hard for circuits at all large lengths, also with quantum advice and algebraic queries & Thms.~\ref{thm:advice}, \ref{thm:qadvice}\\
Oracle $O'$ & $1$ & all promise-true search is uniformly easy, but $(\NP,\PSamp)\not\subseteq\HeurBPP$ & Thm.~\ref{thm:oracle2}\\
Oracle with a one-way permutation & $\Omega\bigl(\frac1{\log N\log^\ast N}\bigr)$ & reached on every samplable ensemble, so the scale $1/\log N$ of Corollary~\Iref{cor:affineinj} is sharp for relativizing proofs & Thm.~\ref{thm:owpbarrier}\\
\bottomrule
\end{tabular}
\caption{The results of this paper, with three results of~\cite{PartI} for comparison. In the upper part, the hypothesis is that isolators of the stated kind reach the stated success on every samplable promise-true ensemble. The lower part lists oracles relative to which isolation at the stated level holds together with the stated hardness.}\label{tab:B}
\end{table}

\paragraph{The structure of the hard direction (Section~\ref{sec:B}).} Through Pass and Venkitasubramaniam~\cite{PV20}, the hard direction of Conjecture~B is equivalent, up to infinitely-often quantifiers, to the statement that average-case isolation gives average-case search on \emph{promise-true} ensembles (Proposition~\ref{prop:Bstar}). It splits into a cryptographic half (isolation rules out one-way functions) and a Pessiland half (total search problems become easy). Theorem~\ref{thm:unique} reduces the whole conjecture to one implication that does not mention $\TFNP$: average-case isolation with probability $p$ should give average-case search for unique witnesses with probability $p/2$. Unique search at level $1/N$ is already equivalent to the conclusion, so the conjecture is a statement about raising the uniqueness level. We show that the general version cannot be proved by padding gadgets whose extra solutions are visible in the circuit, since a general isolator simply selects them (Remark~\ref{rem:dummy}). This is exactly the step where Theorems~\Iref{thm:main} and~\Iref{thm:io} use cryptographic hiding.

\paragraph{Restricted isolators~\cite{PartI}.} For two classes of isolators the hard direction is proved in~\cite{PartI}, already at success $N^{-1+\varepsilon}$: count-estimating isolators, which intersect with a pairwise-independent hash whose length is any efficient function of the circuit (Theorem~\Iref{thm:ce}, with a nonuniform conclusion), and isolators that intersect with a filter from a polynomial menu (Theorem~\Iref{thm:menu}, with a uniform conclusion). The pruners of this paper may use the circuit in any way.

\paragraph{General pruners with restricted sources or failures (Sections~\ref{sec:B}, \ref{sec:partial} and~\ref{sec:high}).} Theorem~\ref{thm:tfup} proves (B2) for unique-witness total relations at success $c_0/\log N$, with a nonuniform conclusion. Theorem~\ref{thm:nonempty} proves the nonuniform conclusion for all promise-true problems from constant success above $(\sqrt5-1)/2$ by pruners that never empty their input. Further conditions on how a pruner may fail give the same conclusion: constant success above $0.805$ when $\mathsf{coNP}\subseteq\mathsf{AM}$ (Corollary~\ref{cor:am}); a sound flag raised with inverse-polynomial probability (Theorem~\ref{thm:flag}); at most one survivor on every tape, when $\mathsf{coNP}\subseteq\mathsf{AM}$ (Theorem~\ref{thm:onesurvivor}); polynomially many survivors on every tape together with inverse-polynomial success, with advice or under a tally hypothesis (Theorem~\ref{thm:survivors}); and success $1-N^{-\alpha}$, unless a dense $\Pi_2$ property has no pseudodeterministic construction (Theorem~\ref{thm:highsucc}). With advice for samplers and pruners, success $1-N^{-\alpha}$ is equivalent to average-case easiness of $\NP$ for circuits (Theorem~\ref{thm:adviceequiv}). Theorem~\ref{thm:ambig} gives weak search for sources with a bounded number of witnesses at success $c_0/\sqrt{\log N}$.

\paragraph{Search versus decision (Section~\ref{sec:sd}).} $(\NP,\PSamp)\subseteq\HeurBPP$ holds iff promise-true search is easy and acceptance densities of samplable $\NP$ instances can be estimated (Theorem~\ref{thm:sd}). The second condition is equivalent to tally promise-$\mathsf{AM}$ being in $\mathsf{prBPP}$ (Corollary~\ref{cor:tally}). An oracle with perfect isolation, no one-way functions and easy search for every promise-true problem, relative to which $\NP$ is still not in $\HeurBPP$, shows that the density condition does not follow from search (Theorem~\ref{thm:oracle2}). So the robust form of the hard direction of Conjecture~B is the search statement.

\paragraph{Barriers (Sections~\ref{sec:B} and~\ref{sec:owp} and Appendices~\ref{app:tree} and~\ref{app:qadvice}).} Theorem~\ref{thm:oracle} shows by an oracle that a uniform conclusion cannot be obtained from isolation by relativizing arguments, even from perfect isolation. Theorem~\ref{thm:advice} gives an oracle with $\AvgIso(p)$ for any $p\to0$ in which search is hard for circuits at all large lengths, so the nonuniform form of Conjecture~B has no relativizing proof below constant success either. Theorem~\ref{thm:alg} extends the first oracle to quantum solvers with access to a low-degree extension of the oracle, and Theorem~\ref{thm:qadvice} extends the second to quantum circuits with such access and with quantum advice. A further oracle concerns solved ensembles. Corollary~\Iref{cor:affineinj} obtains, from injective one-way functions, solved affine ensembles on which isolation succeeds with probability $O(1/\log N)$. Theorem~\ref{thm:owpbarrier} shows that this scale is sharp for relativizing arguments, even from one-way permutations: relative to an oracle there is a one-way permutation and every samplable ensemble is isolated with probability $\Omega(1/(\log N\log^\ast N))$.

\subsection{Related work}
\paragraph{Isolation.} Besides~\cite{VV,DKMW}, isolation as a tool appears in the search-to-decision reduction of Ben-David, Chor, Goldreich and Luby~\cite{BCGL92} for $(\NP,\text{uniform})$, presented together with the Impagliazzo--Levin extension to samplable distributions~\cite{IL90} in the survey of Bogdanov and Trevisan~\cite{BT06}. There, isolation is a step in a reduction, not a hypothesis. The worst-case threshold line~\cite{constant,explicit,BDstoc,BDobf,BDflag} and the first part~\cite{PartI} are the direct predecessors of this paper.

\paragraph{Promise-true search.} Pass and Venkitasubramaniam~\cite{PV20} show that an almost-everywhere hard-on-average $\NP$ language gives either one-way functions or a hard-on-average $\TFNP$ problem, so hardness survives the restriction to true statements. Hubáček, Naor and Yogev~\cite{HNY17} gave earlier conditional versions. Our Proposition~\ref{prop:Bstar} uses this to restate Conjecture~B, and Theorem~\ref{thm:sd} uses their shifted public challenges. The uniformization in Proposition~\ref{prop:tallyunif} adapts an argument of Hirahara and Santhanam~\cite{HS22}, and the two-oracle model of Theorems~\ref{thm:alg} and~\ref{thm:qadvice} is that of Aaronson and Wigderson~\cite{AW09}. Both proofs use results of Barouch Essayag and Zabokritskiy~\cite{BEZ26} on random extensions of degree two: the answers at $q$ points depend on at most $q$ Boolean entries, and $Q$ quantum queries to a random extension can be simulated on average with $O(Q^2)$ Boolean queries. We reprove both in the form that we use, the second for several lengths and fields at once (Lemma~\ref{lem:simulation}). Quantum advice is removed with the two-projector method of Marriott and Watrous~\cite{MW05}.

\section{Preliminaries}\label{sec:prelim}
All circuits have a declared list of $n$ input variables. Probabilities over isolators include their coins. ``Polynomial-size isolator'' means a non-uniform family; all hardness statements hold against such families.

\paragraph{Conventions.} \emph{Padding} a circuit to $N$ variables adds dummy variables and requires all of them to be zero. So padding preserves $|\Sol(H)|$, and solutions of the padded circuit correspond to solutions of the original one. In the hypotheses $\AvgIso(p)$ and $\SAvgIso(p)$ the sampler and the pruner are uniform probabilistic polynomial-time algorithms. We write $\AvgIso/\poly(p)$ when the pruner may be a polynomial-size family while the samplers stay uniform. Samplers take advice only in Theorem~\ref{thm:adviceequiv} and in the advice version of Theorem~\ref{thm:survivors}, where this is said explicitly. Upper bounds on the success of isolators are always proved against polynomial-size families, as stated above.

\paragraph{One-way functions.} A one-way function (OWF) is polynomial-time computable and every polynomial-size inverter succeeds with negligible probability at all large lengths. An \emph{infinitely-often} OWF (io-OWF) is hard to invert at infinitely many lengths. Weak OWFs, which only force failure probability $1/\poly$, amplify to strong ones length by length~\cite{Yao82,Gol01}, in both the standard and the io setting. Goldreich--Levin~\cite{GL89}: if $f$ is one-way, then $\langle r,s\rangle$ is unpredictable from $(f(r),s)$. In particular, $(f(r),s,\langle r,s\rangle)$ and $(f(r),s,1\oplus\langle r,s\rangle)$ are indistinguishable. A distinguisher with advantage $\varepsilon$ gives a predictor with advantage $\varepsilon/2$ and an inverter with success $\poly(\varepsilon/n)$. HILL~\cite{HILL99} builds a pseudorandom generator (PRG) from any OWF.

\paragraph{Average-case classes.} $(\NP,\PSamp)\subseteq\HeurBPP$ means that for every $L\in\NP$, every samplable $D$ and every polynomial $q$, a probabilistic polynomial-time algorithm decides $L$ correctly (with probability $\ge3/4$ over its coins) on all but a $1/q(n)$ fraction of $D_n$, at all large $n$~\cite{BT06}. $\HeurPpoly$ is the same with polynomial-size circuits. Impagliazzo and Levin~\cite{IL90} show that $(\NP,U)\subseteq\HeurBPP$ implies $(\NP,\PSamp)\subseteq\HeurBPP$; their reduction is uniform, so it also gives the nonuniform analogue.

\paragraph{Hashing.} For a set $S$ of size $c$ and a uniformly random $h$ from a pairwise-independent family of maps into $\bits^k$, let $Z=|S\cap h^{-1}(0^k)|$ and $\mu=c2^{-k}$. Then $\E Z=\mu$ and $\mathrm{Var}(Z)\le\mu$.
\begin{lemma}\label{lem:hash}
(i) If $\mu\in[1/4,1/2]$, then $\Pr[Z=1]\ge\mu-\mu^2\ge 3/16$. (ii) Always $\Pr[Z=1]\le\mu$, and if $\mu\ge2$ then $\Pr[Z=1]\le 4/\mu$.
\end{lemma}
\begin{proof}
(i) Use $\one[Z=1]\ge Z-Z(Z-1)$ and $\E[Z(Z-1)]\le\mu^2$. (ii) $\Pr[Z=1]\le\E Z$. For $\mu\ge2$, Chebyshev gives $\Pr[Z=1]\le\Pr[|Z-\mu|\ge\mu-1]\le\mu/(\mu-1)^2\le 4/\mu$.
\end{proof}

\section{The structure of Conjecture~B}\label{sec:B}
A \emph{promise-true} distributional search problem is a samplable ensemble of circuits that are always satisfiable, solved or not~\cite{PV20}. Consider:
\begin{quote}
$(\mathrm B^\ast_p)$\quad If $\AvgIso(p)$ holds, then every promise-true samplable ensemble has, for every $q$, a probabilistic polynomial-time search algorithm that finds a witness with probability $\ge1-1/q$ at all large lengths.
\end{quote}
\begin{proposition}\label{prop:Bstar}
\begin{enumerate}
\item $(\mathrm B^\ast_p)$ together with $\AvgIso(p)$ implies that no $\NP$ language is almost-everywhere hard on average over a samplable distribution.
\item If $\AvgIso(p)$ implies $(\NP,\PSamp)\subseteq\HeurBPP$, then $(\mathrm B^\ast_p)$ holds.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) By~\cite[Theorem~6.4]{PV20}, an almost-everywhere hard-on-average distributional $\NP$ problem gives either an OWF or a $\TFNP$ relation with a samplable instance distribution that is hard on average. In both cases this is a promise-true ensemble on which every efficient solver fails with noticeable probability at infinitely many lengths, contradicting $(\mathrm B^\ast_p)$. (2) The algorithm in the proof of Proposition~\Iref{prop:B-easy} finds a witness, not only an isolating circuit.
\end{proof}
So, up to the difference between almost-everywhere and infinitely-often hardness, the hard direction of Conjecture~B is the statement that \emph{isolation on average gives search on average for instances that are guaranteed to be satisfiable}. It splits into two halves:
\begin{itemize}
\item[(B1)] $\AvgIso(p)$ implies that no OWF exists. Theorems~\Iref{thm:main} and~\Iref{thm:io} prove this for injective OWFs, and for OWFs together with iO, and Corollary~\Iref{cor:superbits} proves it with OWFs replaced by super-bits, at every threshold above $N^{-1+\varepsilon}$. Theorem~\Iref{thm:subexp} proves it for one-way functions with arbitrary fibers under subexponential hardness, and Theorem~\Iref{thm:high} shows that every OWF rules out success $1-N^{-\alpha}$.
\item[(B2)] $\AvgIso(p)$, together with the nonexistence of OWFs, makes every samplable $\TFNP$ problem easy on average. By Theorem~\ref{thm:unique} below, this is equivalent to unique search at level $p$. In the construction of~\cite{PV20}, the hard $\TFNP$ problem comes from a two-round public-coin puzzle with perfect completeness. Its instances are uniformly random strings, and every instance has a solution. Theorems~\ref{thm:tfup} and~\ref{thm:nonempty} and Sections~\ref{sec:partial} and~\ref{sec:high} prove (B2), with a nonuniform conclusion, under restrictions on the source or on the way a pruner may fail.
\end{itemize}
Theorem~\Iref{thm:ce} establishes both halves for count-estimating isolators.

\paragraph{B2 reduces to unique search.} The next theorem removes isolation from the question. It shows that isolation matters only through the probability with which it produces a unique solution, and that the hard direction of Conjecture~B is equivalent to the statement that isolation at level $p$ gives search for the isolated instances.

\begin{definition}
$\mathrm{UniqueSearch}(p)$ states the following. For every samplable ensemble $C$ of circuits on $N$ variables with $\Pr[|\Sol(C)|=1]\ge p(N)$, a probabilistic polynomial-time algorithm outputs a point of $\Sol(C)$ with probability at least $p(N)/2$, at all large $N$.
\end{definition}
$\mathrm{UniqueSearch}(p)$ gets weaker as $p$ grows. For solved ensembles it holds if infinitely-often OWFs do not exist, by inverting the sampler as in Proposition~\Iref{prop:A-easy}. The weaker assumption that OWFs do not exist gives it only at infinitely many lengths: an injective io-OWF $f$ makes the solved ensemble $[f(x)=f(r)]$, with witness $r$, a counterexample at all large lengths.

\begin{theorem}[B2 reduces to unique search]\label{thm:unique}
Let $p(N)\ge1/\poly(N)$, nonincreasing.
\begin{enumerate}
\item If $\AvgIso(p)$ and $\mathrm{UniqueSearch}(p)$ hold, then every samplable promise-true search problem has, for every polynomial $q$, a probabilistic polynomial-time algorithm that finds a witness with probability at least $1-1/q$, at all large lengths. Consequently no $\NP$ language is almost-everywhere hard on average over a samplable distribution.
\item $\mathrm{UniqueSearch}(1/(8N))$ alone has the same conclusion.
\item If $(\NP,\PSamp)\subseteq\HeurBPP$, then $\AvgIso(1-1/q)$ and $\mathrm{UniqueSearch}(p)$ hold for every polynomial $q$ and every $p$.
\end{enumerate}
Hence, up to the difference between almost-everywhere and infinitely-often hardness, the hard direction of Conjecture~B at threshold $p$ is equivalent to the implication $\AvgIso(p)\Rightarrow\mathrm{UniqueSearch}(p)$.
\end{theorem}
\begin{proof}
(1) Let $D$ be a promise-true samplable ensemble on $n$ variables and let $q$ be a polynomial. Let $k=\lceil nq(n)\rceil$, and let $D^{k}$ output $G(x_1,\dots,x_k)=\bigwedge_iH_i(x_i)$ for independent $H_i\sim D$. It is promise-true and samplable, on $N=kn$ variables, which is polynomial in $n$.

\emph{Unique search on the product.} By $\AvgIso(p)$, some isolator $I$ makes $C=I(G;\rho)$ uniquely satisfiable with probability at least $p(N)$ at all large $n$. The ensemble of circuits $C$ is samplable. By $\mathrm{UniqueSearch}(p)$, an algorithm outputs a point of $\Sol(C)\subseteq\Sol(G)$ with probability at least $p(N)/2$. So a probabilistic polynomial-time algorithm $S$ solves $D^k$ with probability at least $\eta=n^{-c}$, for a constant $c$ and all large $n$.

\emph{Direct product.} Let $S_1$ embed its input $H$ at a uniform position among $k-1$ fresh draws from $D$, run $S$, and return the corresponding block. For $H$ in the support, let $s(H)$ be the probability that $S_1$ returns a witness of $H$, and let $\mathrm{Bad}=\{H:s(H)<\eta/(2k)\}$ have mass $\delta$. Then $k\,s(H)\ge\sum_i\Pr[S\text{ solves }G\mid H_i=H]$, so the probability that $S$ solves $G$ and some $H_i$ lies in $\mathrm{Bad}$ is less than $\E_H[\one_{\mathrm{Bad}}(H)\,k\,s(H)]\le\eta/2$, while the probability that no $H_i$ lies in $\mathrm{Bad}$ is $(1-\delta)^k$. Hence $\eta\le(1-\delta)^k+\eta/2$, so $\delta\le\ln(2/\eta)/k\le(c\ln n+1)/(nq(n))<1/(2q(n))$ for large $n$. Repeating $S_1$ $\lceil(2k/\eta)\ln(2q)\rceil$ times and verifying each answer with $H$ fails with probability at most $1/(2q)$ outside $\mathrm{Bad}$. This solves $D$ with error below $1/q$ at all large $n$. It is the easy case of direct-product theorems for verifiable puzzles~\cite{CHS05,IJK09}, since $H$ is a public verifier. The consequence follows from Proposition~\ref{prop:Bstar}(1), since the search algorithms work at all large lengths.

(2) Valiant--Vazirani makes $G$ uniquely satisfiable with probability at least $1/(8N)$ on every input. Repeat (1) with this isolator and $p=1/(8N)$, which is still inverse polynomial in $n$.

(3) $\AvgIso$ is Proposition~\Iref{prop:B-easy}. For $\mathrm{UniqueSearch}$, the algorithm of that proof finds a witness of every samplable ensemble, satisfiable or not, with probability $1-1/q$ conditioned on satisfiability up to an additive $1/q$; take $q\ge4/p$.

For the final equivalence: if $\AvgIso(p)$ implies $(\NP,\PSamp)\subseteq\HeurBPP$, then it implies $\mathrm{UniqueSearch}(p)$ by (3). Conversely, if $\AvgIso(p)$ implies $\mathrm{UniqueSearch}(p)$, then by (1) $\AvgIso(p)$ rules out almost-everywhere hard distributional $\NP$ problems.
\end{proof}

Part (2) shows that unique search is the whole difficulty: at uniqueness level $1/N$, which Valiant--Vazirani provides for free, unique search is already as strong as the conclusion of Conjecture~B. The hard direction of Conjecture~B therefore says that raising the uniqueness level from $1/N$ to $p$ by an efficient isolator makes unique search possible at level $p$. On ensembles where the sampler knows the unique witness, unique search is easy without OWFs (it is sampler inversion). So in Pessiland, Conjecture~B is the statement that average-case isolation lets one find unique witnesses that the sampler does not know. Part (1) also removes the need for success $1-1/q$ in $(\mathrm B^\ast_p)$: by direct-product amplification, search with probability $p/2$ on products suffices. The theorem ends with search, and reaches decision only through~\cite{PV20}. Section~\ref{sec:sd} shows that this proviso cannot be removed by relativizing arguments, and determines what search lacks for decision.

\begin{remark}[a relativized limit on the isolation-free route]\label{rem:wee}
Part (2) suggests proving $\mathrm{UniqueSearch}(1/(8N))$ in Pessiland directly, with no isolation hypothesis. This cannot be done by relativizing arguments. Take an oracle in the style of Wee~\cite{Wee06}: a random permutation $\pi$ that can only be accessed through the verifier $V_\pi(x,y)=[\pi(x)=y]$, together with a $\mathsf{PSPACE}$ oracle. Relative to such an oracle no OWF exists~\cite{Wee06}, while the samplable ensemble $C_y=V_\pi(\cdot,y)$, for uniform $y$, has exactly one solution on every instance and is hard to search, by the standard lower bound for inverting a random permutation with few queries~\cite{GT00}. So ``no OWF $\Rightarrow\mathrm{UniqueSearch}(p)$'' fails relative to this oracle for every $p$, including $p=1$, and the identity map isolates $C_y$ with certainty. Any proof of (B2) must therefore apply the isolation hypothesis to auxiliary ensembles, as in Part (1), and cannot relativize. We have checked this argument only at the level of the cited oracle properties; we do not claim that $\AvgIso$ holds relative to this oracle, so it is not offered as an oracle that separates isolation from search.
\end{remark}

\paragraph{Two oracles.} The following theorems settle two questions left open above: whether the hard direction of Conjecture~B has a relativizing proof with a uniform conclusion, and whether it has one with a nonuniform conclusion. The first is proved here. The proof of the second is long and is given in Appendix~\ref{app:tree}, after an outline of its idea.

\begin{theorem}[perfect isolation with hard uniform search]\label{thm:oracle}
There is an oracle $O$ relative to which: (i) one deterministic polynomial-time transformation isolates every satisfiable $O$-circuit perfectly; (ii) every solved samplable ensemble has uniform search with error $1/q$ for every $q$, so no OWF exists, even infinitely often, and $\NP^O\subseteq\mathsf P^O/\poly$; (iii) a total relation with a unique witness on uniform instances defeats every uniform probabilistic polynomial-time solver except with probability $2^{-n/3}$; (iv) a language in $\mathsf{UP}^O\cap\mathsf{coUP}^O$ on uniform inputs is outside $\HeurBPP^O$.
\end{theorem}
\begin{proof}
\emph{The oracle.} For $j\ge1$ let $a_j\in\bits^j$ be a block, to be chosen in the last step, and put
\[
d_j=j(j+1)/2,\qquad s_j=a_1a_2\cdots a_j,\qquad V=\{s_j:j\ge1\},\qquad O=\mathrm{TQBF}\oplus V ,
\]
with $s_0$ the empty string. The first component is ordinary TQBF, with no access to $V$. The second marks one string at each triangular length $d_j$, and a positive answer at level $j$ reveals all marked strings through that level, because the query itself is $s_j$. Circuits, samplers and algorithms may query $O$, and the length of a query is charged to the size of the circuit. Write $O_{\le j}$ for the oracle in which $V$ is truncated to the levels $1,\dots,j$. Given $s_j$ and an oracle circuit $H$, let $c_j(H)$ be the lexicographically first solution of $H^{O_{\le j}}$, or $\bot$ if there is none. It is computable in polynomial time with TQBF: once the prefix $s_j$ is explicit, evaluating $H$ on an assignment takes polynomial space, including its TQBF gates, and the assignments can be enumerated in the same space. Parts (i) and (ii) hold for every sequence of blocks.

\emph{(i) Isolation.} Let $M$ bound the levels that $H$ can query, for example its description length, and let
\[
j^\ast=\min\bigl\{j\in\{0,\dots,M\}:\ c_j(H)\ne\bot\ \text{and}\ H^O(c_j(H))=1\bigr\}.
\]
If $H^O$ is satisfiable, $j^\ast$ exists, since $O_{\le M}$ answers every query of $H$ as $O$ does. The pruned circuit accepts exactly $c_{j^\ast}(H)$, and it is built without knowing $j^\ast$. On input $w$ it evaluates $H^O(w)$ and rejects if the value is zero. Let $b$ be the largest level of a positive $V$-query in this evaluation, or $0$ if there is none. Then $s_b$ is known, and
\begin{equation}\label{eq:trunc}
H^{O_{\le j}}(w)=1\qquad\text{for all }j\ge b,
\end{equation}
because every answer in the actual evaluation agrees with the truncated one, also for adaptive queries. The circuit now scans $j=0,1,\dots$ in order. At each $j\le b$ it computes $c_j(H)$ from the known prefix and skips $\bot$. For a candidate it evaluates $H^O(c_j(H))$. If the candidate passes, the circuit accepts $w$ exactly when $w=c_j(H)$, and halts. If the candidate fails, the circuit updates $b$ and the stored prefix whenever this evaluation reveals a higher positive query, and continues with the next level.

The scan cannot get stuck. Suppose it reaches its current last known level $j=b$. By~\eqref{eq:trunc} the candidate $c_b(H)$ exists. If it fails under $O$, the actual and the truncated evaluation of $H$ on it differ, and the first difference is a positive $V$-query above level $b$ in the actual evaluation. This supplies a longer prefix, and increasing $b$ preserves~\eqref{eq:trunc}. So every solution $w$ reaches the same first passing candidate $c_{j^\ast}(H)$, even if different solutions first reveal different prefixes, and at most $M+1$ levels are visited. The computation is deterministic polynomial time with $O$ and compiles uniformly into a circuit on the variables of $H$, with $H$ hardwired. Exactly one assignment is accepted, and it satisfies $H$.

\emph{(ii) Solved search.} Fix a solved sampler and a polynomial $q$. Draw $t\ge q$ independent training pairs $(H_i,w_i)$, evaluate each $H_i^O(w_i)$, and keep the longest prefix found. Let $B$ be its level. For a fresh pair $(H,w)$ let $R$ be the level revealed by the evaluation of $H^O(w)$. The $t+1$ pairs are independent and identically distributed, so a specified one attains the strict maximum of the revealed levels with probability at most $1/(t+1)$. Hence
\[
\Pr[R>B]\le\frac1{t+1}.
\]
This holds for every sequence of blocks, also for blocks chosen adversarially against the sampler: no property of the blocks is used, only that the fresh instance is distributed like the training instances. When $R\le B$, run the scan of part~(i) on $H$, starting from the prefix $s_B$ and without $w$. The witness $w$ is used only to know that~\eqref{eq:trunc} holds with $b=B$. The argument above applies unchanged: the candidate at the last known level exists, a failing candidate reveals a longer prefix, and within $M+1$ levels the scan outputs a candidate that passes under $O$, which is a verified solution of $H$. If the scan runs out of known levels, report failure. The error is at most $1/(t+1)<1/q$.

For a polynomial-time map $f$, the circuits $[f(u)=f(x)]$ for uniform $x$, with the witness $x$, form a solved ensemble, so $f$ is inverted with probability $1-1/q$ at every length and there is no one-way function, even infinitely often. For $\NP^O\subseteq\mathsf P^O/\poly$, a single prefix $s_M$, for a polynomial bound $M$ on the levels that the verifier queries at a given length, is advice with which the TQBF component decides the existence of a witness.

\emph{(iii) and (iv) The hard problems.} For $|x|=n$ let
\[
R^O(x,w)=\bigl[\,|w|=d_n\ \wedge\ w\in V\,\bigr],\qquad L^O=\{x:\langle x,a_{|x|}\rangle=1\}.
\]
The relation is total with the unique witness $s_n$, and $s_n$ is the unique certificate for either answer about membership in $L^O$, so $L^O\in\mathsf{UP}^O\cap\mathsf{coUP}^O$.

Fix the blocks through $n-1$. Consider one uniform machine on a uniform input $x\in\bits^n$, with a clock of $Q$ steps and a random tape $\rho$, and run it with $O_{\le n-1}$. For a candidate block $a\in\bits^n$ let $D(a)$ be the probability that this simulated run asks a $V$-query, at any level $j\ge n$, whose first $d_n$ bits are $s_{n-1}a$. Each query matches at most one $a$, so $\E_aD(a)\le Q2^{-n}$. Once $a_n=a$ is fixed, the run under any extension of the oracle differs from the simulation with probability at most $D(a)$: the first differing query is answered positively by the real oracle, so it is some $s_j$ with $j\ge n$, which begins with $s_{n-1}a_n$. This is why the definition of $D$ counts queries at all higher levels.

Let $S(a)$ be the probability that the simulated search output equals $s_{n-1}a$. Its average over $a$ is at most $2^{-n}$, and the real search success is at most $S(a)+D(a)$. For decision let $h(x)=\E_\rho(-1)^{A(x;\rho)}$ for the simulated answer $A(x;\rho)$, with malformed answers read as zero, and $\hat h(a)=\E_xh(x)(-1)^{\langle x,a\rangle}$. The simulated success is $1/2+\hat h(a)/2$, and by Parseval's identity and the Cauchy--Schwarz inequality
\[
\E_a|\hat h(a)|\le\Bigl(2^{-n}\sum_a\hat h(a)^2\Bigr)^{1/2}\le2^{-n/2}.
\]
The real success is at most $1/2+|\hat h(a)|/2+D(a)$.

\emph{The choice of blocks.} At step $n$ run the first $n$ machines of a standard enumeration with clock $Q=n^{\lceil\log_2n\rceil}$, forcing a default output at a timeout. Let $a_n$ be the lexicographically first $a$ such that, for all these machines,
\[
S(a)+D(a)\le2^{-\lceil n/3\rceil}\qquad\text{and}\qquad|\hat h(a)|/2+D(a)\le2^{-\lceil n/4\rceil},
\]
and $a_n=0^n$ if there is none. By Markov's inequality and a union bound, the fraction of excluded blocks is at most
\[
n\Bigl(2^{\lceil n/3\rceil}(Q+1)2^{-n}+2^{\lceil n/4\rceil}\bigl(2^{-n/2}/2+Q2^{-n}\bigr)\Bigr)=o(1),
\]
so the default is not used at large $n$. Every polynomial-time machine eventually runs within these clocks, and the two inequalities hold whatever blocks are chosen later. All the tests are finite computations, so $O$ is computable. This gives (iii) and the bound $1/2+2^{-n/4}$ on the success of every uniform probabilistic polynomial-time decider for $L^O$ on uniform inputs. A heuristic that is correct with probability $3/4$ on nine tenths of the inputs has success at least $27/40$, so $L^O$ is outside $\HeurBPP^O$, which is (iv).
\end{proof}
So the hard direction of Conjecture~B with the uniform conclusion $\HeurBPP$ has no relativizing proof, even for perfect isolation. Since $\NP^O\subseteq\mathsf P^O/\poly$, the oracle is consistent with Theorem~\Iref{thm:ce}. The hidden prefix fits in polynomial advice, so this oracle says nothing about the nonuniform form of the question. A more involved construction settles that form too.

\begin{theorem}[a B2 separation against advice]\label{thm:advice}
There is a computable oracle $A$ relative to which:
(i) $\AvgIso(1/\log^*N)$ holds with uniform pruners, and with nonuniform pruners every uniform promise-true ensemble is isolated with probability $1-\negl(N)$;
(ii) every solved samplable ensemble has a uniform deterministic search algorithm with negligible average error, so no OWF exists, even infinitely often;
(iii) for one relation in $\mathsf{TFNP}^A$ on uniform inputs, every polynomial-size oracle circuit family has negligible success at all large lengths, and some language in $\NP^A$ on uniform inputs has inverse-polynomial error for every polynomial-size circuit family at all large lengths.
Hence $\mathrm{UniqueSearch}^A((\log N)^{-a})$ fails even with advice, for every fixed $a>0$. Moreover, for every positive, nonincreasing, polynomial-time computable $p(N)\to0$ the oracle can be chosen to satisfy (ii), (iii) and $\AvgIso(p)$ with uniform pruners.
\end{theorem}
\begin{proof}[Proof idea]
At each stage the oracle is chosen from a tree of possible tables. A parent table contains every positive entry of its children and, in a fresh part indexed by the heights, marks one random solution of each circuit with sufficiently many solutions. The marks are too sparse to support search (each prescribed entry is positive with probability $T^{-9/10}$ for a superpolynomial $T$), but a pruner that guesses the stage and the two height indices, each from a range of size $O((\log^*N)^{1/4})$, can intersect its input with the mark predicate, so its success is $\Omega((\log^*N)^{-1/2})$. Circuits with few solutions are handled by coloring each table by the samplers that are promise-true there: a typical node has many descendants of its own color at a lower height, so a typical sampled circuit has solutions in many independent subtrees, most of which persist at the node despite negative queries. Two adjacent stages overlap, through a rectangular array of node pairs, which gives hardness at all large lengths rather than on a sparse sequence. A space-bounded computation oracle makes the baseline solutions, and hence solved search, easy. The full proof is in Appendix~\ref{app:tree}.
\end{proof}
The hidden prefix of Theorem~\ref{thm:oracle} left the nonuniform form of the question open. Theorem~\ref{thm:advice} settles it at every threshold that tends to zero: the hard direction of Conjecture~B, even with the conclusion $(\NP,\PSamp)\subseteq\HeurPpoly$ and even for almost-everywhere hardness, has no relativizing proof at any threshold $p(N)\to0$. The source in (iii) has many witnesses, in line with Theorem~\ref{thm:tfup} below. The pruner reads $H$ to address the mark predicate, so it is not a menu isolator, in line with Theorem~\Iref{thm:menu}. The argument needs uniform samplers: knowing the three active heights as advice suffices to prune their typical outputs.

\paragraph{Algebraic and quantum access.} A search algorithm might try to use a low-degree representation of the verifier. The uniform hardness in Theorem~\ref{thm:oracle} survives this, in the two-oracle model of Aaronson and Wigderson~\cite{AW09}. For a Boolean oracle $B$, an \emph{extension} $\tilde B$ supplies, for each length $m$ and each finite field $K$, evaluations of a polynomial on $K^m$ that agrees with $B$ on $\bits^m$ and has degree at most two in each variable. Queries are charged for their length, and a quantum query adds the answer reversibly to an answer register.

\begin{theorem}[algebraic and quantum queries]\label{thm:alg}
There are an oracle $O=\mathrm{TQBF}\oplus V$ of the form used in Theorem~\ref{thm:oracle} and an extension $\tilde O$ such that parts~(i) and~(ii) of Theorem~\ref{thm:oracle} hold for $O$, and every uniform polynomial-time quantum algorithm with query access to $O$ and $\tilde O$ solves the total search problem of part~(iii) with probability at most $2^{-n/3}$, and decides the language of part~(iv) on uniform inputs with probability at most $1/2+2^{-n/4}$, at all large $n$.
\end{theorem}
\begin{proof}
We use the notation of the proof of Theorem~\ref{thm:oracle}: blocks $a_j\in\bits^j$, levels $d_j=j(j+1)/2$, marked strings $s_j$, the relation $R^O$ with the unique witness $s_n$, and the language $L^O=\{x:\langle x,a_{|x|}\rangle=1\}$. Parts (i) and (ii) of that theorem hold for every sequence of blocks. So choose the blocks independently and uniformly, and choose $\tilde O$ uniformly among the extensions of $O$, independently for each length and field. An algorithm with $q$ queries of length at most $q$ reaches finitely many pairs of a length and a field, because the encoding of the field is part of the query.

\emph{Local dependence.} Fix a length $m$ and a field $K$, and let $Y\subseteq K^m$ be finite. Let $J(Y)\subseteq\bits^m$ be the set of Boolean points $z$ such that every multilinear polynomial that vanishes on $Y$ vanishes at $z$. The evaluations at the Boolean points are a basis of the dual of the space of multilinear polynomials, and $z\in J(Y)$ means that the evaluation at $z$ lies in the span of the evaluations at the points of $Y$. So $|J(Y)|\le|Y|$. For a Boolean point $z\notin J(Y)$ some multilinear $g$ vanishes on $Y$ with $g(z)=1$, and
\[
g(y)\cdot\prod_{i:z_i=1}y_i\prod_{i:z_i=0}(1-y_i)
\]
has degree at most two in each variable, vanishes on $Y$ and on the other Boolean points, and equals one at $z$. Adding a multiple of it is a bijection between the extensions of two Boolean tables that differ only at $z$, and it does not change the values on $Y$. Hence, for a uniform extension, the joint law of the values on $Y$ depends only on the entries of the Boolean table in $J(Y)$~\cite[Lemmas~4.3--4.6]{AW09}, \cite[Lemma~3.6]{BEZ26}. For a list of points at several lengths and fields the same holds with the union of the sets $J$, which has at most as many elements as the list.

\emph{Averaged probabilities are polynomials.} Consider a quantum algorithm with $q$ queries, to $O$ or to $\tilde O$, and any event defined by a measurement of its final state. We claim that the probability of the event, averaged over the uniform extension, is a multilinear polynomial of degree at most $2q$ in the entries of the Boolean table~\cite[Theorem~4.2]{BEZ26}. Write the computation as an alternation of fixed unitaries and queries. A query maps a basis state with query point $y$ and answer register $b$ to the basis state with $b$ replaced by $b$ plus the answer at $y$. So the amplitude of a final basis state is a sum over sequences of intermediate basis states. Each sequence names $q$ query points and the $q$ answers that it assumes, and it contributes a coefficient that does not depend on the oracles, times the indicator that the answers at these points are the assumed ones. The probability of the event is a sum of products of an amplitude and a conjugate amplitude. Each term is therefore a constant times the indicator that prescribed answers occur at a list of at most $2q$ points. By the local dependence the expectation of this indicator over the extension is a function of at most $2q$ Boolean entries: one for each Boolean query on the list, and the entries in the sets $J$ for the others. A function of at most $2q$ bits is a multilinear polynomial of degree at most $2q$, and the claim follows by summation.

\emph{A derivative bound.} Let $P$ be a multilinear polynomial of degree $d$ with values in $[0,1]$ on the Boolean cube, and let $e_a$ be the unit vectors. Then
\begin{equation}\label{eq:deriv}
\sum_a|P(e_a)-P(0)|\le8(d+1)^3 .
\end{equation}
To see this, split the coordinates into two parts by the sign of $P(e_a)-P(0)$. For one part, set its coordinates to independent bits of mean $u$ and the other coordinates to zero. The expectation $p(u)$ of $P$ is a polynomial of degree at most $d$, lies in $[0,1]$ for $u\in[0,1]$, and $p'(0)$ is the sum of $P(e_a)-P(0)$ over the part. The function $g(\theta)=p((1-\cos\theta)/2)$ is a trigonometric polynomial of degree at most $d$ with values in $[0,1]$, so its Fourier coefficients have modulus at most one, and $g''(0)=p'(0)/2$. Hence $|p'(0)|=2|g''(0)|\le2\sum_{|j|\le d}j^2\le4(d+1)^3$. Adding the two parts gives~\eqref{eq:deriv}.

\emph{One length.} We adapt the averaged polynomial argument of~\cite[Section~5]{BEZ26} to nested marks and a uniform input. Fix $n$, a quantum algorithm with at most $q$ queries of length at most $q$, and every block except $a_n$. Let $M=2^n$. Introduce a formal variable $Z_a$ for each $a\in\bits^n$. At every level $j\ge n$ within reach, put $Z_a$ at the entry $s_{n-1}a\,a_{n+1}\cdots a_j$ of $V$, for each $a$, and set the other entries of that level to zero. The levels below $n$ and the component TQBF are fixed. Every oracle bit is now a constant or a single variable, the assignment $Z=e_a$ is the real oracle with $a_n=a$, and $Z=0$ is the oracle with no marks from level $n$ on. Every Boolean assignment to $Z$ defines a Boolean oracle, and the claim above applies to it. A variable may occupy several entries, one at each level, so after the substitution we reduce $Z_a^2$ to $Z_a$. This does not change the values on the cube or increase the degree.

For search, append to the algorithm a query that checks its output against the mark at level $n$. The probability that the check succeeds, averaged over the extension, is a multilinear polynomial $P(Z)$ of degree at most $2(q+1)$ with values in $[0,1]$ on the cube, and $P(0)=0$. By~\eqref{eq:deriv}, the success probability averaged over $a_n$, the input and the extension is
\[
\frac1M\sum_aP(e_a)\le\frac{8(2q+3)^3}M .
\]

For decision, fix both oracles for a moment, write $\sigma_x\in[-1,1]$ for the expectation of $(-1)^{\text{output}}$ on input $x$, and let $C=\E_x(-1)^{\langle x,a_n\rangle}\sigma_x$. The success probability on a uniform input is $(1+C)/2$. Now $C^2$ is the average over independent uniform $x,y$ of $(-1)^{\langle x+y,a_n\rangle}\sigma_x\sigma_y$, and $\sigma_x\sigma_y=2P_{xy}-1$, where $P_{xy}$ is the probability that two independent runs, on $x$ and on $y$, give equal outputs. The two runs form one algorithm with $2q$ queries to the same pair of oracles. So the average of $P_{xy}$ over the extension is a multilinear polynomial $Q_{xy}(Z)$ of degree at most $4q$ with values in $[0,1]$, and
\[
\E\,C^2=\E_{x,y}\frac1M\sum_a(-1)^{\langle x+y,a\rangle}\bigl(2Q_{xy}(e_a)-1\bigr),
\]
where the expectation on the left is over $a_n$ and the extension. Replacing $Q_{xy}(e_a)$ by $Q_{xy}(0)$ changes the right side by at most $16(4q+1)^3/M$, by~\eqref{eq:deriv}. Afterwards the sum over $a$ vanishes unless $x=y$, which has probability $1/M$. So $\E\,C^2\le(16(4q+1)^3+1)/M$.

\emph{All lengths.} At length $n$ consider the first $n$ machines of a standard enumeration of quantum algorithms, with the clock $q=n^{\lceil\log_2n\rceil}$, which also bounds the number and the lengths of their queries. The two bounds hold for every choice of the other blocks, so they hold on average over all blocks and extensions. By Markov's inequality, a given machine has search success above $2^{-n/3}$ with probability $O(q^32^{-2n/3})$, and it has $C>2\cdot2^{-n/4}$, that is, decision success above $1/2+2^{-n/4}$, with probability at most $\Pr[C^2>4\cdot2^{-n/2}]=O(q^32^{-n/2})$. The probability that one of the $n$ machines violates a bound at length $n$ is therefore $O(nq^32^{-n/2})$, which is summable. By the Borel--Cantelli lemma, almost every choice of the blocks and the extensions violates only finitely many of the bounds. Fix such a choice. Every polynomial-time quantum algorithm is among the first $n$ machines and runs within the clock for all large $n$, so the two bounds of the theorem hold for it at all large $n$.
\end{proof}
So the uniform form of the hard direction of Conjecture~B has no proof that algebrizes in this sense, even for quantum solvers. The statement concerns these degree-two extensions. The multilinear extension of a single marked point reveals the point one bit at a time: set one coordinate to a bit and all the others to a field element different from $0$ and $1$.

The nonuniform oracle of Theorem~\ref{thm:advice} can be protected in the same way, and there the solver may also be given quantum advice.

\begin{theorem}[the tree oracle with algebraic queries and quantum advice]\label{thm:qadvice}
The oracle $A$ of Theorem~\ref{thm:advice} can be chosen together with an extension $\tilde A$, both computable, so that parts~(i) and~(ii) of that theorem hold for $A$ and the two lower bounds of part~(iii) hold for polynomial-size quantum circuits with query access to $A$ and to $\tilde A$ and with polynomially many qubits of advice. The advice may depend on both oracles and on the input length. The same is true for the oracles with $\AvgIso(p)$ in the last sentence of Theorem~\ref{thm:advice}.
\end{theorem}
In particular the bounds hold for classical circuits with access to $\tilde A$, and for quantum circuits with classical advice and access to $A$ alone. These two cases have short proofs, given first in Appendix~\ref{app:qadvice}.
\begin{proof}[Proof outline]
The full proof is in Appendix~\ref{app:qadvice}. Stage $i$ of the construction behind Theorem~\ref{thm:advice} has an input length $n$, a size bound $D$ that is superpolynomial in $n$, and a relation $V(x,w)$ on $x,w\in\bits^n$ in which every $x$ has a marked $w$. Part~(iii) follows once, at every large stage, no circuit whose description, queries and advice are bounded by $\sqrt D$ finds a marked $w$ for more than a $1/D$ fraction of the inputs $x$. The construction supplies two facts: answers outside the tables of the current stage and the next one are fixed by the history, and any $r$ prescribed entries of these tables are positive simultaneously with probability at most $T^{-9r/10}$, for a threshold $T=D^{100(i+1)}$. The proof has four steps.
\begin{enumerate}
\item \emph{Removing the advice} (Section~\ref{app:tests}). If some advice state has success above $1/D$, then a procedure built with the two-projector method of Marriott and Watrous~\cite{MW05} passes $D^{10}$ separate verification tests, on disjoint blocks of inputs, with probability at least $2^{-\sqrt D-1}$ when started on the maximally mixed state. It makes at most $D^{32}$ queries and needs no advice (compare~\cite{Aar05}).
\item \emph{Removing the extension} (Section~\ref{app:simulation}). Averaged over the uniform extension, a computation with $Q$ queries is reproduced by one with $2Q(Q+1)$ Boolean queries. This is the simulation theorem of Barouch Essayag and Zabokritskiy~\cite[Theorem~1.4]{BEZ26}; Lemma~\ref{lem:simulation} proves the version for several lengths and fields that is needed here.
\item \emph{Removing the tables} (Sections~\ref{app:layers} to~\ref{app:budget}). The random rows of the current tables are ordered in $O(\log\log D)$ layers. In each layer every query is expanded into a main part and error parts of small norm, the terms with many error factors are discarded, and the others are computations that no longer query the layer. At the last layer, which is $V$ itself, a computation with fewer error factors than tests cannot pass all the tests. The resulting bound on the averaged probability of passing all tests is $D^{-24D}$.
\item \emph{Fixing the oracles} (Section~\ref{app:fix}). Comparing the two bounds, a fixed circuit has good advice with probability at most $2^{\sqrt D+1}D^{-24D}$ over the tables and the extensions. A union bound over circuits, Markov's inequality for the good events of the construction, and a computable choice of the extension polynomials by conditional sums give computable $A$ and $\tilde A$ with no violation at any large stage.
\end{enumerate}
The decision bound follows from the search bound as in Theorem~\ref{thm:advice}.
\end{proof}
So the nonuniform form of the hard direction of Conjecture~B, at any threshold $p(N)\to0$, has no proof that algebrizes in this sense either, even when the solver is a quantum circuit with quantum advice. Isolation, verification and the absence of one-way functions refer to the Boolean oracle; only the solver receives the extension.

\paragraph{Partial results for general pruners.} The next two theorems prove the nonuniform conclusion of (B2) under a restriction on the source or on the pruner. Section~\ref{sec:partial} continues this line.

\begin{theorem}[B2 for unique-witness total relations]\label{thm:tfup}
If $\AvgIso(p)$ holds with $p(N)\ge c_0/\log N$ for a constant $c_0>0$, then every samplable distribution on instances of a polynomial-time verifiable total relation with exactly one witness per instance has polynomial-size circuits that find the witness with probability $1-1/q$, for every polynomial $q$ and all large lengths. No assumption on OWFs is needed.
\end{theorem}
\begin{proof}
\emph{A hard unique relation.} Suppose the conclusion fails for a verifier $R$ and a samplable distribution $D_n$, at some polynomial $q$. Then there is a sequence $\Lambda$ of lengths on which, for each fixed exponent, all circuits of that size eventually have success below $1-1/q$: for the exponent $j$ take the next larger length at which even size $n^j$ fails. Let $X$ consist of $t=\lceil nq(n)\rceil$ independent instances, with the tuple $w(X)$ of their unique witnesses. Every polynomial-size circuit family finds $w(X)$ with negligible probability along $\Lambda$. Indeed, suppose a solver for tuples has success $\eta\ge n^{-c}$ infinitely often on $\Lambda$. Embed a single instance at a random position among fresh samples, and let $\delta$ be the mass of the instances whose embedded coordinate is solved with probability below $\eta/(2t)$. Separating the batches with no such coordinate from the batches in which some such coordinate is solved gives $\eta\le(1-\delta)^t+\eta/2$, so $\delta\le\ln(2/\eta)/t<1/(2q)$ eventually. Repetition with verification, and then fixing the coins, contradicts the choice of $\Lambda$.

So for an independent uniform mask $z$ of the length of $w(X)$, the two distributions
\begin{equation}\label{eq:twolaws}
\bigl(X,z,\langle z,w(X)\rangle\bigr)\qquad\text{and}\qquad\bigl(X,z,1\oplus\langle z,w(X)\rangle\bigr)
\end{equation}
are indistinguishable by polynomial-size circuits along $\Lambda$. This is Goldreich--Levin in its list-decoding form~\cite{GL89}: a distinguisher gives a predictor of the hidden bit, the predictor lists $w(X)$ for a noticeable fraction of the tuples, and $R^{\otimes t}$ verifies the list. No sampler for the labeled triples is needed. All lengths below are polynomial in $n$ and may be padded.

\emph{A group of hidden bits.} Let $L=\lceil\log_2n\rceil$, let $K$ be a positive integer to be chosen at the end, and put
\[
m=2(KL)^2,\qquad r=m/2-1,\qquad W=2KL .
\]
Sample $m$ independent tuples $X_i$ as above, independent masks $z_i$, independent fair bits $c_i$, and a uniform binary $r\times m$ matrix $A$. For the analysis only, set $B_i=c_i\oplus\langle z_i,w(X_i)\rangle$. These are independent fair bits, and the sampler never computes them. The variables of the group circuit are a color $e\in\bits$, a tag $u\in\F_2^m$ and witness fields $v_i$. It requires
\begin{equation}\label{eq:group}
u\ne0,\qquad Au=0,\qquad\begin{cases}R^{\otimes t}(X_i,v_i)=1\ \text{ and }\ c_i\oplus\langle z_i,v_i\rangle=e&\text{if }u_i=1,\\ v_i=0&\text{if }u_i=0.\end{cases}
\end{equation}
So a tag may use only positions whose hidden bit equals the color, and it must be a nonzero vector of the kernel of $A$. One of the two colors occupies at least $m/2>r$ positions, and the columns of $A$ there are linearly dependent, which gives a permitted nonzero tag. Since witnesses are unique, each permitted tag and color determine exactly one assignment. Call a group \emph{central} if the number of ones among the $B_i$ lies within $W$ of $m/2$; the same then holds for the zeros. By Hoeffding's inequality a group is central with probability $\pi\ge1-2\exp(-2W^2/m)=1-2e^{-4}$.

\emph{Selecting a group using only the other groups.} Use $L$ independent blocks. Each block contains $G=2^h-1$ independent groups, indexed by the nonzero strings of $h$ bits, where $2^h$ is the smallest power of two that is at least $L^3$, and an independent uniform public target $T\in\F_2^h$. Write $Z_g=1$ if group $g$ is central. Group $g$ \emph{responds} if
\begin{equation}\label{eq:respond}
\bigoplus_{a\ne g:\,Z_a=1}a=T .
\end{equation}
This test omits the whole group $g$. A block is \emph{entered} if no earlier block has a response. All responders of an entered block are \emph{eligible}. If no block has a response, a fallback is eligible.

In a block let $\Delta=T\oplus\bigoplus_{a:Z_a=1}a$. Group $g$ responds iff $\Delta=g$ when $g$ is central, and iff $\Delta=0$ when it is not. So if $\Delta\ne0$, there is exactly one response if group $\Delta$ is central and none otherwise, and if $\Delta=0$, exactly the noncentral groups respond. The target is uniform and independent of the groups, so $\Delta$ is uniform, and
\[
\Pr[\text{some block has }\Delta=0]\le\frac L{G+1},\qquad\Pr[\text{a block has a central response}]=\frac{\pi G}{G+1}>\frac12
\]
for large $n$. By independence of the blocks the fallback is eligible with probability at most $2^{-L}$. Let $E_{bg}$ be the event that group $g$ of block $b$ is eligible. It is independent of the data of that group, and since each group responds with probability $1/(G+1)$ and block $b$ is entered with probability at most $2^{-(b-1)}$,
\begin{equation}\label{eq:elig}
\sum_{b,g}\Pr[E_{bg}]=\sum_{b=1}^L\Pr[\text{block }b\text{ is entered}]\cdot\frac G{G+1}\le2 .
\end{equation}

\emph{The parent.} The parent circuit has a selector for a block and a group, or for the fallback. For a selected group it asks for the unique full witness tuple at every position outside that group. With these tuples it computes the hidden bits outside the group and verifies that no earlier block responded and that~\eqref{eq:respond} holds. Inside the selected group it uses just~\eqref{eq:group}. For the fallback it asks for all tuples and verifies that no block responded. Encodings are canonical and unused fields are zero in every branch. The circuit always has a solution. Its generator samples only the instances, masks, bits, matrices and targets, and never evaluates a hidden bit. There are $O(K^2L^6)$ positions. Pad to $N=n^C$ for a fixed integer $C$ that does not depend on $K$, and use trivial circuits at the other arities.

\emph{The transfer between neighboring layers.} Fix a group, condition on its eligibility $E_{bg}$, and consider only surviving assignments that select this group. The conditioning leaves the law of the group unchanged. Fix a color $e$. Conditional on $j$ occurrences of $e$ among the hidden bits, the set of their positions is a uniform $j$-subset $S$, and conditional on $S$ each triple $(X_i,z_i,c_i)$ has one of the two laws of~\eqref{eq:twolaws}, independently. These conditional laws are never sampled by the generator. Let $q_j$ be the probability that the pruned circuit retains at least one assignment of color $e$ in this layer, and $a_j$ the probability that it retains exactly one of this color, whatever happens to the other color.

Draw $S$ of size $j$ and a uniform position $i\notin S$, and change the color at $i$ to $e$, that is, resample the triple at $i$ from the other law of~\eqref{eq:twolaws}. Consider the event that some assignment of color $e$ with $u_i=0$ is retained. Before the change its probability is $q_j$. We claim that for $|j-m/2|\le W+1$ the change alters this probability by at most $O(n^{-3})+\negl(n)$ along $\Lambda$. For fixed $S$, the expected number of nonzero kernel vectors of $A$ supported inside $S$ is $(2^j-1)2^{-r}\le2^{W+2}$, so by Markov's inequality the list of these tags is longer than $n^{2K+6}$ with probability $O_K(n^{-6})$. Outside this case fix $A$, $S$, $i$, all the data outside the group, the other triples of the group and their actual witnesses, and hardwire the list of tags into a circuit. This advice is independent of the triple at position $i$. The test builds the parent from a challenge triple placed at position $i$, runs the pruner, and evaluates its output on every assignment that is given by a tag of the list, with $v_i=0$ and with all outside fields filled by their unique witnesses. Because witnesses are unique and the pruner only removes solutions, the list covers every assignment of color $e$ with $u_i=0$, before and after the change. A noticeable difference would therefore give, after fixing the remaining random choices, a polynomial-size distinguisher for~\eqref{eq:twolaws}. The advice contains actual witnesses, and we do not claim that it can be produced uniformly.

With probability $1-2^{-\Omega(m)}$ the matrix $A$ has no nonzero kernel vector of weight below $m/16$: the union bound is $2^{mh_2(1/16)}2^{-r}$, and the binary entropy $h_2(1/16)$ is below $1/2$. After the change, conditional on the new set of $j+1$ positions, the position $i$ is uniform in that set and independent of the triples, the matrix and the pruner. If exactly one assignment of color $e$ survives, its tag uses position $i$ with probability at least $1/16$ on the good event for the matrix. So after the change the tested event has probability at most $q_{j+1}-a_{j+1}/16+2^{-\Omega(m)}$, and we have proved
\begin{equation}\label{eq:layers}
a_{j+1}\le16\bigl(q_{j+1}-q_j+\epsilon_n\bigr),\qquad\epsilon_n=O(n^{-3})+\negl(n)+2^{-\Omega(m)},
\end{equation}
throughout the central range.

\emph{Counting.} Summing~\eqref{eq:layers} over the $j$ with $|j+1-m/2|\le W$ gives at most $16+O(m\epsilon_n)$, because the $q_j$ telescope. For $J\sim\mathrm{Bin}(m,1/2)$ the central binomial coefficient gives $\max_j\Pr[J=j]\le1/(KL)$. So, conditional on eligibility, the probability that the group is central and retains exactly one assignment of color $e$ is at most $(16+o(1))/(KL)$. The estimate is uniform in the group and the block, whose indices can also be fixed as advice.

If the output of the pruner is a singleton, its solution is the only survivor of its group and color, unless it comes from the fallback. Outside a block with $\Delta=0$ every responding group is central. Taking both colors and using~\eqref{eq:elig},
\[
\Pr[\text{isolation}]\le2^{-L}+\frac L{G+1}+\frac{64+o(1)}{KL}.
\]
Choose $K>128C/c_0$. Since $\log_2N\le CL$ and $G+1\ge L^3$, the right side is below $c_0/\log N$ along $\Lambda$, which contradicts $\AvgIso(p)$. The argument applies to uniform and to nonuniform pruners.
\end{proof}
The proof uses uniqueness twice: the advice contains the actual witnesses at the other positions, whereas a general total relation can have exponentially many completions for a single tag, and the parity checks of the selection rule need hidden bits that are well defined.
Theorem~\ref{thm:tfup} is a partial (B2) for general isolators: it handles the unique-witness case of the total search problems in Pass and Venkitasubramaniam's dichotomy, with a nonuniform conclusion. The oracle of Theorem~\ref{thm:oracle} shows that the conclusion cannot be made uniform by relativizing arguments, and the oracle of Remark~\ref{rem:wee}, where unique total search is hard even for circuits, must therefore violate $\AvgIso(c_0/\log N)$.

For constant success, uniqueness of the source witness can be dropped if the pruner never empties its input.
\begin{theorem}[constant success with nonempty output]\label{thm:nonempty}
Fix a constant $p>(\sqrt5-1)/2$. Suppose that every samplable promise-true ensemble has a uniform polynomial-time pruner with success at least $p$ at all large lengths that never deletes all witnesses, on any sampler or pruner tape. Then every samplable promise-true search problem has polynomial-size circuits with average error at most $1/q$ at all large lengths, for every polynomial $q$. The same conclusion holds for two pruners with success bounds $p_1,p_2$ when only the first is required never to empty its input and $p_2+p_1^2/4>1$.
\end{theorem}
\begin{proof}
Suppose not. By the direct product in the proof of Theorem~\ref{thm:unique}(1), applied to circuits (see the paragraph on hard products in Section~\ref{sec:partial}), a product $Y_0$ of $\lceil nq(n)\rceil$ independent samples is solved with negligible probability by polynomial-size circuits along an infinite sequence of lengths; verifiability makes the direct product work for any multiplicity. Prune it to $Y$, which is always satisfiable and is uniquely satisfiable with probability $\beta\ge p$; let $w(Y)$ be its witness on that event. Finding $w(Y)$ on a noticeable part of the conditional law would solve $Y_0$ (run the pruner, then verify). For a fixed $d$ and a uniform $d\times\ell$ matrix $Z$, the triple $(Y,Z,Zw(Y))$ conditioned on uniqueness is therefore indistinguishable from $(Y,Z,U_d)$ by polynomial-size circuits: a distinguisher has a noticeable Fourier coefficient at some nonzero $a\in\F_2^d$, which predicts $\langle a^{\mathsf T}Z,w(Y)\rangle$ and is decoded by Goldreich--Levin.

Take two independent copies $Y_1,Y_2$ with masks $Z_i$ and uniform offsets $c_i\in\bits^d$, and call a witness $v$ of $Y_i$ \emph{active} if $Z_iv+c_i\ne0$. The parent has three disjoint branches: for $i=1,2$, an active witness of $Y_i$ with the other fields zero; and a fallback consisting of an inactive witness of each copy. If some copy has an active witness the parent is satisfiable, and otherwise the fallback is, because each $Y_i$ is nonempty. So the parent is samplable and promise-true, and the hypothesis applies to it.

Condition on both copies being unique; each is active with probability $\alpha=1-2^{-d}$, independently. On both the active and the inactive event, $(Y_i,Z_i,c_i)$ is indistinguishable from $(Y_i,Z_i,U_d)$, since $c_i$ is $Z_iw(Y_i)$ plus either zero or an independent uniform nonzero string. If only copy~1 is active, the parent has a single solution, the branch-1 assignment, and the pruner must keep it. Whether the pruner keeps this assignment is a polynomial-size test of copy~2's data with copy~1 and its witness fixed as advice, so the assignment is also kept, up to negligible error, when both copies are active; symmetrically for branch~2. Hence when both copies are unique and active, both assignments survive, and the success on the parent is at most $1-\beta^2\alpha^2+\negl(n)$. As $p+p^2>1$, a fixed $d$ gives $1-p^2(1-2^{-d})^2<p$, a contradiction.

For the second statement take $d=1$ and let $x,y$ be the probabilities that the second pruner keeps the single assignment when only copy~1, respectively only copy~2, is active. When both are active these are the marginal retention probabilities up to negligible error, so the singleton probability is at most $(1-x)+(1-y)+\negl(n)$. The four activity patterns are equally likely, so the conditional success is at most $(1+x+y+2-x-y)/4=3/4$, and the overall success is at most $1-p_1^2/4+\negl(n)<p_2$.
\end{proof}
The nonemptiness condition is where this argument uses more than success probability: a pruner that occasionally empties its input can make the parent violate the promise on some tapes, even when its error is small. Lemma~\ref{lem:three} sharpens the comparison with three copies, and Corollary~\ref{cor:am} removes the nonemptiness condition when $\mathsf{coNP}\subseteq\mathsf{AM}$.

\begin{remark}[isolation alone does not give search]\label{rem:global}
For an injective OWF $f$, the ensemble $H_y=[f(x)=y]$ with $y=f(U)$ is isolated with probability $1$ by the identity map, while search on it is inversion. So any proof of (B1) or (B2) must apply the hypothesis to auxiliary ensembles built from the hard one, as all our proofs do.
\end{remark}

\begin{remark}[readable structure defeats padding]\label{rem:dummy}
In Proposition~\Iref{prop:hash} and Theorem~\Iref{thm:ce} the decision problem enters the promise-true world through dummy solutions ($b_i=1$). A general isolator outputs $G\wedge[\vec b=\vec1]$ and succeeds with probability $1$. Any gadget whose added solutions can be read off the circuit fails in the same way. In Theorems~\Iref{thm:main} and~\Iref{thm:io}, the added structure is hidden by Goldreich--Levin bits or by obfuscation. Pessiland has neither, so a proof of (B2) for general isolators must hide the added solutions using average-case hardness of $\NP$ alone. The dummy also limits what a search procedure built from an isolator can do. Suppose a polynomial-time $R$, applied to $I(H^+;\rho)$, returns a point $(0,x)$ with $H(x)=1$ with probability at least $1/\poly(n)$ for \emph{every} satisfiable $H$. Then $\mathrm{SAT}\in\mathsf{RP}$: repeat and accept iff some returned $x$ satisfies $H$, which never happens when $H$ is unsatisfiable. So any such procedure must return the dummy almost always on some satisfiable instances, unless $\NP\subseteq\mathsf{RP}$.
\end{remark}

\begin{remark}[where the distributional transfer stops]\label{rem:transfer}
Theorem~\Iref{thm:dtransfer} needs the two sides $\mu_0,\mu_1$ to be samplable separately. For a hard samplable $D$ of an $\NP$ language, the natural candidates are hard-core measures for the label of $D$, restricted to each label. These cannot be sampled without the label. Drawing the slots from $D$ itself does not help either: the event that every block holds a hard-core slot of each label has probability $\delta^{\Theta(t)}$, far below the guaranteed success, and some parents are unsatisfiable. In Pessiland, separately samplable hard sides do not exist at all (Remark~\Iref{rem:worlds}). This is the same obstruction as Remark~\ref{rem:dummy}, seen from the side of the transfer.
\end{remark}

\section{Search versus decision}\label{sec:sd}
Theorem~\ref{thm:unique} ends with search on promise-true ensembles. It reaches decision only through~\cite{PV20}, which excludes almost-everywhere hardness. This section determines what search lacks for the conclusion $(\NP,\PSamp)\subseteq\HeurBPP$ of Conjecture~B, shows by an oracle that the missing condition does not follow from search, and gives a hypothesis on tally languages under which nonuniform search becomes uniform.

\begin{theorem}[search plus density]\label{thm:sd}
$(\NP,\PSamp)\subseteq\HeurBPP$ holds if and only if both of the following hold.
\begin{enumerate}
\item[(i)] Every samplable promise-true search problem has, for every polynomial $q$, a uniform probabilistic polynomial-time algorithm that finds a witness with probability at least $1-1/q$ at all large lengths.
\item[(ii)] For every $\NP$ verifier $V$, every sampler $D$ and every polynomial $q$, a probabilistic polynomial-time algorithm on input $1^n$ outputs, with probability at least $2/3$, the number
\[
\mu_n=\Pr_{x\sim D_n}\bigl[\exists w:\ V(x,w)=1\bigr]
\]
within additive error $1/q(n)$, at all large $n$.
\end{enumerate}
In (i) it suffices to consider $\TFNP$ problems on uniform inputs and solved ensembles.
\end{theorem}
The proof uses the shift idea and the repetition of a public challenge from~\cite{PV20}. The reduction only replays verified preimages of successful transcripts. It never assumes that an inverter returns a uniformly random preimage.
\begin{proof}
\emph{Necessity.} For (ii), run the heuristic for $\{x:\exists w\,V(x,w)=1\}$ on independent samples, with its error set and its per-instance error both below a quarter of the target accuracy, and output the mean. For (i), the algorithm in the proof of Proposition~\Iref{prop:B-easy} finds a witness, not only an isolating circuit.

\emph{Sufficiency.} Fix $V$, $D$ and $q$, and let $\varepsilon=1/(32q(n))$. By (ii) and medians there is an estimator $\hat\mu$ with $|\hat\mu-\mu_n|\le\varepsilon$ except with probability $2^{-n}$. A \emph{row} $R\in\bits^\ell$ consists of coins for this estimator and for $t=\lceil n^2/\varepsilon^2\rceil$ independent draws from $D_n$. Call $R$ \emph{good} if at least $k(R)=\max(0,\lceil t(\hat\mu-2\varepsilon)\rceil)$ of its draws have a witness. By Hoeffding's inequality a uniform row is bad with probability at most $2^{-n}+e^{-2n^2}$, and $k(R)/t\ge\mu_n-3\varepsilon$ whenever the estimate is accurate. The estimator's coins are part of the row because the estimator can overestimate on some tapes.

\emph{A total relation.} Let $M$ be a power of two in $[4(\ell+1)/\varepsilon^2,8(\ell+1)/\varepsilon^2]$. An instance is a table of rows $R_1,\dots,R_M$. A solution is a shift $Z\in\bits^\ell$ together with, for every $i$, witnesses at $k(R_i\oplus Z)$ positions of the row $R_i\oplus Z$. For every table a uniform shift makes each row uniform, so some shifted row is bad with probability at most $M(2^{-n}+e^{-2n^2})<1$. The relation is therefore total, and by (i) a uniform algorithm $S$ solves it on uniform tables with probability at least $1-\varepsilon$. Let $B$ indicate that the output of $S$ is valid, let $Z$ be its shift (zero if $B=0$), and let $I$ be uniform in $[M]$. The map from the table, the coins of $S$ and $I$ to $(Z,B,I,R_I)$ is computable in polynomial time, and inverting it on its own output distribution is a solved search problem. By (i) some uniform algorithm finds a preimage with probability at least $1-\varepsilon$.

\emph{Removing the shift.} The rows are independent, so with $W=(Z,B)$,
\[
\sum_{i=1}^M\mathrm I(R_i;W)\le\mathrm I(R_1,\dots,R_M;W)\le\ell+1 .
\]
By Pinsker's inequality and concavity, $(W,I,R_I)$ is within statistical distance $\sqrt{(\ell+1)/M}\le\varepsilon$ of $(W,I,U_\ell)$. Given a fresh uniform row $R$, run $S$ on a fresh table to get $(Z,B)$, draw $I$, and ask for a preimage of $(Z,B,I,R\oplus Z)$, which is distributed as $(W,I,U_\ell)$. With probability at least $1-3\varepsilon$ we have $B=1$ and the preimage is valid. Running $S$ again on this preimage certifies $k(R)$ positions of its $I$-th row shifted by $Z$, and that row is $R$. So a uniform algorithm $A_0$ certifies $k(R)$ positions of a uniform row with probability at least $1-3\varepsilon$.

\emph{Removing the sampler's coins.} Given coins $u$ for $D_n$, place them at a uniform position of an otherwise fresh row and run $A_0$. The row is uniform and independent of the position, so the resulting algorithm $A(u;\rho)$ outputs a witness of $D_n(u)$ with probability at least $\E[k(R)/t]-3\varepsilon\ge\mu_n-7\varepsilon$. Let $b(u,\rho)$ indicate that $A(u;\rho)$ outputs a witness. The map $(u,\rho)\mapsto(D_n(u),b(u,\rho))$ again defines a solved search problem, so by (i) a uniform algorithm inverts it with error at most $\varepsilon$ on its output distribution. On input $x$, ask for a preimage $(u',\rho')$ of $(x,1)$ and run $A(u';\rho')$. Every valid preimage yields a witness of $x$. The pair $(x,1)$ has probability $D_n(x)\Pr[b=1\mid x]\le D_n(x)$ under the output distribution, so over $x\sim D_n$ a witness is found with probability at least $\Pr[b=1]-\varepsilon\ge\mu_n-8\varepsilon$. Accept iff a witness is found. There are no false positives, and false negatives have total probability at most $8\varepsilon$. By Markov's inequality at most a $32\varepsilon=1/q$ fraction of the inputs are decided with error above $1/4$.

Condition (i) was used only for a total problem on uniform inputs and for two solved ensembles.
\end{proof}

\begin{corollary}[density is a tally question]\label{cor:tally}
Condition (ii) of Theorem~\ref{thm:sd} holds if and only if every tally promise problem in $\mathsf{AM}$ is in $\mathsf{prBPP}$. In particular it holds if every tally language in $\Pi_2^{\mathsf p}$ is in $\BPP$.
\end{corollary}
\begin{proof}
On a unary input, the probability over Arthur's challenge that some response is accepted is a number $\mu_n$ as in (ii), and estimating it within $1/8$ separates completeness $2/3$ from soundness $1/3$. Conversely, for a target accuracy $\eta$ take a grid of thresholds in $[0,1]$ with spacing at most $\eta/4$. For a grid point $u$, the promise problem ``$\mu_n\ge u+\eta/4$ versus $\mu_n\le u-\eta/4$'' is in $\mathsf{AM}$: Arthur sends the coins of polynomially many independent draws from $D_n$, and Merlin supplies witnesses for a $u$ fraction of them. It is tally under a unary pairing of $n$ and the grid index. The largest grid point accepted by the amplified $\mathsf{prBPP}$ algorithms, or zero if there is none, is within $\eta$ of $\mu_n$, whatever the answers off the promise.

For the last statement, every tally promise problem in $\mathsf{AM}$ has a completion in $\Pi_2^{\mathsf p}$. Amplify so that the fraction of Arthur's challenges $r\in\bits^h$ with an accepted response is at least $1-\epsilon$ or at most $\epsilon$, with $\epsilon=2^{-n}$. Ask whether for \emph{every} list of $2(h+n)$ challenges there are a common shift and accepted responses for all the shifted challenges. On yes instances a random shift fails with probability at most $2(h+n)\epsilon<1$. On no instances a uniform list admits such a shift with probability at most $2^h\epsilon^{2(h+n)}<1$, so some list has none.
\end{proof}

\begin{theorem}[easy search with hard decision]\label{thm:oracle2}
There is a computable oracle $O'$ relative to which the following hold.
\begin{enumerate}
\item[(i)] One deterministic polynomial-time transformation isolates every satisfiable $O'$-circuit perfectly.
\item[(ii)] Every samplable promise-true search problem has, for every polynomial $q$, a uniform deterministic polynomial-time algorithm with error at most $1/q$ at all large lengths. In particular there are no OWFs, not even infinitely-often ones.
\item[(iii)] More generally, for every polynomial-time computable $p(N)$ and every $d\ge1$: if a sampler outputs satisfiable circuits with probability at least $p(N)$ at all large $N$, then a uniform polynomial-time algorithm finds a solution with probability at least $p(N)-(N+2)^{-d}$ at all large $N$. In particular $\mathrm{UniqueSearch}(1/(8N))$ and $\mathrm{UniqueSearch}(1/\log N)$ hold.
\item[(iv)] A tally language in $\mathsf{UP}^{O'}$ is outside $\BPP^{O'}$, and a language in $\mathsf{UP}^{O'}$ on uniform inputs is outside $\HeurBPP^{O'}$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{The oracle.} $O'=\mathrm{TQBF}\oplus V'$, with ordinary TQBF. Let $s_1=16$ and $s_{i+1}=2^{s_i^2}$. The set $V'$ contains at most one string of each length $s_i$, its \emph{mark}, and no string of any other length. Stage $i$ of the construction decides whether level $s_i$ has a mark and which. If the marks of some levels are given explicitly and the other levels are treated as empty, then the lexicographically least solution of an oracle circuit is computable in polynomial time with TQBF, as in the proof of Theorem~\ref{thm:oracle}.

\emph{(i) Pruning.} Let $H$ have description length $m$, so that its queries have length at most $m$. The marks of length at most $\lfloor\log_2m\rfloor$ are found by asking all strings of these lengths. At most one further level $s$ lies in $(\log_2m,m]$, because the level after a level $s>\log_2m$ is $2^{s^2}>m$. Let $c$ be the least solution of $H$ when level $s$ is treated as empty. The pruner distinguishes three cases, by computations that it carries out itself.
\begin{itemize}
\item $c$ exists and $H^{O'}(c)=1$. The output accepts exactly $c$.
\item $c$ exists and $H^{O'}(c)=0$. The real evaluation of $H$ on $c$ differs from the simulated one. At the first query where they differ, the two evaluations ask the same string, it has length $s$, and the real answer is positive. So this query is the mark. With the mark, the pruner computes the least solution $c^\ast$ of $H^{O'}$, and the output accepts exactly $c^\ast$, or nothing if $H^{O'}$ is unsatisfiable.
\item $c$ does not exist. The output, on input $w$, evaluates $H^{O'}(w)$ and rejects if the value is zero. Otherwise the real evaluation differs from the simulated one, which rejects, and the first query where they differ is the mark, as before. The output computes from it the least solution $c^\ast$ of $H^{O'}$ and accepts iff $w=c^\ast$. This is a polynomial-size circuit with oracle gates: the first positive query of length $s$ is selected by a circuit, and the least solution is computed from it bit by bit with TQBF gates.
\end{itemize}
In each case the accepted point does not depend on $w$ and is a solution of $H^{O'}$ if there is one. So exactly one solution survives, for every choice of the marks.

\emph{Triples and solvers.} Enumerate triples consisting of a clocked uniform sampler, a clocked rational threshold $p(N)\in[0,1]$ and an integer $d\ge1$. A malformed output of the sampler is read as the zero circuit. For a triple, let the integer $c$ be such that $(N+2)^c$ bounds the number and the lengths of all queries made in sampling an $N$-variable circuit and in evaluating it on one assignment, and let $B=4(c+d+1)$. The \emph{solver} of the triple, on a sampled circuit $H$, finds the marks at all lengths $j$ with $2^j\le(N+2)^B$ by asking all strings of these lengths, computes with TQBF the least solution of $H$ when all other levels are treated as empty, and outputs it. It is deterministic and runs in polynomial time.

Call an arity $N$ \emph{relevant} for the triple at stage $i$, where $s=s_i$, if
\begin{equation}\label{eq:relevant}
s\le(N+2)^c\qquad\text{and}\qquad(N+2)^B<2^s .
\end{equation}
There are finitely many such arities, and they tend to infinity with $i$. If a level within reach of the sampler and of the evaluation is not enumerated by the solver, then it is the level $s$ of a stage at which $N$ is relevant. At a relevant arity every earlier level $s'$ is enumerated, since $2^{s'}\le2^{s'^2}=s\le(N+2)^B$, and every later level is out of reach, since $2^{s^2}>2^s>(N+2)^c$. So at an arity that is relevant at stage $i$ the solver's oracle differs from $O'$, on all strings within reach, at most in the mark of level $s_i$, and at an arity that is relevant at no stage the solver outputs the least solution whenever the sampled circuit is satisfiable.

\emph{Reserved stages.} Each triple has a counter, initially zero. At stage $i$ the construction considers the first $b_i=\lfloor i^{1/3}\rfloor$ triples, and a considered triple is \emph{eligible} if its counter is below $b_i$. The construction checks, by a finite computation, whether some eligible triple has a relevant arity at which its sampler outputs a satisfiable circuit with probability below the threshold $p(N)$, when level $s_i$ is empty. If so, the stage is \emph{reserved}: level $s_i$ stays empty, and the counter of one such triple is increased. Since later levels are out of reach at this arity, the sampler then misses its threshold at this arity under the final oracle too.

Among the first $i$ stages at most $b_i^2=o(i)$ are reserved. Consider a triple whose premise holds under the final oracle: its sampler outputs satisfiable circuits with probability at least $p(N)$ for all $N\ge N_0$. Its counter increases only at stages with a relevant arity below $N_0$, so finitely often. Hence the triple is considered and eligible at all large stages, and at every large stage that is not reserved its sampler meets the threshold at every relevant arity when the level is empty.

\emph{Allowed marks.} At a stage that is not reserved, consider a considered triple and a relevant arity $N$. Run the sampler with level $s$ empty and, if the sampled circuit $H$ has a least solution in that oracle, evaluate $H$ on it. For $z\in\bits^s$ let $D_N(z)$ be the probability, over the tape of the sampler, that $z$ is queried in these computations. Each computation makes at most $(N+2)^c$ queries, so $\E_zD_N(z)\le(N+2)^c2^{-s}$. Call $z$ \emph{allowed} if $D_N(z)\le(N+2)^{-d}$ for every considered triple and every relevant $N$. By Markov's inequality and~\eqref{eq:relevant}, the fraction of strings that are not allowed because of one triple is at most
\[
2^{-s}\sum_{N:\,(N+2)^B<2^s}(N+2)^{c+d}\le2^{-s+s(c+d+1)/B}=2^{-3s/4},
\]
and the $b_i$ triples together exclude a fraction $o(1)$. The construction inserts only allowed marks.

\emph{(ii) and (iii) Search.} Fix a triple whose premise holds, and a large arity $N$. If $N$ is relevant at no stage, or at a stage whose level is empty, the solver's oracle agrees with $O'$ within reach, and the solver succeeds whenever the sampled circuit is satisfiable, so with probability at least $p(N)$. Otherwise $N$ is relevant at a stage with an allowed mark $z$, and the stage is not reserved. With level $s$ empty, the sampled circuit has a least solution with probability at least $p(N)$. Except with probability $(N+2)^{-d}$ over the tape, the mark is queried neither by the sampler nor by the evaluation of the circuit on this least solution. Then the sampled circuit is the same under $O'$, the solver computes the same least solution, and it is a solution under $O'$. So the solver succeeds with probability at least $p(N)-(N+2)^{-d}$, which is (iii). Part~(ii) is the case $p=1$, with $d$ large. For $\mathrm{UniqueSearch}(1/(8N))$ take $p=1/(8N)$ and $d=3$, and for $\mathrm{UniqueSearch}(1/\log N)$ take the rational threshold $1/\lceil\log_2N\rceil$: in both cases the success is at least half of the probability that the sampled circuit has exactly one solution.

\emph{(iv) Decision.} At stage $i$ the scheduled machine is the one with index $1+\nu_2(i)$ in an enumeration of probabilistic machines, where $2^{\nu_2(i)}$ is the largest power of two that divides $i$. Each machine is scheduled at a set of stages of positive density, so at infinitely many stages that are not reserved. At such a stage, run the scheduled machine for $2^{\lfloor s/8\rfloor}$ steps on a uniform input of $s$ bits, with level $s$ empty. If it accepts with probability at least $1/2$, leave the level empty. Otherwise insert the first allowed mark that the simulated machine queries with probability at most $1/16$, and leave the level empty if there is none. A uniform string of $s$ bits is queried with probability at most $2^{\lfloor s/8\rfloor-s}$, so by Markov's inequality all but a fraction $16\cdot2^{-7s/8}+o(1)$ of the strings qualify, and a mark exists at all large stages. All choices are finite computations, so $O'$ is computable.

Let $\mathcal L$ be the set of strings $x$ such that $V'$ has a mark of length $|x|$. It is in $\mathsf{UP}^{O'}$, with the mark as the unique witness. A polynomial-time machine halts within $2^{\lfloor s/8\rfloor}$ steps at all large stages, and the next level is out of its reach. At a stage where it is scheduled and the level stays empty, it accepts a uniform input of length $s$ with probability at least $1/2$, although no string of this length is in $\mathcal L$. At a stage where a mark is inserted, every string of length $s$ is in $\mathcal L$, and the machine accepts with probability at most $1/2+1/16$, because its run differs from the simulation only if it queries the mark. So every probabilistic polynomial-time machine decides $\mathcal L$ on uniform inputs with probability at most $9/16$ at infinitely many lengths, and $\mathcal L$ with the uniform distribution is outside $\HeurBPP^{O'}$, as at the end of the proof of Theorem~\ref{thm:oracle}. Membership in $\mathcal L$ depends only on the length. So the tally language $\{1^n:V'\text{ has a mark of length }n\}$ is in $\mathsf{UP}^{O'}$, and a $\BPP^{O'}$ algorithm for it would decide $\mathcal L$ on every input.
\end{proof}
Relative to $O'$, isolation is perfect, every promise-true search problem is easy for uniform algorithms, there are no OWFs, unique search holds at every level, and still $(\NP,\PSamp)\not\subseteq\HeurBPP$. So the hard direction of Conjecture~B, with the conclusion $\HeurBPP$ at all large lengths, has no relativizing proof for a reason that is unrelated to isolation: condition~(ii) of Theorem~\ref{thm:sd} can fail. In Theorem~\ref{thm:oracle} it was search that failed. Here the missing density is a single bit per length, and the hard language is hard only on a sparse set of lengths, as Proposition~\ref{prop:Bstar}(1) requires. The proviso about almost-everywhere hardness in Theorem~\ref{thm:unique} can therefore not be removed by relativizing arguments. The robust form of the hard direction is the search statement $(\mathrm B^\ast_p)$, and decision follows from it exactly when the tally condition of Corollary~\ref{cor:tally} holds.

A tally hypothesis also turns search by circuits into uniform search.
\begin{proposition}[uniform search from a tally hypothesis]\label{prop:tallyunif}
Suppose every tally language in $\Delta_3^{\mathsf p}=\mathsf P^{\Sigma_2^{\mathsf p}}$ is in $\BPP$. If a samplable promise-true search problem has, for every polynomial $q$, polynomial-size circuits that find a witness with probability at least $1-1/q$ at all large lengths, then it has uniform probabilistic polynomial-time algorithms with the same guarantee. Consequently, if every samplable promise-true search problem has such circuits, then $(\NP,\PSamp)\subseteq\HeurBPP$.
\end{proposition}
\begin{proof}
We adapt the uniformization argument of Hirahara and Santhanam~\cite{HS22} to verified search. Fix the sampler and $q$, and a polynomial size bound at which circuits with error at most $1/(8q)$ exist at all large $n$. A randomized test of a candidate circuit draws $n^2q^2$ samples and accepts iff the circuit fails on at most a $1/(4q)$ fraction of them; a failure is detected by verification. Let the test use $R\ge n$ coins. By Hoeffding's inequality it accepts with probability above $1-1/(2R)$ if the circuit has error at most $1/(8q)$, and below $1/(2R)$ if it has error at least $1/(2q)$. Call a circuit \emph{admissible} if some $R+1$ translates of its set of accepting tapes cover $\bits^R$. Circuits of the first kind are admissible, by a union bound over the $2^R$ points for random translates, and circuits of the second kind are not, by counting~\cite{Lautemann83}. Whether a given prefix extends to the description of an admissible circuit is a $\Sigma_2^{\mathsf p}$ question. So the bits of the lexicographically first admissible circuit at length $n$, indexed in unary, form a tally language in $\Delta_3^{\mathsf p}$. If this language is in $\BPP$, all the bits can be computed with total error $1/(2q)$, and the circuit obtained has error below $1/(2q)$.

For the last statement, the first part gives condition~(i) of Theorem~\ref{thm:sd}, and the hypothesis gives condition~(ii) by Corollary~\ref{cor:tally}.
\end{proof}

\section{General pruners with restricted failures}\label{sec:partial}
Theorems~\ref{thm:tfup} and~\ref{thm:nonempty} prove the nonuniform search conclusion of (B2) under a restriction on the source or on the pruner. This section adds results of the same kind. In each of them the pruner may read the whole circuit and may output any circuit that obeys solution-set inclusion, and no assumption on OWFs is made. The restriction is on how the pruner is allowed to \emph{fail}. We use two common tools.

\paragraph{Hard products.} Say that a samplable promise-true ensemble $D$ is \emph{easy for circuits} if for every polynomial $q$ there are polynomial-size circuits that find a witness with probability at least $1-1/q$ at all large lengths. If $D$ is not easy for circuits, fix a polynomial $q$ that witnesses this, and choose lengths $n_1<n_2<\cdots$ such that at $n_j$ every circuit of size $n_j^{\,j}$ fails with probability more than $1/q$. Let $G$ be the product of $\lceil nq(n)\rceil$ independent draws from $D_n$. The direct-product argument in the proof of Theorem~\ref{thm:unique} works verbatim for circuits, so every polynomial-size circuit family solves $G$ with negligible probability along $\Lambda=\{n_j\}$. We call $G$ a \emph{hard product} and $\Lambda$ its hard sequence. More generally, a random circuit $Y$ is \emph{hard along $\Lambda$} if every polynomial-size circuit family, given $Y$, outputs a solution of $Y$ with negligible probability along $\Lambda$. All parents below are padded to arity $n^C$ for a fixed $C$, and are replaced by trivial satisfiable circuits at the other arities and at finitely many small lengths.

\begin{lemma}[hidden masks]\label{lem:masks}
Let $Y$ be hard along $\Lambda$, let $E$ be an event of probability at least $1/\poly(n)$, and let $w$ be a random variable that is a solution of $Y$ on $E$. Let $d=O(\log n)$ and let $Z$ be a uniform $d\times\ell$ binary matrix, independent of $(Y,w,E)$. Then, conditioned on $E$, the distributions of $(Y,Z,Zw)$ and $(Y,Z,U_d)$ are indistinguishable by polynomial-size circuits along $\Lambda$.
\end{lemma}
\begin{proof}
Expand a distinguisher $T$ with advantage $\epsilon$ in the Fourier basis of its last argument. For some nonzero $a\in\F_2^d$, the coefficient $\hat T_a(Y,Z)$ has correlation at least $\epsilon2^{-d}$ with $(-1)^{\langle a^{\mathsf T}Z,w\rangle}$, conditioned on $E$. Given a uniform mask $z$, sample $Z$ uniformly subject to $a^{\mathsf T}Z=z$ by filling one row last, compute $\hat T_a(Y,Z)$ by enumerating the $2^d$ values of the last argument, and output a random sign with this mean. This predicts $\langle z,w\rangle$ with advantage $\epsilon2^{-d}$ on $E$. Goldreich--Levin list decoding~\cite{GL89} then lists $w$ for a noticeable fraction of the pairs $(Y,w)$ on $E$, and the candidates are verified with $Y$. This contradicts the hardness of $Y$.
\end{proof}
The lemma is applied to the unique solution of $Y$, and in Theorem~\ref{thm:survivors} to a uniformly random solution. It also holds, with the same proof, when the circuits receive side information from which $Y$ can be computed, such as the coins that produced it, provided a solution of $Y$ is hard to find given that information.

\paragraph{Constant success.} The second statement of Theorem~\ref{thm:nonempty} compares two copies. Three copies give a better constant, and a public-coin proof of emptiness removes the condition that the first pruner never empties its input.

\begin{lemma}[three copies]\label{lem:three}
Let $Y$ be a samplable ensemble of circuits that are always satisfiable, hard along $\Lambda$, and uniquely satisfiable with probability at least $p_1-o(1)$ for a constant $p_1>0$. If every samplable promise-true ensemble has a polynomial-time pruner with success at least $p_2$ at all large arities, then
\[
p_2+\tfrac38p_1^3\le1 .
\]
The pruner may delete all solutions.
\end{lemma}
\begin{proof}
Take three independent copies $Y_1,Y_2,Y_3$, each with a uniform mask $z_i$ and a fair bit $c_i$, and call a solution $v$ of $Y_i$ \emph{active} if $\langle z_i,v\rangle\oplus c_i=1$. The parent accepts, for $i=1,2,3$, an active solution of $Y_i$ with the other fields zero (branch $i$), and as a fallback an inactive solution of every copy. It is always satisfiable, so the hypothesis applies to it. Condition on all three copies being uniquely satisfiable, which has probability $\beta^3$ with $\beta\ge p_1-o(1)$. The set $S\subseteq\{1,2,3\}$ of active copies is then uniform, and for $S\ne\emptyset$ the solutions of the parent are exactly the branch-$i$ assignments with $i\in S$.

Let $R$ be the random set of branches whose assignments are retained when all three copies are active. For every nonempty $S$, the set of retained branches, given that the active set is $S$, is distributed as $R\cap S$ up to a negligible error. To see this, activate the copies outside $S$ one at a time. Whether the retained subset of $S$ has a given value is tested by running the pruner and evaluating its output on at most three assignments. Their witnesses belong to copies other than the one being changed and are fixed as advice, so by Lemma~\ref{lem:masks} with $d=1$ each change has a negligible effect.

For a fixed set $R$ of size $r\ge1$ and a uniform $S$ we have $\Pr[|R\cap S|=1]=r2^{-r}\le1/2$, and for $r=0$ this probability is zero. Counting every run with $S=\emptyset$ as a success adds at most $1/8$. So the conditional success probability is at most $5/8+\negl(n)$, and the success probability is at most $1-\frac38\beta^3+\negl(n)$.
\end{proof}

\begin{corollary}[constant success with a public-coin proof of emptiness]\label{cor:am}
Let $p$ be a constant with $p+\frac38p^3>1$; the threshold is about $0.8046$. If $\mathsf{coNP}\subseteq\mathsf{AM}$ and $\AvgIso(p)$ holds with uniform pruners, then every samplable promise-true ensemble is easy for circuits, and $(\NP,\PSamp)\subseteq\HeurPpoly$. No pruner is required to preserve nonemptiness.
\end{corollary}
\begin{proof}
Suppose some ensemble is not easy for circuits, and let $G$ be a hard product. Let $Y_0$ be the output of the pruner on $G$. It is uniquely satisfiable with probability at least $p$, but it may be empty. Unsatisfiability of a circuit is in $\mathsf{coNP}\subseteq\mathsf{AM}$. Amplify the protocol so that the fraction of Arthur's challenges $r\in\bits^\ell$ that admit an accepted response is at least $1-\epsilon$ if $Y_0$ is empty and at most $\epsilon$ otherwise, with $\epsilon=2^{-n}$. Draw $M=2(\ell+n)$ uniform challenges $r_1,\dots,r_M$, and let $Y$ accept either a solution of $Y_0$, or a solution of $G$ together with a shift $z\in\bits^\ell$ and accepted responses for all the challenges $r_j\oplus z$. If $Y_0$ is empty, then for every list a random shift fails with probability at most $M\epsilon<1$, so the second branch is nonempty. If $Y_0$ is nonempty, some shift works with probability at most $2^\ell\epsilon^M$ over the list. So $Y$ is always satisfiable at large lengths and uniquely satisfiable with probability at least $p-\negl(n)$. Each of its solutions contains a solution of $G$, so it is hard along $\Lambda$. This contradicts Lemma~\ref{lem:three} with $p_1=p_2=p$.

For decision, let $L\in\NP$ and let $D$ be samplable. Consider the promise-true ensemble that draws $x\sim D_n$ and a list of challenges, and accepts either a witness for $x\in L$, or a shift with accepted responses for the statement that $x$ has no witness. On yes instances the second branch exists with negligible probability, and on no instances only the second branch exists. Reading the branch of a valid answer, and fixing the challenges by averaging, decides $L$ with small average error.
\end{proof}
For the search conclusion alone it suffices that the protocol is complete on empty pruned products and sound on uniquely satisfiable ones. The comparison also needs no protocol when the first pruner never empties its input: with success bounds $p_1,p_2$, the condition $p_2+\frac38p_1^3>1$ suffices, which improves on the condition of Theorem~\ref{thm:nonempty} when $p_1>2/3$.

\begin{corollary}\label{cor:amequiv}
Assume $\mathsf{coNP}\subseteq\mathsf{AM}$ and $\AvgIso(p)$ with uniform pruners, for a constant $p$ with $p+\frac38p^3>1$. Then the following are equivalent.
\begin{enumerate}
\item[(i)] Every $\TFNP$ problem on uniform inputs has, for every polynomial $q$, a uniform search algorithm with error at most $1/q$ at all large lengths.
\item[(ii)] $(\NP,\PSamp)\subseteq\HeurBPP$.
\item[(iii)] Every tally language in $\mathsf{AM}$ is in $\BPP$.
\end{enumerate}
\end{corollary}
\begin{proof}
(ii)$\Rightarrow$(i) is Theorem~\ref{thm:sd}. For (i)$\Rightarrow$(iii), fix a tally language in $\mathsf{AM}$. Given $1^n$ and a uniform challenge $r$ of Arthur, the predicate ``some response to $r$ is accepted'' is in $\NP$. As in the proof of Corollary~\ref{cor:am}, it defines a total problem whose instance is $r$ together with a uniform challenge list for the negation of the predicate, and whose solutions report the predicate correctly except with negligible probability. By (i) the predicate is computed correctly on a uniform $r$ with error below $1/24$, which separates acceptance probability $2/3$ from $1/3$. For (iii)$\Rightarrow$(ii), $\mathsf{coNP}\subseteq\mathsf{AM}$ gives $\mathsf{PH}=\mathsf{AM}$~\cite{BHZ87}, so every tally language in $\Delta_3^{\mathsf p}$ is in $\BPP$. Corollary~\ref{cor:am} gives search by circuits for every promise-true ensemble, and Proposition~\ref{prop:tallyunif} gives (ii).
\end{proof}
Relative to the oracle $O$ of Theorem~\ref{thm:oracle}, both hypotheses of this corollary hold, since isolation is perfect and $\NP^O=\mathsf{coNP}^O$. So the failure of uniform search there cannot be repaired by a public-coin proof of emptiness alone.

\paragraph{Recognizing success.} A flag that certifies success can be tested without any witness, which changes the comparison between hidden labels.

\begin{theorem}[a sound success flag]\label{thm:flag}
Suppose every samplable promise-true ensemble has a uniform polynomial-time pruner that also outputs a flag, such that the flag is raised with probability at least $1/\poly(N)$ at all large arities, and whenever it is raised the output has exactly one solution. Then every samplable promise-true ensemble is easy for circuits. No assumption on OWFs is needed, and unflagged outputs are unrestricted beyond solution-set inclusion.
\end{theorem}
\begin{proof}
Suppose not, and let $G$ be a hard product. Prune independent fresh copies of $G$ until the flag is raised, at most $T=\poly(n)$ times, with $T$ so large that all runs are unflagged with probability at most $e^{-n}$. Let $Y$ be the first flagged output, or a fresh unpruned copy of $G$ if there is none. Then $Y$ is always satisfiable, and it is uniquely satisfiable except with probability $e^{-n}$. It is hard along $\Lambda$: embed a given instance of $G$ at a uniform position among the $T+1$ copies. The position is independent of the list, so a solver for $Y$ solves the embedded instance with at least a $1/(T+1)$ fraction of its success probability.

Form the two-copy parent of Theorem~\ref{thm:nonempty} with $d=1$ from independent copies $Y_1,Y_2$, and apply the hypothesis to it, treating an unflagged output as the empty circuit. Condition on both copies being uniquely satisfiable, and let $p_{ab}$ be the probability of a flag given the activity bits $(a,b)$. The flag is computed by the pruner itself, so by Lemma~\ref{lem:masks}, with the other copy fixed as advice, the four numbers $p_{ab}$ agree up to negligible terms. When only copy~1 is active the parent has a single solution, so the branch-1 assignment is retained exactly when the flag is raised, that is, with probability $p_{10}$. Testing this assignment needs only the witness of copy~1. So when both copies are active it is retained with probability $p_{10}+\negl(n)$, and likewise the branch-2 assignment is retained with probability $p_{01}+\negl(n)$. But a flagged run with both copies active retains exactly one of the two assignments. Hence
\[
p_{11}=p_{10}+p_{01}+\negl(n)=2p_{11}+\negl(n),
\]
so all flag probabilities are negligible along $\Lambda$, a contradiction.
\end{proof}
So if search is hard for circuits on some promise-true ensemble, then under $\AvgIso(p)$ at any level there is an ensemble on which no efficient procedure can soundly certify even an inverse-polynomial fraction of its own successes. The flag is not supplied by solution-set inclusion.

\begin{theorem}[at most one survivor]\label{thm:onesurvivor}
Assume $\mathsf{coNP}\subseteq\mathsf{AM}$. Suppose every samplable promise-true ensemble has a uniform polynomial-time pruner whose output never has more than one solution, on any input and tape, and which succeeds with probability at least $(\log N)^{-a}$ at all large arities, for a fixed $a>0$. Then every samplable promise-true ensemble is easy for circuits.
\end{theorem}
\begin{proof}
Suppose not, let $G$ be a hard product, and let $Y$ be its pruned circuit. $Y$ is empty or uniquely satisfiable, the latter with probability $\beta\ge(\log N)^{-a}$, and conditioned on nonemptiness it is hard along $\Lambda$. Take $m=n^2$ independent copies $Y_i$, each with a uniform $d\times\ell$ mask $Z_i$ and a uniform offset $c_i\in\bits^d$, where $d=\lceil\log_2n\rceil$. Call a solution $w$ of $Y_i$ \emph{active} if $Z_iw=c_i$; a nonempty copy is active with probability $\alpha=2^{-d}$. The parent accepts an index $i$ together with an active solution of $Y_i$. As a fallback it accepts a certificate that no such pair exists, given by the challenge list and the shift of Corollary~\ref{cor:am}. It is always satisfiable, and the fallback is nonempty with probability at most $(1-\beta\alpha)^m+\negl(n)=\negl(n)$. Apply the hypothesis to the parent.

Condition on the set $S$ of nonempty copies. In a reference experiment, make every copy in $S$ active by setting $c_i=Z_iw_i$, where $w_i$ is the solution of $Y_i$, and let $r_i$ be the probability that the assignment $(i,w_i)$ is retained. However unlikely, these parents lie in the support of the sampler, so the one-survivor guarantee applies to them and $\sum_{i\in S}r_i\le1$. In the real experiment, conditioned on $S$ and on copy $i$ being active, the assignment $(i,w_i)$ is retained with probability $r_i+\negl(n)$. To see this, change the other copies in $S$ to their reference laws one at a time. Retention of $(i,w_i)$ is tested with $w_i$ and all the unchanged copies as advice, and Lemma~\ref{lem:masks} applies with $d=\lceil\log_2n\rceil$, uniformly in $S$ and $i$. Hence some main assignment survives with probability at most $\alpha\sum_{i\in S}r_i+\negl(n)\le1/n+\negl(n)$, which is below $(\log N)^{-a}$.
\end{proof}
The argument works for success $N^{-o(1)}$. It uses the one-survivor bound on exceptional tapes too: an ordinary pruner could leave every branch intact in the reference experiment.

\paragraph{Bounded ambiguity.} Theorem~\ref{thm:tfup} needs exactly one witness per instance. For a bounded number of witnesses a weaker conclusion holds, and the sampler need not reveal which instances have how many.

\begin{theorem}[bounded ambiguity]\label{thm:ambig}
Fix $b\ge1$ and suppose $\AvgIso(p)$ holds with $p(N)\ge c_0/\sqrt{\log N}$ for a constant $c_0>0$. Then for every samplable distribution on instances that have between one and $b$ witnesses for a fixed polynomial-time verifier, some polynomial-size circuit family finds a witness with probability at least $1/\poly(n)$ at all large lengths.
\end{theorem}
\begin{proof}
Suppose not. Then along a sequence $\Lambda$ of lengths every polynomial-size circuit finds a witness with negligible probability, and the same holds conditioned on the number of witnesses being $a$, for each $a\le b$ that has probability at least $n^{-3}$. No product is taken.

\emph{A code for small sets.} For a witness $w$ let $C(w)$ list, for every partial bit pattern on at most $b$ positions, whether $w$ matches it. Given $v=\bigoplus_{w\in U}C(w)$ for a nonempty set $U$ of at most $b$ witnesses, a member of $U$ can be found in polynomial time. Indeed, some pattern $P$ on at most $b-1$ positions is matched by exactly one $w\in U$, and then the entries of $v$ at the patterns $P\wedge[x_k=1]$ are the bits of $w$; try all patterns and verify. In particular $v\ne0$. So the vectors $C(w_1),\dots,C(w_a)$ of the witnesses of an instance $X$ are linearly independent, and for a uniform mask $z$ the bits $\langle z,C(w_j)\rangle$ are independent and uniform. Moreover, the views $(X,z)$ conditioned on any two values of these $a$ bits are indistinguishable by polynomial-size circuits along $\Lambda$. A distinguisher has a noticeable Fourier coefficient at some nonempty $J\subseteq[a]$, which predicts $\langle z,\bigoplus_{j\in J}C(w_j)\rangle$, and Goldreich--Levin decoding followed by the procedure above finds a witness.

\emph{The parent.} Use the parent of Theorem~\ref{thm:tfup} with a single group. It has $m=2K\lceil\log_2n\rceil$ independent instances $X_i$ with masks $z_i$, and a uniform $r\times m$ matrix $A$ with $r=m/2-1$. Its solutions consist of a colour $e$, a nonzero tag $u$ with $Au=0$, and for each $i$ with $u_i=1$ a witness $v_i$ of $X_i$ of colour $\langle z_i,C(v_i)\rangle=e$. Choosing one witness per position, some colour occupies more than $r$ positions, so the parent is always satisfiable. Condition on the vector of witness counts, and discard the vectors that contain a count of probability below $n^{-3}$.

Fix $e$. Let $T_i$ indicate that position $i$ has a witness of colour $e$. These indicators are independent, with $\Pr[T_i=1]=\pi_i=1-2^{-a_i}$, where $a_i$ is the number of witnesses at position $i$. Let $Q$ indicate that some assignment of colour $e$ survives, and let $A_i$ be the event that exactly one survives and it has $u_i=1$. Whether an assignment of colour $e$ with $u_i=0$ survives can be tested with the witness lists of the other positions as advice, since there are at most $2^m(b+1)^m=\poly(n)$ such assignments. Given $T_i=0$, every surviving assignment of colour $e$ has $u_i=0$. So the indistinguishability above gives
\[
\E[Q\mid T_i=0]\le\E[Q\mid T_i=1]-\Pr[A_i\mid T_i=1]+\negl(n).
\]
Multiply by $\pi_i(1-\pi_i)$, use $1-\pi_i\ge2^{-b}$, and sum over $i$:
\[
2^{-b}\sum_i\Pr[A_i]-\negl(n)\le\mathrm{Cov}\Bigl(Q,\sum_iT_i\Bigr)\le\sqrt{\mathrm{Var}(Q)\sum_i\mathrm{Var}(T_i)}\le\frac{\sqrt m}4 .
\]
Except with probability $2^{-\Omega(m)}$, every nonzero vector in the kernel of $A$ has weight at least $m/16$. A unique survivor of colour $e$ then lies in at least $m/16$ of the events $A_i$, so its probability is at most $4\cdot2^b/\sqrt m+2^{-\Omega(m)}+\negl(n)$. Summing over the two colours and choosing $K$ large contradicts $p(N)\ge c_0/\sqrt{\log N}$.
\end{proof}
The conclusion is weak search only. A product of many instances destroys bounded ambiguity, so the amplification used for Theorem~\ref{thm:tfup} is not available. If the number of witnesses is polynomially bounded and the sorted list of all witnesses is efficiently verifiable, that list is a unique witness and Theorem~\ref{thm:tfup} applies directly.

\section{High success and bounded survivors}\label{sec:high}
A single run of a high-success pruner need not preserve satisfiability on every tape, and replacing it by independent repetitions leaves the same difficulty on the event that all of them fail. This section handles empty outputs without a proof of emptiness. Many pruned circuits are made satisfiable on \emph{every} tape by a short list of dependent inputs, and the list is fixed as advice or constructed pseudodeterministically.

\begin{theorem}[success $1-N^{-\alpha}$]\label{thm:highsucc}
Suppose $\AvgIso(1-N^{-\alpha})$ holds for a constant $\alpha>0$, with uniform samplers and uniform pruners. Then at least one of the following holds.
\begin{enumerate}
\item[(i)] Every samplable promise-true ensemble is easy for circuits.
\item[(ii)] There are a polynomial-time predicate $R$ and a polynomial $\ell$ such that, at all large $n$, a $1-o(1)$ fraction of the strings $a\in\bits^{\ell(n)}$ satisfy
\begin{equation}\label{eq:pi2}
\forall z\ \exists v\quad R(1^n,a,z,v)=1 ,
\end{equation}
and yet no probabilistic polynomial-time algorithm outputs on $1^n$, at every large $n$, one fixed string $a_n$ satisfying~\eqref{eq:pi2} with probability at least $2/3$.
\end{enumerate}
In particular, if every tally language in $\Delta_4^{\mathsf p}=\mathsf P^{\Sigma_3^{\mathsf p}}$ is in $\BPP$, then $\AvgIso(1-N^{-\alpha})$ implies $(\NP,\PSamp)\subseteq\HeurBPP$. No assumption on OWFs is needed.
\end{theorem}
\begin{proof}
\emph{A list of pruned copies.} Suppose some $\TFNP$ problem on uniform inputs is not easy for circuits. Let $G_X$ be its hard product on a uniform input $X\in\bits^L$, with $L\ge n$, and let $Y(X;r)$ be the output of the pruner on $G_X$ with tape $r$, at an arity $N_1=n^{C_1}$ with $N_1^{-\alpha}\le L^{-24}$. Then
\[
\Pr_{X,r}\bigl[\,|\Sol(Y(X;r))|\ne1\,\bigr]\le L^{-24}.
\]
Let $t=2^{2\lceil\log_2L\rceil}$ and $d=\log_2t$, and fix distinct names $e_1,\dots,e_t\in\bits^d$. A \emph{list} is a sequence $(b_i,r_i)_{i\le t}$ of strings $b_i\in\bits^L$ and pruner tapes $r_i$. For a seed $(A,b)$, uniform in $\F_2^{L\times d}\times\F_2^L$, put
\[
X_i=Ae_i+b+b_i,\qquad Y_i=Y(X_i;r_i).
\]
For every list the $X_i$ are uniform and pairwise independent, because the vectors $(e_i,1)$ and $(e_j,1)$ are linearly independent for $i\ne j$. Call a list \emph{good} if
\begin{enumerate}
\item[(a)] for \emph{every} seed, at least $3t/4$ of the circuits $Y_i$ are nonempty, and
\item[(b)] for each $i$, over a uniform $X$, the circuit $Y(X;r_i)$ is empty with probability at most $a_0=L^{-10}$ and has two or more solutions with probability at most $a_0$.
\end{enumerate}
A uniform list is good with probability $1-o(1)$. For a fixed seed the inputs $X_i$ are independent over the choice of the list, so by a union bound over the seeds and over the sets of $t/4$ indices, (a) fails with probability at most $2^{L(d+1)}2^t(L^{-24})^{t/4}=o(1)$. By Markov's inequality, with probability $1-o(1)$ every tape $r_i$ has total error at most $a_0/4$ over $X$.

\emph{A dense $\Pi_2$ description.} Property (a) has the form $\forall\exists$: for every seed there are $3t/4$ indices with solutions. For (b), fix $i$ and consider tables of $m=L^{25}$ strings $X$, of total length $h=mL$. Let $P_i$ accept a table if at least a $1-a_0/2$ fraction of the circuits $Y(X;r_i)$ on it are nonempty, and let $Q_i$ accept if at least an $a_0/2$ fraction have two distinct solutions. Both tests have existential certificates. Let $\epsilon=\exp(-ma_0^2/8)$. If the tape has total error at most $a_0/4$, then $P_i$ accepts all but an $\epsilon$ fraction of the tables and $Q_i$ accepts at most an $\epsilon$ fraction. If the empty fraction exceeds $a_0$, then $P_i$ accepts at most an $\epsilon$ fraction. If the multiple-solution fraction exceeds $a_0$, then $Q_i$ accepts all but an $\epsilon$ fraction. Now add to the description, for each $i$, a list of $k=2h$ shifts in $\bits^h$, and require for every table $z$ that some translate of $z$ by a listed shift passes $P_i$, and that not all the translates pass $Q_i$. The first requirement is of the form $\forall\exists$. The second is universal, although $Q_i$ is an existential test: it says that for every table some translate has no certificate, and since there are only $k$ translates this is the same as saying that for every table and every choice of $k$ candidate certificates, one for each translate, some candidate is not a valid certificate for its translate. If the tape violates (b), no choice of shifts meets both requirements, because $k$ translates of a set of density $\epsilon$ do not cover, and $k$ translates of a set of density $1-\epsilon$ have a common point. If the tape has total error at most $a_0/4$, uniform shifts fail with probability at most $2^{h+1}\epsilon^k$. So there is a polynomial-time predicate $R$ such that~\eqref{eq:pi2} holds for a $1-o(1)$ fraction of the descriptions $a$, at all large $n$, and every $a$ satisfying it contains a good list.

\emph{The parent.} Suppose (ii) fails for this $R$. After amplification, a polynomial-time procedure $F$ outputs one fixed valid description $a_n$ except with probability $2^{-n}$. The sampler computes $a=F(1^n;\rho)$, takes the list in $a$, and draws a seed and, for each $i$, a uniform mask $z_i$ and a fair bit $c_i$. A solution $v$ of $Y_i$ is \emph{active} if $\langle z_i,v\rangle\oplus c_i=1$. The parent accepts
\begin{itemize}
\item an index $i$ together with an active solution of $Y_i$;
\item as a fallback, inactive solutions at $3t/4$ distinct positions;
\item a shift $z$ with $F(1^n;\rho_j\oplus z)\ne a$ for all $j$, where $\rho_1,\dots,\rho_{k'}$ are $k'=2(h'+n)$ fresh tapes of $F$, of length $h'$, which are listed in the parent.
\end{itemize}
If $a=a_n$, property (a) makes one of the first two branches nonempty for every seed. If $a\ne a_n$, then for every list of tapes a random shift fails the third branch with probability at most $k'2^{-n}<1$. So the parent is always satisfiable, and when $a=a_n$ the third branch is nonempty with probability at most $2^{h'-nk'}$. Apply the pruner to the parent, at an arity $N_2=n^{C_2}$ with $N_2^{-\alpha}\le L^{-12}$.

\emph{Pairwise independence against the pruner.} Condition on $a=a_n$; the seed and the masks remain uniform. Let $U_i$ be the event that $Y_i$ has exactly one solution. By (b), all $U_i$ hold except with probability $2ta_0$, and then the activity bits are independent and fair, so the fallback is nonempty with probability at most $e^{-t/8}$. Let $D_i$ indicate that $U_i$ holds and the solution of $Y_i$ is active and retained, and let $D=\sum_iD_i\in[0,t]$. Then $D=1$ except with probability
\begin{equation}\label{eq:xi}
\xi\le2ta_0+e^{-t/8}+2L^{-12}+\negl(n)=O(L^{-8}).
\end{equation}
Fix $i$, and let $B_i$ be the activity bit of $Y_i$ on $U_i$. For every $j\ne i$, along $\Lambda$,
\begin{equation}\label{eq:pair}
\E[D_j\mid U_i,B_i=0]=\E[D_j\mid U_i,B_i=1]+\negl(n).
\end{equation}
Indeed, on $U_i$ the solution of $Y(X_i;r_i)$ is hard to find given $X_i$, because it solves $G_{X_i}$ and $\Pr[U_i]\ge1-2a_0$; the tape $r_i$ is fixed. So by Lemma~\ref{lem:masks}, with $X_i$ as side information, the two laws of $(X_i,z_i,c_i)$ are indistinguishable. To test $D_j$, fix $X_j$ and the solution of $Y_j$ as advice. This is legitimate because $X_j$ is independent of $X_i$. Given the challenge at position $i$, sample the seed conditioned on $X_i$ and $X_j$ by linear algebra, build the whole parent from the fixed list and fresh tapes $\rho_j$, run the pruner, and evaluate its output on the one assignment at $j$. No witness at the other $t-2$ positions is needed.

Each event $\{U_i,B_i=e\}$ has probability at least $1/3$, so $|\E[D\mid U_i,B_i=e]-1|\le3t\xi$ by~\eqref{eq:xi}. Subtract the two cases, apply~\eqref{eq:pair} to every $j\ne i$, and use that $D_i=0$ when $B_i=0$. This gives $\E D_i\le6t\xi+\negl(n)$, and therefore
\[
1-\xi\le\E D\le6t^2\xi+\negl(n)=o(1),
\]
a contradiction. So if (ii) fails, every $\TFNP$ problem on uniform inputs is easy for circuits. Two-wise independence suffices, although the pruner sees the entire parent, because the proof only compares expectations of individual retention indicators.

\emph{Samplable instances.} Let $D$ be a samplable promise-true ensemble whose sampler uses $m$ coins. Finding a witness of $D_n(u)$ from the coins $u$ is a total problem on uniform inputs; let circuits $C$ solve it with error $1/(16q)$. For $j\le m+2$, the circuits $[D_n(v)=D_n(u)]\wedge[h(v)=h(u)]$, with $h$ a random affine map to $j$ bits, form a solved ensemble, and by Corollary~\Iref{cor:highA} a uniform algorithm $S$ solves them with total error $1/(16q)$ over all $j$. For $x=D_n(u)$ with $M$ preimages take $j=\lceil\log_2M\rceil+1$, so that $\lambda=M2^{-j}\in[1/4,1/2]$. Except on a set of $x$ of mass $1/(2q)$, with probability at least $1/4$ over a uniform preimage $u$ and $h$, the bucket of $u$ is a singleton, $S$ finds $u$, and $C(u)$ is a witness. Replacing $h(u)$ by a uniform bucket multiplies the probability of this event by exactly $\lambda$, since for a fixed $h$ every singleton bucket has the same weight. So given $x$ alone, one round that tries every $j$ with a fresh hash and a uniform bucket, runs $S$ and then $C$, and verifies, succeeds with probability at least $1/16$. Repetition gives (i). The advice of $C$ never has to be produced by a uniform sampler.

\emph{The tally hypothesis.} The lexicographically first string satisfying~\eqref{eq:pi2} can be found bit by bit with a $\Sigma_3^{\mathsf p}$ oracle, so its bits form a tally language in $\Delta_4^{\mathsf p}$. If this language is in $\BPP$, then (ii) fails, so (i) holds, and Proposition~\ref{prop:tallyunif} gives $(\NP,\PSamp)\subseteq\HeurBPP$.
\end{proof}
The uniform construction needs a \emph{pseudodeterministic} procedure, one that usually returns the same good list. A procedure that returns a fresh random good list with high probability would not justify the third branch. Whether the absence of one-way functions gives such a procedure is open.

When advice is allowed on both sides, the list is advice and the theorem becomes an equivalence.
\begin{theorem}[advice on both sides]\label{thm:adviceequiv}
Let samplers, pruners and solvers be polynomial-size circuit families. The following are equivalent.
\begin{enumerate}
\item[(i)] For some constant $\alpha>0$, every promise-true ensemble has a pruner with success at least $1-N^{-\alpha}$ at all large $N$.
\item[(ii)] Every promise-true ensemble is easy for circuits.
\item[(iii)] For every $\NP$ language, every ensemble samplable by circuits and every polynomial $q$, polynomial-size circuits decide the language with error at most $1/q$ at all large lengths.
\end{enumerate}
\end{theorem}
\begin{proof}
(i)$\Rightarrow$(ii). Run the proof of Theorem~\ref{thm:highsucc} with a good list hardwired at each length; the third branch is not needed. This gives search for total relations on uniform inputs, verified by circuit families. Theorem~\Iref{thm:high} and Corollary~\Iref{cor:highA} hold with circuits throughout: if a solved sampler were hard, the circuit that maps its tape to the instance would be hard to invert along a sequence of lengths, and its product strongly so. The hash experiment hardwires this map and the pruner, the estimate $k$ is made deterministic as before, and the collision bound, the second-moment estimate and the comparison of masked bits in Proposition~\Iref{prop:regular} hold for circuit families. The final solved sampler hardwires all of these. So solved ensembles are easy for circuits, and the last step of the proof of Theorem~\ref{thm:highsucc} removes the sampler's coins.

(ii)$\Rightarrow$(iii). Follow the proof of Theorem~\ref{thm:sd}, giving $\mu_n$ to accuracy $\varepsilon$ as advice. The shifted-table relation and the two solved preimage problems are promise-true ensembles samplable by circuits. Fix the coins of the final algorithm by averaging.

(iii)$\Rightarrow$(ii) is the reduction of Proposition~\Iref{prop:B-easy}; its queries form one $\NP$ language once the circuit is part of the query. (ii)$\Rightarrow$(i) keeps the verified witness.
\end{proof}
Theorem~\ref{thm:adviceequiv} requires isolation of ensembles that are sampled with advice. The oracle of Theorem~\ref{thm:advice} gives nonuniform pruners with success $1-\negl$ only for uniform samplers, so there is no conflict. Both theorems of this section need success far above the inverse-polylogarithmic level of Conjecture~B.

\paragraph{A polynomial bound on survivors.} Empty outputs can also be handled when the success probability is only inverse polynomial, if the number of survivors is bounded on every tape.

\begin{theorem}[polynomially many survivors]\label{thm:survivors}
Fix integers $a\ge1$ and $b\ge0$. Suppose every samplable promise-true ensemble has, at all large $N$, a polynomial-time pruner $I$ with
\[
\Pr\bigl[\Sol(I(H))\ne\emptyset\bigr]\ge N^{-a}\qquad\text{and}\qquad|\Sol(I(H))|\le N^b\ \text{ on every input and tape.}
\]
\begin{enumerate}
\item[(i)] If samplers and pruners are polynomial-size circuit families, then every $\TFNP$ problem on uniform inputs, with a verifier that may itself be a circuit family, is easy for circuits.
\item[(ii)] If samplers and pruners are uniform and every tally language in $\Delta_4^{\mathsf p}$ is in $\BPP$, then every $\TFNP$ problem on uniform inputs has, for every polynomial $q$, a uniform search algorithm with error at most $1/q$ at all large lengths. If moreover no infinitely-often OWF exists, then $(\NP,\PSamp)\subseteq\HeurBPP$.
\end{enumerate}
\end{theorem}
The case $b=0$ allows zero or one survivor, and the hypothesis asks only for a nonempty output with probability $N^{-a}$, which is weaker than success $N^{-a}$.
\begin{proof}
Suppose a total problem on uniform inputs is not easy for circuits, and let $G_X$ be its hard product. Apply the pruner to $G_X$ at arity $N_1=n^{C_1}$, and join $X$ and the pruner's tape into one uniform string $U\in\bits^L$, with $L\ge n$. Write $Y(U)$ for the output, $B=N_1^b$, $V=\{U:\Sol(Y(U))\ne\emptyset\}$ and $\beta=\Pr[U\in V]\ge N_1^{-a}$. Every $Y(U)$ has at most $B$ solutions. Conditioned on $U\in V$, a solution of $Y(U)$ is hard to find along $\Lambda$ even given $U$: otherwise appending independent pruner coins to $X$ would solve the product with noticeable probability.

\emph{A list hitting every row.} Let $t=2(L+n)N_1^a$. There is a list $(a_1,\dots,a_t)$ of offsets in $\bits^L$ such that
\begin{equation}\label{eq:hit}
\forall u\in\bits^L\ \ \exists j,w:\quad Y(u\oplus a_j)(w)=1 ,
\end{equation}
since a uniform list fails with probability at most $2^L(1-\beta)^t=o(1)$. In (i) hardwire such a list. In (ii), condition~\eqref{eq:hit} is $\Pi_2^{\mathsf p}$, so the bits of the first valid list form a tally language in $\Delta_4^{\mathsf p}$, and the hypothesis gives a procedure $F$ that outputs one fixed valid list $A_n$ except with probability $2^{-n}$. As in the proof of Theorem~\ref{thm:highsucc}, the parent in (ii) lists $2(h+n)$ fresh tapes $\rho_j$ of $F$ and has an extra branch that accepts a shift $z$ with $F(\rho_j\oplus z)\ne A$ for all $j$, where $A$ is the sampled list. This branch is nonempty whenever $A\ne A_n$, and nonempty with negligible probability when $A=A_n$.

\emph{A guaranteed pair.} Let $K=2^d$ with $d=\lceil D\log_2n\rceil$, for a constant $D$ to be chosen, and take $m=Kt+1$ independent uniform row seeds $u_i\in\bits^L$. Cell $(i,j)$ holds $U_{ij}=u_i\oplus a_j$ and $Y_{ij}=Y(U_{ij})$, with an independent uniform $d\times N_1$ matrix $Z_{ij}$ and a uniform offset $c_{ij}\in\bits^d$. A solution $w$ of $Y_{ij}$ has \emph{colour} $Z_{ij}w+c_{ij}$. A main assignment of the parent consists of a column $j$, two rows $i<i'$, and one solution in each of the cells $(i,j)$ and $(i',j)$, of the same colour. By~\eqref{eq:hit} every row has a nonempty cell. Choosing one such cell and one solution in each row gives $m$ objects with only $tK$ possible pairs of column and colour, so two of them agree and the parent is satisfiable on every tape. Apply the pruner to the parent at arity $N_2=n^{C_2}$. The free variables are two witness fields, indices of $O_D(\log n)$ bits and, in (ii), the shift, so $C_2$ does not depend on $D$; only the description length of the parent does. Let $B'=N_2^b$.

\emph{Comparing colours within a column.} In (ii) condition on $A=A_n$. Fix a column $j$ and condition on the set $S$ of its nonempty rows; the rows remain independent. For each $i\in S$ choose, for the analysis, a uniform representative $w_i$ among the solutions of $Y_{ij}$. Fix a colour $e$. In a reference experiment, give every representative of the column colour $e$, by setting $c_{ij}=e+Z_{ij}w_i$ for $i\in S$. For $i<i'$ in $S$ let $r_{ii'}$ be the probability that the assignment formed by the two representatives survives in the reference experiment. These parents lie in the support of the sampler, and different pairs give different assignments, so
\[
\sum_{i<i'\text{ in }S}r_{ii'}\le B' .
\]
In the real experiment the two representatives both have colour $e$ with probability $K^{-2}$, and given this their assignment survives with probability $r_{ii'}+\negl(n)$. To see this, force the representatives of the other rows of $S$ to colour $e$ one row at a time. For the row $\ell$ being changed, the comparison is between a uniform offset and $e+Z_{\ell j}w_\ell$, where $U_{\ell j}$ is uniform in $V$ and $w_\ell$ is a uniform solution of $Y(U_{\ell j})$. Lemma~\ref{lem:masks} applies to this random solution, with $U_{\ell j}$ as side information and at a cost polynomial in $K$. From $U_{\ell j}$ the test recovers the row seed and builds the other cells of that row with fresh masks. All other rows, the two tested witnesses and the remaining randomness are fixed as advice, and the test runs the pruner on the whole parent and evaluates the one assignment. Nothing is assumed about the other cells of the challenged row.

Given the cells and the masks, each retained pair of solutions is the pair of representatives with probability at least $B^{-2}$. So, conditioned on $S$, the expected number of retained main assignments in column $j$ of colour $e$ is at most
\[
B^2K^{-2}\sum_{i<i'\text{ in }S}r_{ii'}+\negl(n)\le B^2B'K^{-2}+\negl(n).
\]
Summing over the $K$ colours and the $t$ columns, and adding the negligible probability of the extra branch, the output is nonempty with probability at most $tB^2B'/K+\negl(n)$. For $D$ large this is below $N_2^{-a}$ along $\Lambda$, a contradiction. This proves (i), and the circuit conclusion in (ii).

In (ii), Proposition~\ref{prop:tallyunif} makes the search uniform. If no infinitely-often OWF exists, solved ensembles have uniform search by the proof of Proposition~\Iref{prop:A-easy}, and Theorem~\ref{thm:sd} applies: its condition (i) is needed only for total problems on uniform inputs and solved ensembles, and its condition (ii) follows from the tally hypothesis by Corollary~\ref{cor:tally}.
\end{proof}
The proof uses a bound on the outputs of the first pruner to choose representatives, and a bound on the outputs of the second under forced colours. Unrestricted pruning provides neither. Dependence among the cells of a row causes no difficulty, because the tested pair belongs to two other rows.

\section{A relativized barrier for injective one-way functions}\label{sec:owp}
This section concerns solved ensembles. Corollary~\Iref{cor:affineinj} shows that if injective one-way functions exist, then for every constant $A$ there is a solved samplable ensemble with affine solution sets on which every polynomial-size isolator succeeds with probability at most $2/(A\log_2N)+\negl(N)$. Its proof relativizes. The following oracle shows that the inverse-logarithmic scale is sharp for relativizing arguments, even from one-way permutations.
\begin{theorem}[a sharp relativized barrier]\label{thm:owpbarrier}
There is a computable oracle relative to which a one-way permutation secure against polynomial-size circuits exists, and a single uniform pruner succeeds with probability $\Omega_c(1/(\log N\log^*N))$ on every satisfiable $N$-variable circuit of description length at most $N^c$, for each fixed $c$. In particular $\AvgIso((\log N)^{-a})$ holds there for every fixed $a>1$. More generally, for every polynomial-time computable $p(N)=o(1/\log N)$ there is such an oracle with $\AvgIso(p)$.
\end{theorem}
\begin{proof}
\emph{The oracle.} Let $b(m)=\lceil\log_2(m+2)\rceil$, let $1\le r(m)\le b(m)$ be a polynomial-time computable integer function that tends to infinity, and put $\lambda(m)=b(m)r(m)$. The oracle has two parts. The first consists of independent uniform permutations $\pi_n$ of $\bits^n$, queried by a full input $x\in\bits^n$ and the index of an output bit. The second is a predicate $J(H,w)$ whose address contains the full description of the circuit $H$. A query is charged its length, so a circuit of description length $m$ makes only queries of length at most $m$: it reaches $\pi_k$ only for $k\le m$, and rows $J(H',\cdot)$ only for descriptions $H'$ shorter than $m$. We use an encoding in which an $N$-variable circuit has description length $m\ge N$. The rows are filled in increasing order of the description length $m$ of $H$, independently given the earlier choices. If $H$ has at least $2^{\lambda(m)}$ solutions, the row $J(H,\cdot)$ marks one uniformly random solution, and otherwise the row is empty. Since $H$ queries only shorter rows, the solution set used in the construction is the solution set under the completed oracle.

\emph{Isolation.} Let $P$ be the least power of two with $P\ge\lambda(m)+2$. With probability $1/2$ the pruner outputs $H(w)\wedge J(H,w)$. Otherwise it draws $\ell\in\{1,\dots,P\}$ uniformly and a random affine map $h$ to $\ell$ bits, and outputs $H(w)\wedge[h(w)=0]$. If $H$ has at least $2^{\lambda(m)}$ solutions, the first branch leaves exactly the marked one. If it has $c$ solutions with $1\le c<2^{\lambda(m)}$, the length $\ell=\lceil\log_2c\rceil+1\le\lambda(m)+1$ has $c2^{-\ell}\in[1/4,1/2]$, and Lemma~\ref{lem:hash}(i) gives a single survivor with probability at least $3/16$. Since $P<2(\lambda(m)+2)$, the success is at least $1/(32(\lambda(m)+2))$ for every satisfiable $H$ and every realization of the oracle.

For the first claim take $r(m)=\min\{b(m),1+\log^\ast(m+2)\}$. For $N\le m\le N^c$ this gives $\lambda(m)=O_c(\log N\log^\ast N)$. A sampler has a fixed polynomial clock, so its circuits satisfy $m\le N^c$ for some $c$, and $\AvgIso((\log N)^{-a})$ follows for every $a>1$. For a general $p(N)=o(1/\log N)$ let
\[
g(m)=\max\bigl\{p(s)b(s):\ 2^{\lfloor\sqrt{\lfloor\log_2m\rfloor}\rfloor}\le s\le m\bigr\},
\]
and let $r(m)$ be the largest integer $\varrho\in[1,b(m)]$ with $\varrho^2g(m)\le1$, or $1$ if there is none. This is computable in time polynomial in $m$. The lower limit of the range tends to infinity and $p(s)b(s)\to0$, so $g(m)\to0$ and $r(m)\to\infty$. If $N\le m\le N^c$ and $N$ is large, then $N$ lies in the range, so $r(m)\le(p(N)b(N))^{-1/2}$ and
\[
p(N)\lambda(m)\le p(N)\,b(N^c)\,(p(N)b(N))^{-1/2}=O_c\bigl(\sqrt{p(N)b(N)}\bigr)=o(1).
\]
So $p(N)\le1/(32(\lambda(m)+2))$ for all large $N$, uniformly in this range, and $\AvgIso(p)$ holds.

\emph{Parameters for security.} Let
\[
R_n=\min\{r(m):\ n\le m\le n^{\lfloor\log_2n\rfloor}\},\qquad B=B(n)=n^{\lfloor R_n/40\rfloor}.
\]
Then $R_n\to\infty$, so $B$ eventually exceeds every fixed polynomial, and $R_n\le b(n)$ gives $B\le n^{\lfloor\log_2n\rfloor}$ and $\log_2B=O(\log^2n)$. For $n\le m\le B$ we have $\lambda(m)\ge R_n\log_2n\ge40\log_2B$, that is,
\begin{equation}\label{eq:rowprob}
2^{-\lambda(m)}\le B^{-40}\qquad\text{for all }n\le m\le B.
\end{equation}
Let $E_n$ be the event that some oracle circuit of description length at most $B$ inverts $\pi_n$ on more than a $1/B$ fraction of the targets $y\in\bits^n$. We show that $\Pr[E_n]<2^{-n}$ for all large $n$.

\emph{What is random.} Fix a circuit of description length at most $B$. It reaches the permutations $\pi_k$ with $k\le B$ and the rows of descriptions of length below $B$. Expose all permutations except $\pi_n$, and all rows $J(H,\cdot)$ with $|H|<n$. A circuit of description length below $n$ cannot query $\pi_n$, so these rows are functions of the exposed permutations and of their own random choices. Hence $\pi_n$ is still uniform. The rows with $n\le|H|\le B$ may depend on $\pi_n$. Expose them in the order of the construction. Whatever $\pi_n$ and the earlier rows are, a prescribed address of the row of $H$ is positive with probability at most $2^{-\lambda(|H|)}$, and a row has at most one positive address. By~\eqref{eq:rowprob}, for every fixed $\pi_n$,
\begin{equation}\label{eq:urows}
\Pr\bigl[\text{$u$ prescribed distinct addresses with $n\le|H|\le B$ are all positive}\bigr]\le B^{-40u}.
\end{equation}

\emph{Many targets.} Let $t=B^2$ and fix distinct targets $y_1,\dots,y_t\in\bits^n$. Run the circuit on all of them in turn, and after each run query $\pi_n$ at the output. Answer a query to $\pi_n$ by the full value, which only gives more information, and do not repeat queries. There are at most $K=B^4$ query positions in this joint computation. Call a positive answer at a new address of a row with $|H|\ge n$ a \emph{fresh mark}. We bound the probability that all $t$ runs succeed, in two cases.

Suppose at least $t$ fresh marks occur. Guess the positions of the first $t$ of them, in at most $K^t$ ways. For a fixed $\pi_n$ and a fixed guess, simulate the joint computation, answering the new queries to rows with $|H|\ge n$ positively at the guessed positions and negatively elsewhere. This determines $t$ distinct addresses. If the guess is correct, the simulation agrees with the real computation through the last guessed position, so these addresses are positive. By~\eqref{eq:urows} this case has probability at most $K^tB^{-40t}$.

Suppose fewer than $t$ fresh marks occur. Guess the whole list of their positions, again in at most $K^t$ ways. For each guess, the simulation that answers the new queries to these rows as the guess prescribes, and forwards the queries to $\pi_n$, is a fixed adaptive procedure with at most $K$ queries to $\pi_n$. It is defined without reference to the actual rows, so no independence between the rows and $\pi_n$ is used. If the guess is correct, the procedure reproduces the real computation. Success on all targets requires all $t$ targets to appear among the values of $\pi_n$ that the procedure obtains, because of the verification queries. For a uniform permutation each new value is uniform among the at least $2^n-K>2^{n-1}$ remaining ones, so it hits the target set with probability at most $2t/2^n$. A union bound over the positions of $t$ hits and over the guesses bounds this case by $K^{2t}(2t/2^n)^t$.

Since $K=B^4$, $t=B^2$ and $2B^{26}\le2^n$ for large $n$, all runs succeed with probability at most
\[
K^tB^{-40t}+K^{2t}(2t/2^n)^t\le2B^{-16t}.
\]

\emph{From many targets to a fraction.} If the circuit inverts more than a $1/B$ fraction of the targets, then a uniform list of $t$ distinct targets consists of inverted targets with probability at least $(1/B-t/2^n)^t\ge(2B)^{-t}$. So the circuit has this property with probability at most $2B^{-16t}(2B)^t$, and a union bound over the at most $2^{B+1}$ circuits gives
\[
\Pr[E_n]\le2^{B+1}(2B)^t\cdot2B^{-16t}<2^{-n}
\]
for large $n$. Advice is part of the circuit, and coins can be fixed. By the Borel--Cantelli lemma, with probability one only finitely many $E_n$ occur. Then $\pi$ is a permutation that is computable in polynomial time with the oracle and that every polynomial-size circuit family inverts with negligible probability at all large lengths.

\emph{A computable oracle.} Let $n_0\ge3$ be such that the numerical inequalities above hold for all $n\ge n_0$, so that $\sum_{n\ge n_0}\Pr[E_n]<1$. Expose the oracle in increasing lengths, the permutation of a length before the rows of that length. Each $E_n$ depends on finitely many permutations and rows, and all conditional probabilities are rational and computable by finite enumeration. We maintain a finite initial segment $\sigma$ of positive probability with $S(\sigma)=\sum_{n\ge n_0}\Pr[E_n\mid\sigma]<1$. Since $S(\sigma)$ is the average of $S(\sigma')$ over the extensions $\sigma'$ of $\sigma$ by the next object, some extension has $S(\sigma')<1$. To find one, note that $\sum_{n>M}\Pr[E_n\mid\sigma']\le2^{-M}/\Pr[\sigma']$, so $S(\sigma')$ is the limit of a computable decreasing sequence of upper bounds. Compute these bounds for all extensions in parallel and take the first one that falls below one. The resulting oracle is computable. Once $\sigma$ determines $E_n$, the term $\Pr[E_n\mid\sigma]$ is zero or one, and it cannot be one. So no $E_n$ with $n\ge n_0$ occurs, and the isolation bounds hold for every realization.
\end{proof}
Corollary~\Iref{cor:affineinj} uses only relativizing steps and rules out every fixed positive multiple of $1/\log N$ under injective one-wayness, so for injective functions the threshold $1/\log N$ is sharp for relativizing implications.

\section{Open problems}\label{sec:open}
\begin{enumerate}
\item \emph{(B2) for general isolators.} By Theorem~\ref{thm:unique}, this is the question whether $\AvgIso(p)$ implies $\mathrm{UniqueSearch}(p)$ for unsolved ensembles. Sections~\ref{sec:partial} and~\ref{sec:high} prove the nonuniform conclusion when the failures of the pruner are restricted: it never empties its input, or emptiness has a public-coin proof, or success is flagged, or the number of survivors is polynomially bounded, or failures have probability $N^{-\alpha}$. What remains is a pruner with success $1/\mathrm{polylog}$, or a constant, whose failures are neither certified nor bounded. By Remark~\ref{rem:dummy}, the answer needs a way to hide added solutions without cryptography.
\item \emph{Pseudodeterministic lists.} Theorems~\ref{thm:highsucc} and~\ref{thm:survivors} need one fixed good list per length. Advice provides it, and so does the inclusion of tally $\Delta_4^{\mathsf p}$ in $\BPP$. Does the absence of one-way functions, or the isolation hypothesis itself, give a pseudodeterministic construction? That would prove (B2) at success $1-N^{-\alpha}$ for uniform pruners, with a nonuniform conclusion.
\item \emph{Beyond menus.} Theorem~\Iref{thm:menu} handles filters from a polynomial menu, uniformly. Which further information about $H$ can the filter use? The oracle of Theorem~\ref{thm:oracle} shows that unrestricted filters need a non-relativizing argument for a uniform conclusion, and Theorem~\ref{thm:alg} that the argument must also fail to algebrize. Theorems~\ref{thm:advice} and~\ref{thm:qadvice} say the same for the nonuniform conclusion at thresholds $p(N)\to0$.
\item \emph{Oracles at higher thresholds.} Theorem~\ref{thm:advice} gives an oracle with $\AvgIso(p)$ for any $p\to0$ and $(\NP,\PSamp)\not\subseteq\HeurPpoly$, and Theorems~\ref{thm:oracle} and~\ref{thm:oracle2} give oracles with perfect isolation and $(\NP,\PSamp)\not\subseteq\HeurBPP$, the second with all promise-true search easy. Is there an oracle with $\AvgIso(p)$ for a constant $p$, or with success $1-N^{-\alpha}$, in which some promise-true ensemble is not easy for circuits? The proofs of Theorems~\ref{thm:tfup}, \ref{thm:nonempty}, \ref{thm:highsucc} and~\ref{thm:adviceequiv} and of Corollary~\ref{cor:am} relativize. So such an oracle must keep unique-witness total relations easy for circuits, must force pruners to empty their input sometimes above $(\sqrt5-1)/2$, must violate $\mathsf{coNP}\subseteq\mathsf{AM}$ above $0.805$, and at success $1-N^{-\alpha}$ must have a dense $\Pi_2$ property with no pseudodeterministic construction and pruners that fail on samplers with advice.
\end{enumerate}

\appendix
\section{The tree oracle: proof of Theorem~\ref{thm:advice}}\label{app:tree}
Logarithms are binary. Oracle gates are charged their arity, and all encodings are self-delimiting.

\subsection{Oracle format and overlapping ranges}\label{app:format}
For stages $i\ge1$ set
\[
n_1=2^{256},\qquad g_i=\lfloor n_i^{1/8}\rfloor,\qquad n_{i+1}=n_i^{g_i},\qquad D_i=n_i^{g_i^2}=n_{i+1}^{g_i},\qquad L_i=2^{\lfloor(\log i)/4\rfloor},
\]
and $D_0=1$, $L_0=0$. Since $g_i>g_{i-1}$,
\[
n_i\le D_{i-1}<n_{i+1}<D_i<n_{i+2}\qquad(i\ge2).
\]
Also $n_{i+2}\ge2^{n_i}$, so $\log^*n_i\ge(i-1)/2$. Testing these cutoffs up to a unary bound takes polynomial time, by capping the arithmetic at the bound plus one.

Stage $i$ has two types of entries,
\[
V_i(x,w)\quad(x,w\in\bits^{n_i}),\qquad P_{i,a,h}(H,w)\quad(0\le a\le L_{i-1},\ 0\le h\le L_i).
\]
In a $P$ address, $H$ is an explicitly encoded oracle circuit of description length $|H|<D_i$ and $w$ has the arity that $H$ declares. Invalid addresses are zero. Every address of stage $i$ includes $1^{n_i}$, and a $P$ address is padded to length at least $(|H|+1)^4$. So a circuit can query $P$ only at descriptions shorter than its own; more precisely, at descriptions $H'$ with $(|H'|+1)^4\le|H|$.

There is also a space-bounded computation oracle $S_j$ for each $j\ge0$. A query to $S_j$ is padded by $1^{D_j}$ and asks whether a deterministic machine accepts within an explicit unary space bound, which includes the space for its queries. The machine may use the $V$ and $P$ tables through stage $j$, with all other entries zero, and it cannot call any $S$. A run that loops or exceeds the bound is rejected. This rule is well defined by counting configurations, and for query length $m$ it can be evaluated in space $\poly(m)$ with the indicated tables, by a universal simulation with a configuration counter.

Suppose that $R$ bounds the sizes of a sampling computation and of the verification of its output, including the description of the sampled circuit. Let $i$ be determined by
\begin{equation}\label{eq:stage}
D_{i-1}\le R<D_i .
\end{equation}
The \emph{baseline} oracle uses the tables through stage $i-1$ and suppresses all later tables. These computations can reach only $S_0,\dots,S_{i-1}$, and all of them can be simulated in polynomial space with the baseline tables, zeroing the entries beyond the cutoff of each simulated oracle. Assignments can be enumerated in the same space. So the existence and the bits of the least baseline solution of a sampled circuit are obtained in uniform polynomial time with $S_{i-1}$. The only tables that are missing in this simulation and that the computations can reach are those of stages $i$ and $i+1$, since $n_{i+2}>D_i$. In particular no change after stage $i+1$ affects a computation of size at most $R$.

\subsection{Random tables indexed by trees}\label{app:tables}
Let $\mathcal T_i$ be a rooted tree of height $L_i$ with its leaves at height zero. For stage zero use a single dummy node and empty tables. Set
\[
T_{i,h}=D_i^{(i+1)100^{L_i-h+1}}\quad(0\le h\le L_i),\qquad B_{i,h}=T_{i,h}^4\quad(1\le h\le L_i).
\]
Each node of height $h$ has $B_{i,h}$ children. Since $T_{i,r+1}=T_{i,r}^{1/100}$, the number of nodes of height $k$ in the whole tree satisfies
\begin{equation}\label{eq:nodes}
\prod_{r=k+1}^{L_i}B_{i,r}\le T_{i,k}^{4/99}<T_{i,k}^{1/20}.
\end{equation}
Two bounds control the error terms:
\begin{equation}\label{eq:sizes}
\log T_{i,0}=o(n_i),\qquad T_{i,0}<D_{i+1}\quad\text{eventually.}
\end{equation}
For the first, $\log D_i\le n_i^{1/4}\log n_i$ and the additional factor $(i+1)100^{L_i+1}$ is $n_i^{o(1)}$. For the second, $\log D_{i+1}$ eventually exceeds $n_i$.

At stage $i$ a node $u$ of $\mathcal T_i$ will be chosen. The table of the stage is indexed by two nodes, $t$ from $\mathcal T_{i-1}$ and $u$ from $\mathcal T_i$, and is denoted $A_i(t,u)$. The first index is the choice of the previous stage. The array of all these alternative tables is prepared as follows, before $u$ is selected.
\begin{enumerate}
\item At each leaf of $\mathcal T_i$, independently for every $x\in\bits^{n_i}$, mark a single uniform $w\in\bits^{n_i}$ in $V_i(x,\cdot)$. The choices at different leaves are independent. At a node $u$ take the union over all its leaves. This part does not depend on $t$.
\item Fill the $P$ tables in order of increasing sum of the two heights. For a pair $(t,u)$ with heights $(a,h)$, first inherit all positive entries of every pair of descendants $(t',u')$, where each coordinate may stay fixed but at least one descends strictly. Then fill the fresh part $P_{i,a,h}$, in which nothing was inherited.
\item For each $H$ with $|H|<D_i$, in increasing order of description length, the fresh row $P_{i,a,h}(H,\cdot)$ marks one uniform satisfying assignment of $H$ if $H$ has at least $T_{i,h}$ of them, with one exception: the new mark is suppressed if the fresh row of $H$ at stage $i-1$ in $A_{i-1}(s,t)$ already contains a mark. For a nonexistent row, or at stage zero, there is no suppression. If the threshold is missed, the row stays empty. The mark uses fresh randomness, conditional on the preceding tables. Here $H$ is evaluated with the chosen past through stage $i-2$, with stage $i-1$ set to $A_{i-1}(s,t)$ for the previously chosen node $s$ of stage $i-2$, and with the current table $A_i(t,u)$. Later tables are suppressed, and each accessible $S_j$ uses the tables of this evaluation through its own cutoff. For $i=1$ the past is empty.
\end{enumerate}
The rule for $H$ refers to the complete solution set in this truncated oracle. This is well defined, because $H$ can ask $P$ only about shorter descriptions and cannot ask $S_i$. A fresh row is a singleton whenever the threshold is met and the preceding fresh row is empty. A mark in the preceding fresh row certifies that $H$ was satisfiable when evaluated through the preceding stage. The suppression rule prevents two consecutive fresh rows of $H$ from both carrying marks. It asserts nothing about inherited rows.

For the two-stage analysis, fix the entire history through stage $i-1$, including all arrays and the chosen node $t$ of stage $i-1$, and draw stages $i$ and $i+1$. Their arrays can be drawn before either node, $u$ at stage $i$ or $v$ at stage $i+1$, is selected; the second array uses $A_i(t,u)$ for every possible $u$. Write
\[
O_\emptyset=\text{baseline},\qquad O_u=O_\emptyset+A_i(t,u),\qquad O_{u,v}=O_u+A_{i+1}(u,v),
\]
where the sum inserts the indicated tables and every $S_j$ follows its defining rule. For circuits of description length below $D_i$ the accessible answers of the oracles $S_j$ are the same in these three oracles. Direct positive entries persist from descendants $(u',v')$ to $(u,v)$. For fixed $t$, the table $A_i(t,u)$ uses only the randomness in the subtree of $u$ and the earlier history. Given the whole stage-$i$ array, $A_{i+1}(u,v)$ uses only fresh randomness indexed by nodes at or below $v$ in $\mathcal T_{i+1}$ and nodes at or below $u$ in $\mathcal T_i$. So disjoint subtrees of the last tree are independent conditional on the past.

\begin{lemma}[sparse entries]\label{lem:sparse}
Let $\rho_{i,h}=T_{i,h}^{-9/10}$. Conditional on any history through stage $i-1$, in $A_i(t,u)$ with $u$ at height $h$, any $r$ prescribed distinct stage-$i$ addresses are positive simultaneously with probability at most $\rho_{i,h}^r$, uniformly in the indices.

Suppose that $u',v'$ lie at or below $u,v$, which have heights $h,j$. Expose all randomness of stage $i$ in the subtree of $u'$, and of stage $i+1$ in the descendant rectangle of $(u',v')$, including the corresponding leaf values. This determines $O_{u',v'}$ on all queries of length below $D_i$. A prescribed direct query that is negative there becomes positive at $O_{u,v}$ with conditional probability at most $\rho_{i,h}+\rho_{i+1,j}$. The analogous bound for one stage is $\rho_{i,h}$.
\end{lemma}
\begin{proof}
Assign to each positive address a possible node, or pair of nodes, of origin. For an address of $V_i$ the origin is a leaf, and a prescribed value is marked there with probability $2^{-n_i}$. Two different values in one original leaf row are impossible. For an address of $P_{i,b,k}$ the origin is a pair with heights $(b,k)$, and a prescribed value is marked there with probability at most $T_{i,k}^{-1}$. Again two different positive values in one original row are impossible. For fixed origins these bounds multiply, by exposing the rows in the order of the construction: each conditional probability obeys the stated bound whatever the earlier choices were.

Now sum over the origins, separately for each address. For $V_i$ the result is at most $T_{i,0}^{1/20}2^{-n_i}$. For $P_{i,b,k}$ the number of origins is at most $T_{i,k}^{1/10}$, by~\eqref{eq:nodes} and~\eqref{eq:sizes} applied to both trees, so the result is at most $T_{i,k}^{-9/10}$. Since $k\le h$, both are at most $\rho_{i,h}$ at large stages.

For the conditional statement, the exposed regions are closed under the dependencies of the construction: all stage-$i$ tables that are used to form the exposed rows of stage $i+1$ lie inside the exposed subtree of stage $i$, and the earlier history is fixed. So the exposed rows can be generated first. An address that is negative there can only be added from an unexposed origin, and each remaining origin still obeys its conditional bound. Summing as above proves the claim. No independence of the answers to adaptive queries is needed.
\end{proof}

\subsection{Transferring witnesses across overlapping stages}\label{app:transfer}
Put
\[
\eta=\frac1{8(L_i+1)^2(L_{i+1}+1)^2},\qquad T=T_{i,L_i}=D_i^{100(i+1)},
\]
and fix the history through stage $i-1$. For a fixed computation of size below $D_i$, the probability that its baseline transcript changes at $O_{u,v}$ is at most $2D_iT^{-9/10}$: follow the baseline computation to the first changed answer and apply Lemma~\ref{lem:sparse}. We call this the \emph{first-change bound}. It applies in particular to the evaluation of a circuit on a fixed assignment.
\begin{lemma}[two-stage transfer]\label{lem:transfer}
Let $H$ have size below $D_i$, be independent of the two new stages, and be unsatisfiable at baseline. Fix nodes $u,v$ of heights $h,j$ and lower heights $k<h$ and $\ell<j$. Except with probability at most $T^{-2/3}$ over the new tables, the following holds. If at least an $\eta$ fraction of the descendant pairs $(u',v')$ at heights $(k,\ell)$ make $H$ satisfiable, then either
\begin{enumerate}
\item[(i)] $H$ has at least $T_{i,h}$ solutions in $O_u$, and its fresh stage-$i$ mark still satisfies $H$ in $O_{u,v}$, or
\item[(ii)] $H$ has at least $T_{i+1,j}$ solutions in $O_{u,v}$.
\end{enumerate}
In case (ii), either the fresh row of stage $i+1$ marks a solution, or the fresh mark of stage $i$ exists and still satisfies $H$.
\end{lemma}
\begin{proof}
Let $M$ and $M'$ be the numbers of descendants of $u$ at height $k$ and of $v$ at height $\ell$. Then
\[
T_{i,h}^4\le M\le T_{i,k}^{1/20},\qquad T_{i+1,j}^4\le M'\le T_{i+1,\ell}^{1/20}.
\]
First take the least solution of $H$ in $O_{u'}$ at every $u'$ where there is one. Two different nodes $u'$ use independent subtrees. Given the choice at the first, the second has the very same witness with probability at most $D_i\rho_{i,k}$, by the first-change bound from the unsatisfiable baseline. This is an unconditional bound on a match; it does not condition the second circuit to be satisfiable. So some collision occurs with probability at most $M^2D_i\rho_{i,k}\le D_iT_{i,k}^{-4/5}$.

For any such choice, expose the subtree of $u'$. The accepting computation persists at $O_u$ unless a negative answer changes, which has probability at most $D_i\rho_{i,h}$. By linearity of expectation and Markov's inequality, more than $\eta M/4$ choices are lost with probability at most $4D_i\rho_{i,h}/\eta$. So if at least $\eta M/2$ nodes had a choice, at least $\eta M/4\ge T_{i,h}$ distinct solutions reach $O_u$, outside these exceptions. The stage-$i$ mark is not suppressed when the threshold is met, because $H$ is unsatisfiable through stage $i-1$. In either case of the lemma, given the entire stage-$i$ array, if this fresh mark exists it fails at $O_{u,v}$ with probability at most $D_i\rho_{i+1,j}$, by one more first-change comparison. This proves (i) when enough old witnesses exist, and it covers a possible suppression in (ii).

Otherwise at least $\eta MM'/2$ of the successful pairs have $H$ unsatisfiable in $O_{u'}$. At each such pair take the least solution in $O_{u',v'}$. For the collision bound, condition on all stage-$i$ tables. In a fixed row $u'$ with $H$ unsatisfiable in $O_{u'}$, different $v'$ are independent, and the argument above with this new baseline shows that the probability of a coincidence within a row, summed over the rows, is at most
\[
M(M')^2D_i\rho_{i+1,\ell}\le MD_iT_{i+1,\ell}^{-4/5}.
\]
No independence between rows is needed. For survival use a different exposure: fix one pair and expose only its descendant rectangle, as in Lemma~\ref{lem:sparse}. This fixes whether a witness was chosen and, if so, its accepting transcript. It is lost at $O_{u,v}$ with probability at most $D_i(\rho_{i,h}+\rho_{i+1,j})$. By Markov's inequality again, more than $\eta MM'/4$ choices are lost with probability at most $4D_i(\rho_{i,h}+\rho_{i+1,j})/\eta$. Otherwise some row has at least $\eta M'/4\ge T_{i+1,j}$ distinct surviving witnesses, which proves (ii).

All exceptional events were bounded before conditioning on which case occurs. Their sum is at most $T^{-2/3}$ eventually, since $M\le T_{i,0}^{1/20}<D_{i+1}^{1/20}$, $T_{i+1,\ell}\ge D_{i+1}^{100}$ and $1/\eta$ is polynomial in $i$.
\end{proof}

\subsection{Coloring and the choice of the two nodes}\label{app:color}
Enumerate the clocked uniform oracle samplers, with an optional witness output, and treat malformed circuits as unsatisfiable. For each sampler fix an integer $c\ge1$ such that $R=(N+2)^c$ bounds its running time, the description length of its output and the evaluation of the output on a given assignment, including the verification of a supplied witness. At index $i$ consider the first $b_i=\lfloor(\log i)/10\rfloor$ samplers, and for each of them exactly the arities that satisfy~\eqref{eq:stage}. There are fewer than $D_i$ of these per sampler.

Draw the two new arrays, and select $u$ and $v$ independently, each by choosing a uniform height in its tree and then a uniform node of that height. For the moment this is a finite probability experiment, with the earlier history arbitrary but fixed. We establish three properties, with joint probability $1-o(1)$ uniformly over the history.

\paragraph{Repeated color.} Color a pair of nodes by the set of those among the $b_i$ samplers that output a satisfiable circuit on every tape and at every relevant arity, in the oracle of that pair. A sampler with no relevant arity belongs to the set vacuously. We claim that with probability $1-o(1)$ there are $k<h$ and $\ell<j$ such that at least a $2\eta$ fraction of the descendants of the selected pair at heights $(k,\ell)$ have the color of the selected pair.

Condition on the arrays. Selecting the nodes is the same as taking two independent uniform root-to-leaf paths and then two uniform heights. In the grid of heights on these paths, at most $L_i+L_{i+1}+1$ cells of any fixed color have no occurrence of that color strictly below them in both coordinates: on each diagonal of fixed height difference only the lowest occurrence qualifies. So the selected cell has no repetition of its color below it with probability at most
\[
\frac{2^{b_i}(L_i+L_{i+1}+1)}{(L_i+1)(L_{i+1}+1)}=o(1).
\]
Conditional on the selected nodes the paths below them are uniform. If the claimed fraction fails at every pair of lower heights, a union bound gives probability at most $2\eta L_iL_{i+1}$ for a repetition below. The sum of the two bounds is $o(1)$, which proves the claim.

\paragraph{Typical tapes.} Fix the node indices, a sampler, a relevant arity and a tape, and let $H$ be the baseline output. Impose the following requirements on the tape.
\begin{enumerate}
\item[(a)] The sampling, and the verification of a supplied witness if there is one, have the same transcript at $O_{u,v}$ as at baseline. If $H$ has a baseline solution, the least one still satisfies $H$.
\item[(b)] At every pair of lower heights, fewer than an $\eta$ fraction of the descendant pairs change the baseline sampling transcript.
\item[(c)] If $H$ is unsatisfiable at baseline, the implication of Lemma~\ref{lem:transfer} holds for every pair of lower heights.
\end{enumerate}
The tape is fixed before the arrays are drawn. For (a) use the first-change bound. For (b) apply it at each descendant and use Markov's inequality on the fraction of changed transcripts. For (c) use the lemma. The total probability of a violation, over the new arrays, is at most
\[
6D_iT^{-9/10}+L_iL_{i+1}\bigl(2D_iT^{-9/10}/\eta+T^{-2/3}\bigr)\le D_i^{-60(i+1)}
\]
eventually. Average over the tape, then use Markov's inequality and a union bound over the at most $b_iD_i$ pairs of a sampler and an arity. With probability $1-o(1)$ each of them has exceptional tapes of mass at most $D_i^{-10(i+1)}$. This holds for the randomly chosen nodes, because the estimate is uniform in the fixed node indices. In particular the estimates are not conditioned on a favorable coloring.

\paragraph{Hardness with advice.} With probability $1-o(1)$, no deterministic oracle circuit of description length at most $\sqrt{D_i}$ outputs a marked $w$ in $V_i(x,\cdot)$ for more than a $D_i^{-1}$ fraction of the inputs $x\in\bits^{n_i}$. To see this, fix the circuit and the node indices. For prescribed distinct direct addresses of stages $i$ and $i+1$, the probability of $r$ positive answers is at most $(T^{-9/10})^r$: apply Lemma~\ref{lem:sparse} first to stage $i+1$, conditionally on the entire preceding array, and then to stage $i$. All answers of the oracles $S_j$ that the circuit can obtain are fixed by the history.

Test the circuit on $t_0=D_i^2$ distinct inputs, appending the verification query after each run. For a fixed list of inputs there are at most $D_i^3$ query positions. Success on the whole list requires at least $t_0$ distinct positive current addresses, because the verification addresses have distinct first arguments. Guess the positions of the first $t_0$ new positive addresses. The computation through the last guessed position is determined by the guesses: repeated queries use their previous answers, fresh direct queries to the two new stages are negative except at the guessed positions, and all other answers are fixed. Inconsistent guesses are discarded. For each consistent guess the prescribed distinct addresses must all be positive. So the circuit succeeds on the whole list with probability at most $(D_i^3T^{-9/10})^{t_0}$.

If the success fraction exceeds $D_i^{-1}$, a uniformly drawn list without repetitions is solved entirely with probability at least $(1/(2D_i))^{t_0}$, since $t_0/2^{n_i}=o(1/D_i)$. Hence, by a union bound over the circuits, the hardness property fails with probability at most
\begin{equation}\label{eq:hardadv}
2^{\sqrt{D_i}+1}\bigl(2D_i^4T^{-9/10}\bigr)^{D_i^2}=o(1).
\end{equation}
Descriptions include all advice, and random coins do not improve on the best deterministic circuit, up to a polynomial overhead in the encoding.

\subsection{Consistent choices at all lengths}\label{app:choices}
The three properties define a good event $E_i$ about two adjacent stages, given the history through stage $i-1$. At all large $i$ its conditional probability is at least $15/16$ for every history. All these events are finite and decidable by exhaustive enumeration, and the random choices have rational probabilities. One sequence of choices has to work in all the overlapping ranges.

Start beyond a fixed finite cutoff where the bound holds, with any legal earlier history. At step $i$ choose the stage-$i$ array and node so that $E_{i-1}$ holds, if it is required, and so that
\[
\Pr[\neg E_i\mid\text{chosen history through }i]\le1/4.
\]
The second requirement fails for at most a quarter of the choices, by Markov's inequality. The first fails for at most a quarter by the preceding step; there is no such requirement at the first step. So a choice that meets both exists, and it is found by a finite search. Here the conditional probability integrates over exactly the experiment of stage $i+1$, whose array was defined with all the alternatives for $u$. This is why the two-stage experiment has the correct conditional laws. The resulting oracle $A$ is computable and satisfies $E_i$ for every large $i$.

\subsection{The conclusions}\label{app:conclusions}
\paragraph{Isolation.} Fix a promise-true sampler and its exponent $c$. On input $H$ at arity $N$ compute $R$, and $i$ from~\eqref{eq:stage}. At all large arities the sampler belongs to the color of the selected pair, since it is among the first $b_i$ samplers and no later table affects the relevant lengths. If the least baseline solution exists and satisfies $H$, the pruner keeps that point. Otherwise it guesses the stage, $i$ or $i+1$ with equal probability, and the two height indices of that stage, and outputs
\[
H(w)\wedge P_{s,a,h}(H,w)
\]
for the guessed stage $s$ and indices $a,h$. Each index is guessed from a range rounded up to a power of two, and an invalid guess counts as a failure. If $n_s>R$ the pruner uses a zero circuit for that guess. It always intersects with $H$, and it uses a trivial rule on malformed or oversized inputs. All this takes polynomial time.

On a good tape a baseline solution passes if there is one. If there is none, then at the lower heights of the repeated-color property at least an $\eta$ fraction of the descendant pairs have the color of the selected pair and, by (b), produce the very same $H$. So $H$ is satisfiable in those pairs, and Lemma~\ref{lem:transfer} supplies one of the two fresh singleton predicates. When $n_{i+1}>R$, the last table cannot be queried by $H$ and all successful lower pairs are already satisfiable in $O_{u'}$. Then $O_u$ and $O_{u,v}$ agree on $H$, and even alternative (ii) implies the threshold of stage $i$, because $T_{i+1,j}>T_{i,h}$.

The success is at least $(1-D_i^{-10(i+1)})/(8(L_{i+1}+1)^2)$. Since $R\ge D_{i-1}\ge n_i$, we have $\log^*N\ge(i-1)/2-2$ eventually, for fixed $c$, and $L_{i+1}\le(i+1)^{1/4}$. So the success is $\Omega((\log^*N)^{-1/2})$, which proves the uniform bound in part~(i). With advice, supply the three correct heights and take the disjunction of the two fresh mark predicates, intersected with $H$, when the baseline solution is missing; omit the newer predicate if $n_{i+1}>R$. Suppression ensures at most one mark in the disjunction, and the transfer gives at least one valid mark on good tapes. The pruner does not need to know which row is occupied.

\paragraph{Solved search.} For a solved sampler, requirement (a) implies that the baseline has a solution on every good tape: the supplied witness is verified with the same transcript. Its least solution then satisfies $H$, and it is computed with $S_{i-1}$. Since $N<D_i$ and $i\to\infty$, the exceptional mass $D_i^{-10(i+1)}$ is negligible. This proves part~(ii). There are no one-way functions, by applying it to the preimage relation on a uniform input.

\paragraph{Hard search.} At length $m\in[n_i,n_{i+1})$ require $V_i(x_{1..n_i},w_{1..n_i})=1$ and that the remaining bits of $w$ vanish. At smaller lengths require $w=0^m$. The relation is total, by the leaf construction, and verifiable in polynomial time. For a fixed polynomial size in $m$, the circuits eventually fit below $\sqrt{D_i}=n_{i+1}^{g_i/2}$, even with padding and hardwiring. Fix the unused suffix of the input for best success, to get a circuit on $n_i$ bits. Its success is at most $1/D_i\le m^{-g_i}$ at all large lengths. Applying the uniform pruner of part~(i) to the circuit that tests this relation on a uniform input shows that unique search fails: an answer on a pruned circuit is a witness for the original input.

\paragraph{Hard decision.} At input length $m$ take the largest $i$ with $8n_i^2\le m$, and put $n=n_i$. Read from the uniform input a string $x\in\bits^n$, a random affine hash on $n$ bits with $n+1$ output rows, and two fields of $\lceil\log(n+2)\rceil$ bits for a prefix length and a bit index; ignore the other bits. The language asks whether some $w$ with $V_i(x,w)=1$ hashes to zero on the given prefix and has the indicated bit equal to one. Invalid indices and small lengths mean no. This language is in $\NP^A$. A circuit with average error at most $m^{-8}$ has error at most $4(n+2)^2m^{-8}$ at any fixed valid pair of indices. Try $n^2$ fresh hashes at each prefix length from $1$ to $n+1$, and query all $n$ bits with fresh uniform padding. All answers are correct with probability $1-o(1)$, by a union bound. At a prefix length where the expected bucket size is in $[1/4,1/2]$, pairwise independence gives a singleton with probability at least $1/8$. Recover the witness from such a trial and verify all candidates. Fixing the coins gives a circuit of size polynomial in $m<8n_{i+1}^2$, which contradicts the hardness property of stage $i$. So the error exceeds $m^{-8}$ eventually, for every polynomial size. This completes the proof of parts (i) to (iii).

\paragraph{Other thresholds.} Let $p(N)>0$ be nonincreasing, polynomial-time computable and tending to zero. For large $i$ replace $L_i$ by the smaller of $\lfloor i^{1/4}\rfloor$ and $\lfloor p(n_{i-2})^{-1/4}\rfloor$, and set $b_i=\lfloor(\log L_i)/2\rfloor$. Both tend to infinity. The estimates on the tree sizes still hold, and the fraction lost in the color argument is $O(L_i^{-1/2})+o(1)$, by the monotonicity of $L_i$. At an active arity $N\ge n_{i-1}$ eventually, for fixed $c$, since $R\ge D_{i-1}$. So $L_{i+1}\le p(N)^{-1/4}$, and computing the ranges of the heights requires values of $p$ only at lengths at most $N$. At the finitely many arities with $N<n_{i-1}$ the pruner does not evaluate $p$ and outputs $H$ unchanged, so it runs in time polynomial in $N$ at every arity. The success is $\Omega(\sqrt{p(N)})$, which is at least $p(N)$ eventually. \qed

\section{Algebraic queries and quantum advice: proof of Theorem~\ref{thm:qadvice}}\label{app:qadvice}
We use the construction and the notation of Appendix~\ref{app:tree}. Fix a stage $i$, the history through stage $i-1$ and the two node indices, and put
\[
D=D_i,\qquad n=n_i,\qquad T=T_{i,L_i}=D^{100(i+1)},\qquad\rho=T^{-9/10}.
\]
All probabilities in Sections~\ref{app:classical} to~\ref{app:budget} refer to the two-stage experiment of Section~\ref{app:tables} with this fixed history and these fixed indices. They are \emph{not} conditioned on the good event of Section~\ref{app:choices}; the good event is strengthened only at the end, in Section~\ref{app:fix}. All estimates are for large $i$ and are uniform in the history and the indices. A \emph{current} address is a direct address of the tables of stage $i$ or $i+1$. We use two facts from Appendix~\ref{app:tree}.
\begin{enumerate}
\item[(F1)] Every answer that a computation with queries of length below $D$ can obtain, other than at current addresses, is fixed by the history. This includes all accessible answers of the oracles $S_j$.
\item[(F2)] Any $r$ prescribed distinct current addresses are positive simultaneously with probability at most $\rho^r$. This is Lemma~\ref{lem:sparse}, applied to stage $i+1$ conditionally on the whole array of stage $i$, and then to stage $i$.
\end{enumerate}

\paragraph{The model.} For each length $m$ and each finite field $K$, the extension $\tilde A$ supplies the evaluations of a polynomial on $K^m$ that agrees with $A$ on $\bits^m$ and has degree at most two in each variable. Fields have effective encodings, and specifying a query is charged to the size of the circuit, so a circuit of size $\sqrt D$ reaches finitely many lengths and fields. Boolean queries to $A$ are allowed as well. A quantum query adds the answer reversibly to an answer register. Quantum circuits use a fixed universal finite set of gates with algebraic entries and have classical descriptions. A \emph{random extension} of a Boolean table is chosen uniformly among the polynomials of the stated form, independently for each length and field. For a pair $\pi=(m,K)$ and a finite set $Y\subseteq K^m$, let $J_\pi(Y)\subseteq\bits^m$ be the set of Boolean points $z$ such that every multilinear polynomial that vanishes on $Y$ vanishes at $z$. As in the proof of Theorem~\ref{thm:alg}, $|J_\pi(Y)|\le|Y|$, and for $z\notin J_\pi(Y)$ there is a \emph{toggle}: a polynomial of degree at most two in each variable that vanishes on $Y$ and on $\bits^m\setminus\{z\}$ and equals one at $z$.

\subsection{Classical circuits with the extension}\label{app:classical}
By the local dependence of the answers, $q$ adaptive queries to a random extension are simulated exactly by a procedure with at most $q$ Boolean queries and unlimited computation between them. The sets $J$ of the points queried so far grow monotonically. At each query, look up the Boolean entries that are newly required, fill the other Boolean entries arbitrarily, and sample the next answer conditionally on the previous replies. This is exact, because the joint law of the answers at a list of points depends only on the Boolean entries in the corresponding sets $J$, and it is a finite computation. Repeated runs against the same extension must be simulated as one long transcript. Each conditional sample can be drawn with a uniform number from a finite range, so the coins of the simulation are independent of the tables.

Take one classical circuit of description length at most $\sqrt D$ and run it on a list of $D^2$ distinct inputs, appending a verification query to $V_i$ after each run. The joint simulation makes at most $D^3$ Boolean queries at the queried lengths, verification included. The counting argument of Section~\ref{app:color} only counts oracle calls: after the coins of the simulation are fixed, the positions of the first $D^2$ fresh positive answers determine the prescribed addresses, and by (F1) all other answers are fixed. Hence the bound~\eqref{eq:hardadv},
\[
2^{\sqrt D+1}\bigl(2D^4T^{-9/10}\bigr)^{D^2},
\]
also bounds the probability, over the new tables and the extensions, that some classical circuit of description length at most $\sqrt D$ with access to $A$ and $\tilde A$ finds a $V_i$ witness for more than a $1/D$ fraction of the inputs.

\subsection{Quantum circuits with the Boolean oracle}\label{app:qbool}
Fix a quantum circuit of description length at most $\sqrt D$ that queries only $A$. Suppose that the event $E$ that its success on a uniform $x\in\bits^n$ exceeds $1/D$ has probability at least $2^{-D}$ over the new tables. Condition on $E$. While some current address that is not yet recorded is positive with conditional probability greater than $\delta=D^{-10}$, record it and condition on its being positive. After $k$ steps the original probability of all the conditions is at least $2^{-D}\delta^k$. It is at most $\rho^k$ by (F2), because the sequence of recorded addresses is determined by the distributions and not by the table. Since $\rho/\delta\le D^{-80}$, the process stops with $k<D$.

Compare the remaining conditional table with the fixed table that has the same past and only these $k$ positive current entries. On the fixed table the circuit, with a verification query appended, succeeds on at most a $k2^{-n}$ fraction of the inputs. For any one query of the fixed computation, the expected squared amplitude on addresses where the random conditional table differs from the fixed one is at most $\delta$: every other current address is positive with conditional probability at most $\delta$, and the query weights of the fixed state sum to one. So replacing the oracle at one query changes the state by at most $2\sqrt\delta$ in expected Euclidean norm. Telescope over the queries, using the fixed computation before each changed query. The two final success probabilities differ by at most twice the distance of the final vectors, so, averaging over the inputs and the conditional tables, the success is at most
\[
k2^{-n}+4(\sqrt D+1)\sqrt\delta<1/D .
\]
This contradicts the conditioning on $E$, under which the success always exceeds $1/D$. So $\Pr[E]<2^{-D}$, and the union bound over the at most $2^{\sqrt D+1}$ circuit descriptions is $o(1)$.

These two cases are Theorem~\ref{thm:qadvice} for classical circuits with $\tilde A$ and for quantum circuits with classical advice and $A$ alone. The rest of the appendix treats quantum circuits with both oracles and quantum advice, which contains both. A bound for a uniform solver averaged over the extensions would not suffice here, since the advice may depend on the extension. We first remove the advice, at an exponential cost, and then prove a much smaller bound for passing many separate verification tests.

\subsection{Making a circuit pass many tests}\label{app:tests}
Consider one quantum circuit whose description length, number of queries, query lengths and number of advice qubits are all at most $\sqrt D$. We bound the probability, over the two new stages and the extensions, that some advice gives success greater than $1/D$ in finding a $V_i$ witness on a uniform input of $n$ bits.

For the moment fix both oracles. For an input $x$ let $M_x$ be the success effect on the advice space: $0\le M_x\le I$, and the success on an advice state $\sigma$ is $\operatorname{tr}(M_x\sigma)$. Let $M=\E_xM_x$. If some advice has success above $1/D$, then $M$ has a unit eigenvector $v$ with eigenvalue $\lambda>1/D$. Let
\[
k=D^{10},\qquad b=D^{60},\qquad r=D^{20},
\]
and draw $k$ disjoint blocks of $b$ inputs uniformly without replacement, which is possible because $\log D=o(n)$. Let $M_j$ be the average of $M_x$ over block $j$. Then
\begin{equation}\label{eq:blockconc}
\E\,\|(M_j-M)v\|^2\le1/b .
\end{equation}
Indeed the vectors $(M_x-M)v$ have mean zero and mean squared norm at most one, and for two distinct random positions of a sample without replacement the mean inner product is nonpositive. Only this one vector needs concentration.

The next construction is the two-projector method of Marriott and Watrous~\cite{MW05}. Let $P$ project onto clean work registers, with the advice unrestricted. Let $Q=U^\dagger\Pi U$, where $U$ prepares a uniform superposition over the inputs of the given block, in an index register that is never modified afterwards, and runs the circuit coherently, and where $\Pi$ tests the proposed answer by an ordinary query to $V_i$ for that block input. On the clean subspace, $PQP=M_j$. Test $Q$ at most $r$ times, stopping at the first yes, and between consecutive tests measure $P$, keeping either outcome. The failure effect of this procedure on the clean subspace is $g_r(M_j)$, where
\[
g_r(u)=(1-u)\bigl(1-2u(1-u)\bigr)^{r-1}.
\]
To see this, let $v_0$ be a unit eigenvector of $PQP$ in the clean subspace, with eigenvalue $0<u<1$. The vector $(Qv_0-uv_0)/\sqrt{u(1-u)}$ is a unit vector orthogonal to the clean subspace, and on the span of the two vectors $Q$ projects onto the vector with coordinates $(\sqrt u,\sqrt{1-u})$. The first test fails with probability $1-u$. After a failure, the measurement of $P$ yields the two basis vectors with probabilities $1-u$ and $u$, so the next test fails with probability $(1-u)^2+u^2$. The planes of orthogonal eigenvectors are orthogonal and invariant, and the eigenvalues $0$ and $1$ give the formula directly.

Implement the measurements coherently, with a fresh outcome register for each, and let $W$ be the resulting isometry for the whole procedure of up to $r$ tests on one block. Apply $W$, project onto success (some test said yes), apply the inverse $W^\dagger$ of the whole procedure, and project onto its clean ancillas. The resulting linear map on the advice register is
\[
C_j=I-g_r(M_j),
\]
because it equals the compression of $W^\dagger\Pi_{\rm yes}W$ to the clean subspace, which is the success effect. It is a contraction and uses the same advice register. We record three structural properties for later. In the forward part $W$ of each block, acceptance requires a positive answer at a designated $V_i$ test for an input of that block. The outcome registers are written only by their designated tests, and are otherwise used only as controls until the projection onto success. And the block input is always computed from a read-only block index, with invalid indices rejected.

For $u\ge1/(2D)$, the inequality $1-z\le e^{-z}$ gives $g_r(u)\le D/(r-1)$. The component of $v$ on the eigenvalues of $M_j$ below $1/(2D)$ has norm at most $2D\|(M_j-M)v\|$, because $Mv=\lambda v$ with $\lambda>1/D$. By~\eqref{eq:blockconc},
\[
\E\,\|(C_j-I)v\|\le\frac D{r-1}+\frac{2D}{\sqrt b},\qquad\E\,\|C_k\cdots C_1v-v\|\le k\Bigl(\frac D{r-1}+\frac{2D}{\sqrt b}\Bigr)=o(1),
\]
the second by telescoping, since the $C_j$ are contractions. So the procedure that runs the $k$ blocks in sequence passes all of them with probability at least $1/2$ on $v$, on average over the blocks. On the maximally mixed advice state it passes with probability at least $2^{-\sqrt D-1}$, because the passing effect is positive and the advice space has dimension at most $2^{\sqrt D}$. This use of a mixed state in place of unknown advice is related to~\cite{Aar05}. No copy of an unknown state is made. The mixed-state procedure makes at most $2kr(2\sqrt D+1)\le D^{32}$ queries, and a mixed initial state can be purified independently of the oracles.

\subsection{The averaged simulation}\label{app:simulation}
The mixed-state procedure is a fixed computation with at most $D^{32}$ queries, interleaved with unitaries and projections that do not depend on the oracles. For a fixed Boolean table, its passing probability averaged over the random extensions is the passing probability of a computation that makes only Boolean queries. This is the simulation of Barouch Essayag and Zabokritskiy~\cite[Theorem~1.4]{BEZ26}. Their theorem is stated for one length, a finite set of fields and a unitary algorithm with a final measurement. We need several lengths, operations between queries that may be projections, and the fact that designated Boolean queries are left in place. Their proof gives all of this, and we repeat it in the form we need.

\begin{lemma}[averaged simulation]\label{lem:simulation}
Let $\mathcal P$ be a finite set of pairs $\pi=(m,K)$ of a length and a finite field. Consider a computation on a space $\mathcal H$ that alternates fixed linear contractions with queries, each query being either a Boolean query to $A$ or a query to the extension at a pair in $\mathcal P$, and suppose it makes $Q$ extension queries. Then there is a computation on $\mathcal H\otimes\mathcal H_{\rm aux}$ with the following properties. It applies the same contractions on $\mathcal H$ and the same Boolean queries in the same order. It replaces the $t$-th extension query by an operation that makes at most $4t$ Boolean queries, all on registers of $\mathcal H_{\rm aux}$ with addresses computed from control registers, and that is otherwise independent of $A$. And for every Boolean table $A$ and every projection $\Pi$ on $\mathcal H$, the squared norm of $\Pi$ applied to its final vector equals the average, over independent uniform extensions of $A$ at the pairs in $\mathcal P$, of the squared norm of $\Pi$ applied to the final vector of the original computation. With a bitwise encoding of the field addition the number of Boolean queries at most doubles.
\end{lemma}
\begin{proof}
For $\pi=(m,K)$ let $\mathcal Q_\pi$ be the space of polynomials over $K$ in $m$ variables of degree at most two in each, and $\mathcal K_\pi$ the subspace of those that vanish on $\bits^m$. Let $\mathcal Q=\prod_\pi\mathcal Q_\pi$ and $\mathcal K=\prod_\pi\mathcal K_\pi$, as additive groups. The extensions of $A$ are the elements of $LA+\mathcal K$, where $(LA)_\pi=\sum_{z\in\bits^m}A(z)\delta_z$ is the multilinear interpolation of the table at length $m$ and $\delta_z$ is the multilinear indicator of $z$. A uniform extension is $LA+\kappa$ for a uniform $\kappa\in\mathcal K$.

\emph{Characters.} For each field fix a nontrivial additive character $\psi_K$, and use the Fourier basis $|\hat a\rangle=|K|^{-1/2}\sum_u\overline{\psi_K(au)}\,|u\rangle$ of an answer register. Adding $h$ to the register multiplies $|\hat a\rangle$ by $\psi_K(ah)$. For $y\in K^m$ and $a\in K$ let $\chi_{\pi,y,a}(g)=\psi_K(a\,g_\pi(y))$, a character of $\mathcal Q$. So a query to the extension $g$ multiplies the basis vector $|\pi,y,\hat a\rangle$ of the query register by $\chi_{\pi,y,a}(g)$. A \emph{word} $\omega$ is a finite sequence of triples $(\pi,y,a)$; its character $\chi_\omega$ is the product of the characters of its letters, its length $|\omega|$ is the number of letters, and its inverse reverses the order and negates each $a$.

\emph{Purification.} Add a label register with basis $|\kappa\rangle$, $\kappa\in\mathcal K$, start it in the uniform superposition, and control each extension query by it: in block $\kappa$ the query uses the extension $LA+\kappa$. Every block uses the same extension throughout, so the final vector is $|\mathcal K|^{-1/2}\sum_\kappa|\kappa\rangle\otimes|\Psi(LA+\kappa)\rangle$, where $|\Psi(g)\rangle$ is the final vector of the original computation with extension $g$. Hence the squared norm of $(I\otimes\Pi)$ applied to it is the required average. In the basis $|\lambda\rangle=|\mathcal K|^{-1/2}\sum_\kappa\lambda(\kappa)|\kappa\rangle$ of the label register, indexed by the characters $\lambda$ of $\mathcal K$, a controlled query acts by
\[
|\lambda\rangle|\pi,y,\hat a\rangle\ \longmapsto\ \chi_{\pi,y,a}(LA)\;|\lambda\cdot\chi_{\pi,y,a}|_{\mathcal K}\rangle|\pi,y,\hat a\rangle ,
\]
since the coefficient $\lambda(\kappa)$ is multiplied by $\chi_{\pi,y,a}(LA+\kappa)=\chi_{\pi,y,a}(LA)\chi_{\pi,y,a}(\kappa)$. The initial label is the trivial character, and after $t$ extension queries every label that occurs is the restriction to $\mathcal K$ of the character of a word of length at most $t$. The shift of the label does not depend on $A$.

\emph{Change of frame.} For each label $\lambda$ that can occur, fix a shortest word $\omega_\lambda$ with $\chi_{\omega_\lambda}|_{\mathcal K}=\lambda$, the empty word for the trivial label. Let $\Gamma_A$ be the unitary on the label register that multiplies $|\lambda\rangle$ by the inverse phase $\chi_{\omega_\lambda}(LA)^{-1}$, the complex conjugate of $\chi_{\omega_\lambda}(LA)$. It commutes with every operator on $\mathcal H$ and fixes the initial label. If $U$ is the $t$-th controlled query, then $\Gamma_AU\Gamma_A^{-1}$ acts by
\[
|\lambda\rangle|\pi,y,\hat a\rangle\ \longmapsto\ \chi_\omega(LA)\;|\lambda'\rangle|\pi,y,\hat a\rangle,\qquad\lambda'=\lambda\cdot\chi_{\pi,y,a}|_{\mathcal K},\quad\omega=\omega_\lambda\,(\pi,y,a)\,\omega_{\lambda'}^{-1}.
\]
Indeed $\Gamma_A^{-1}$ contributes the phase $\chi_{\omega_\lambda}(LA)$, the query contributes $\chi_{\pi,y,a}(LA)$, and $\Gamma_A$ then contributes $\chi_{\omega_{\lambda'}}(LA)^{-1}$, which is the value at $LA$ of the character of the inverse word $\omega_{\lambda'}^{-1}$. The word $\omega$ has length at most $(t-1)+1+t=2t$, and its character is trivial on $\mathcal K$.

\emph{Locality.} Let $\omega$ be a word whose character is trivial on $\mathcal K$. For each pair $\pi$ let $Y_\pi$ be the set of points of the letters of $\omega$ at $\pi$, and $\ell_\pi(g)=\sum a\,g(y)$, summed over those letters, a $K$-linear functional on $\mathcal Q_\pi$. Then $\chi_\omega(g)=\prod_\pi\psi_K(\ell_\pi(g_\pi))$. Applying this to elements of $\mathcal K$ supported on one factor shows that $\psi_K$ is trivial on $\ell_\pi(\mathcal K_\pi)$, which is a $K$-linear subspace of $K$ and therefore zero. For $z\notin J_\pi(Y_\pi)$ the toggle $u$ at $z$ vanishes on $Y_\pi$ and $u-\delta_z\in\mathcal K_\pi$, so $\ell_\pi(\delta_z)=\ell_\pi(u)-\ell_\pi(u-\delta_z)=0$. Hence
\[
\chi_\omega(LA)=\prod_\pi\psi_K\Bigl(\sum_{z\in J_\pi(Y_\pi)}A(z)\,\ell_\pi(\delta_z)\Bigr),
\]
which depends on at most $\sum_\pi|Y_\pi|\le|\omega|$ entries of $A$, at addresses and with coefficients determined by $\omega$ alone.

\emph{The simulator.} The simulator holds the label register in the basis $|\lambda\rangle$ and follows the computation in the new frame. At the $t$-th extension query, controlled by the basis vector $|\lambda\rangle|\pi,y,\hat a\rangle$, it writes the at most $2t$ addresses of the residual word $\omega$ into fresh slots, loads the corresponding bits of $A$ with $2t$ Boolean queries, multiplies by the phase $\chi_\omega(LA)$ computed from the loaded bits, unloads the bits with $2t$ more queries, erases the address list, and only then replaces $\lambda$ by $\lambda'$. The address list is a function of $(\lambda,\pi,y,a)$, and these registers are unchanged until the label is replaced. So the same list is used to unload the bits and it can be erased reversibly, and both the bit slots and the address slots return to zero. By induction on the steps, the vector of the simulator is $(\Gamma_A\otimes I)$ applied to the vector of the purified computation, tensored with clean slots: each simulated extension query is $\Gamma_AU\Gamma_A^{-1}$ on the label and query registers, contractions on $\mathcal H$ commute with $\Gamma_A$, and so does a Boolean query, which acts on $\mathcal H$ alone and whose answer does not depend on $\kappa$. Finally $\Gamma_A$ is unitary and commutes with $I\otimes\Pi$, so it does not change the squared norm. A bitwise query is realized by two additive queries with an operation in between that does not depend on the oracle~\cite[Remark~6.10]{BEZ26}.
\end{proof}
Apply the lemma to the mixed-state procedure, with the purification of the advice and all work registers in $\mathcal H$. The result is an advice-free computation with at most
\[
Q_0=D^{66}
\]
Boolean queries, all at lengths below $D$, whose passing probability, for every Boolean table, is the passing probability of the mixed-state procedure averaged over the extensions. It may use unbounded workspace. It retains the designated verification tests: they are Boolean queries and are left in place, the outcome registers are written only by them, and the queries that the simulation adds act on its own slot registers.

\subsection{Ordering the random rows}\label{app:layers}
Only the direct tables of the two current stages vary. We group the fresh $P$ rows of these stages into layers, using the padding of the addresses. Put $u_1=D$ and $u_{h+1}=\lfloor u_h^{1/4}\rfloor$. Layer $h$ consists of the rows of the descriptions with
\[
u_{h+1}<|H|\le u_h,\qquad|H|<D .
\]
Stop when $u_h<\log D$: no shorter description can reach even the smallest threshold, so its rows are empty. There are $O(\log\log D)$ layers. After them comes one last layer, which consists of all the leaf rows of $V$ at the two stages. Layers with larger index are generated first.

Conditional on all later layers in this ordering, the original random rows of one $P$ layer are independent. Indeed, a circuit $H$ of the layer can ask a current $P$ query only about a description of length at most $u_{h+1}$, by the padding. All accessible answers of the oracles $S_j$ are fixed. The suppression rule uses only the existence of a preceding fresh mark, which is determined by the shorter descriptions, the $V$ tables and the fixed history; it does not use the choice of that mark. So one can first determine all the sets that are eligible for a fresh choice in the layer, and then sample the choices independently. All node alternatives that are needed to define these rows are included. The computations below never need a row of a description of length at least $D$.

A visible address of a $P$ layer is an OR, over a fixed collection of possible original rows, of the events that the row marks the specified word. For an address with threshold $T'$ there are at most $(T')^{1/10}$ such origins, by the count in the proof of Lemma~\ref{lem:sparse}. At an origin each specified word has probability at most $1/T'$, conditionally on the later layers, and $T'\ge T$. An address whose threshold exceeds $2^{|H|}$ is identically zero. For a $V$ row the corresponding bounds are $2^{o(n_s)}$ origins and probability $2^{-n_s}$ for each word, at stage $s=i$ or $i+1$.

\subsection{A norm expansion for one layer}\label{app:norm}
Fix the later layers. Give each original row of the layer a register with a blank basis vector and one basis vector for each of its possible outcomes, including the empty outcome. On that register let $R$ swap the blank vector with the unit vector whose coordinates are the square roots of the outcome probabilities, and fix their orthogonal complement. The tensor product of these swaps takes the blank state to a purification of the conditional law of the layer. Running the computation with these registers as a read-only table and taking squared norms averages over the choices of the rows. Equivalently, conjugate every query by the swaps and start the registers blank.

If $\Pi_w$ is the basis projection for a specified word of probability at most $1/T'$, the conjugated projection is $\Pi_w+E_w$ with
\[
\|E_w\|\le4/\sqrt{T'} .
\]
Indeed $R$ moves the basis vector of the word by at most $\sqrt{2/T'}$, and two rank-one projections differ in norm by at most twice the distance of their unit vectors. Empty and blank are never positive answers.

Write the projection onto ``the address is positive'' as $I-\prod_o(I-\Pi_{o,w})$ over the origins $o$. Substitute $\Pi_{o,w}+E_{o,w}$ and group the terms by the number $l$ of factors $E$. Order zero is the query to the registers in their standard basis, with no dependence on the conditional probabilities. For $l\ge1$ the part of order $l$ of a query has norm at most
\[
2\binom{J}{l}\bigl(4/\sqrt{T'}\bigr)^l\le\bigl(8T^{-2/5}\bigr)^l,
\]
where $J\le(T')^{1/10}$ is the number of origins and the factor $2$ accounts for the difference of a bit flip and the identity. This bounds the whole query, since the controlled operator is a direct sum over the addresses. For the $V$ layer replace $8T^{-2/5}$ by $8\cdot2^{-n/3}$, by the leaf bounds. In either case write $\beta$ for the base of the power; then $Q_0\beta\le D^{-20}$ at large stages.

Expand a computation through all its queries. The terms of total order at least $K$ contribute to the final vector at most
\begin{equation}\label{eq:highorder}
\sum_{l\ge K}(Q_0\beta)^l\le2D^{-20K}
\end{equation}
in norm. Indeed, an allocation of orders with total $l$ is encoded by a nondecreasing list of $l$ query positions, and the intervening operators and the order-zero queries have norm at most one. This estimate holds for every value of the later layers.

\subsection{Removing a layer}\label{app:remove}
For a $P$ layer with upper length $u_h$, the terms of total order below $K$ can be expanded further as a sum of at most
\begin{equation}\label{eq:terms}
2^{Cu_hK}
\end{equation}
vectors, for an absolute constant $C$, each of which is the output of a computation that uses only the remaining layers, multiplied by a scalar of modulus at most one that may depend on all those layers. Here and below a computation may have fixed contractions between its queries.

To see this, specify for each step of positive order its query address and the origins at which a factor $E$ occurs, and for each such factor its incoming and outgoing basis values. Starting from blank, this fixes the complete history of the registers of the layer, since queries of order zero leave them unchanged. The untouched projections in a term of positive order are diagonal and are now constants. Each specified matrix entry of a factor $E$ is a scalar of modulus at most one, and the product of these entries is the only dependence of the term on the conditional distributions of the rows. A factor equal to a bit flip minus the identity splits into two signed contractions. At order zero the queries to this layer are lookups in the fixed history, and the queries to the remaining layers stay as they are. The resulting work operators are independent of the remaining random tables, except through their ordinary queries. They still respect the verification controls, because they are restrictions of query steps on the original registers, and a designated query to $V_i$ is untouched by the removal of the $P$ layers.

For the count: a position takes $O(\log D)$ bits. The queried addresses of the layer are indexed by a description of at most $u_h$ bits, the word, one of two stages and its height indices; the long padding is fixed. For a row that can be nonempty, the index of an origin takes $O(\log T')=O(u_h)$ bits, since $T'\le2^{u_h}$, and an outcome takes $O(u_h)$ bits. Since $u_h\ge\log D$, this proves~\eqref{eq:terms}. The layer may contain very many rows that are never queried. None of them has to be specified.

Now take the root mean square, over all the remaining tables, of the norm of the accepting component of the final vector. For a term with the history of the layer fixed, the scalar can be dropped for an upper bound, even though it depends on the next layers. Use the triangle inequality in this mean-square norm. So if $e_h$ denotes an upper bound for the root mean square accepting norm of the computations just described, with the layers before $h$ removed, we may take
\begin{equation}\label{eq:recursion}
e_h=2D^{-20K_h}+2^{Cu_hK_h}e_{h+1}.
\end{equation}
There is no conditioning on the correctness of a guessed row value.

\subsection{The last layer and the loss budget}\label{app:budget}
Set $K_1=D$ and $K_{h+1}=\lceil(C+1)u_h\rceil K_h$ at each $P$ layer. At the final $V$ layer the cutoff is at most $D^4$ eventually, since $\prod_hu_h\le D^{1+1/4+1/16+\cdots}=D^{4/3}$ and the number of layers is $O(\log\log D)$.

Start the registers of the $V$ layer blank. Every term of total order below the cutoff has zero accepting component. To see this, expand such a term in basis histories as above; no bound on their number is needed. One factor $E$ touches only one leaf row. A positive designated verification in a block requires either a factor $E$ at its test or a nonblank row for an input of that block, left by an earlier factor. The blocks are disjoint. All $k=D^{10}$ blocks need a positive verification in their forward parts, so fewer than $k$ factors cannot suffice, and the cutoff is below $k$. This argument assumes nothing about the number of positive entries of the actual table.

So only~\eqref{eq:highorder} remains at the last layer. In~\eqref{eq:recursion} the accumulated exponent $\sum_{j<h}Cu_jK_j$ is at most $2K_h$. Unfolding the recursion gives $e_1\le D^{-12D}$ for large $D$. So for any fixed lists of blocks, the mixed-state procedure passes with probability at most $D^{-24D}$, averaged over the tables and the extensions.

\subsection{Fixing both oracles}\label{app:fix}
Compare with the lower bound $2^{-\sqrt D-1}$ of Section~\ref{app:tests}, which holds on average over the blocks whenever good advice exists. The probability, over tables and extensions, that some advice gives the fixed circuit success above $1/D$ is at most $2^{\sqrt D+1}D^{-24D}$. The union bound over the at most $2^{\sqrt D+1}$ circuit descriptions is still $o(2^{-i})$. These events are finite and decidable: for a fixed table and extension, the existence of good quantum advice is read from the largest eigenvalue of a finite matrix with algebraic entries.

Strengthen the good event $E_i$ of Section~\ref{app:choices} by requiring in addition that, given the two arrays and the nodes, the conditional probability over the extensions of a violation at stage $i$ be at most $2^{-i}$. By Markov's inequality this costs $o(1)$ in the choice of the arrays and nodes, so the strengthened events are still decidable and still have conditional probability at least $15/16$ eventually, uniformly over the past. The choices of Section~\ref{app:choices} therefore give a computable Boolean oracle $A$, which still satisfies parts (i) and (ii) of Theorem~\ref{thm:advice}, since the original good events hold.

After $A$ is fixed, the violation probabilities over the extensions at the large stages have the summable bound $\sum_i2^{-i}$. Each violation event depends on finitely many extension polynomials. Start at a stage from which the sum of the bounds is below one, and fix the extension polynomials one at a time, in a fixed enumeration of the pairs of a length and a field, keeping the conditional sum of the violation probabilities below one. This is possible because the conditional sum averages to its previous value over the next choice. It can be done by a finite computation: after conditioning on a prefix of mass $\mu$, the tail of the sum beyond stage $I$ is at most $\sum_{i>I}2^{-i}/\mu$, so a choice that keeps the sum strictly below one is recognized by evaluating finitely many terms exactly. Every event is eventually determined, and it then has conditional probability zero or one, hence zero. This gives a computable extension $\tilde A$ with no violation at any large stage.

Padding the input lengths works as in Section~\ref{app:conclusions}: at length $m\in[n_i,n_{i+1})$ a polynomial-size circuit with polynomially many advice qubits eventually fits below $\sqrt{D_i}$, and fixing the unused suffix of the input for best success gives the search bound of part~(iii). The reduction from decision to search in Section~\ref{app:conclusions} uses only independent runs, Boolean verification and a union bound. For quantum advice, it is run with polynomially many independent copies of the decision advice, supplied together as the search advice, one copy for each run. The same argument applies to the oracles for other thresholds $p$, since it concerns only the hardness property. This proves Theorem~\ref{thm:qadvice}. \qed

\section*{Use of AI tools}
Anthropic's Claude  drafted  most of the text of this paper, working from the author's research plan and earlier papers. Theorems~\ref{thm:oracle}, \ref{thm:advice}, \ref{thm:alg}, \ref{thm:qadvice}, \ref{thm:tfup}, \ref{thm:nonempty} and~\ref{thm:owpbarrier} and Sections~\ref{sec:sd}, \ref{sec:partial} and~\ref{sec:high} were writted by the author's; Claude checked them and wrote them into this paper. The direct-product argument in the proof of Theorem~\ref{thm:unique}, in its present direct form, also follows the author's note, Theorem~\ref{thm:unique} was proposed by claude. After an external review of an earlier version, Claude wrote out in full the proofs that had only been sketched, following the author's note step by step: Theorems~\ref{thm:oracle}, \ref{thm:alg}, \ref{thm:tfup}, \ref{thm:oracle2} and~\ref{thm:owpbarrier} in the text, and Theorems~\ref{thm:advice} and~\ref{thm:qadvice} in Appendices~\ref{app:tree} and~\ref{app:qadvice}. The simulation theorem of~\cite{BEZ26} is reproved there as Lemma~\ref{lem:simulation}, in the form for several lengths and fields that the argument needs. These long proofs have been checked by Claude. The author takes full responsibility for all content.

\end{document}